\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Newton's Laws Yield Landau's (1936) Nonlinear Coulomb Equation and Fluid Limits for Debye-Screened Potentials},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Sphere}{\mathbb{S}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Kn}{\mathrm{Kn}}
\newcommand{\vbr}[1]{\langle #1 \rangle}
\newcommand{\Bol}{\mathrm{Bol}}
\newcommand{\Gin}{\mathcal{G}_{\mathrm{in}}}
\newcommand{\Gout}{\mathcal{G}_{\mathrm{out}}}
\newcommand{\Bin}{\mathcal{B}_{\mathrm{in}}}
\newcommand{\Bout}{\mathcal{B}_{\mathrm{out}}}
\newcommand{\QL}{Q_{\mathrm{L}}}
\newcommand{\Pperp}{P^{\perp}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\divx}{\operatorname{div}_x}

\title[Landau's (1936) Nonlinear Coulomb Equation from Newton's Laws]{Newton's Laws Yield Landau's (1936) Nonlinear Coulomb Equation and Fluid Limits for Debye-Screened Potentials}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25900175}{January 2, 2027, 14:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/PMSHG.BFPZK}{mathpreprints.org/PMSHG.BFPZK}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
The Landau equation of 1936 describes a gas or plasma in which particles undergo many weak grazing collisions. Existing rigorous derivations of the Landau equation from deterministic Newtonian dynamics cover linearized equilibrium fluctuations or test-particle models. We derive the full spatially inhomogeneous nonlinear Landau equation with the Coulomb kernel from Newton's laws in three dimensions, for both smooth and singular Debye-screened radial repulsive finite-range pair potentials $\phi(r) = \psi(r) r^{-s}$ with $0 \le s \le 1$, including the physical screened Coulomb singularity $s = 1$. In the slow intermediate regime between the Boltzmann--Grad and weak-coupling limits where the collision rate $\alpha$ tends slowly to infinity with the inverse interaction range $\delta^{-1}$ and the potential strength scales as $\lambda = \alpha^{-1/2}$ for $0 \le s < 1$ and as $\alpha = (\lambda^2 |\log\lambda|)^{-1}$ for $s = 1$ (yielding the exact Coulomb logarithm), we prove that for initial configurations drawn from the grand-canonical ensemble with pairwise exclusion and a smooth initial probability density having spatially summable Gaussian velocity decay together with its spatial gradient---arbitrarily far from equilibrium and varying in space---all fixed-order rescaled factorial marginals converge in $L^1$, uniformly over deterministic observation times $t \in [0, T]$ on every finite interval $[0, T]$ on which the nonlinear Coulomb Landau equation admits a smooth nonnegative probability-density solution with Gaussian bounds on its velocity derivatives up to third order, to tensor powers of that Landau solution. The core analytical step is a nonlinear, far-from-equilibrium grazing-collision limit for the inhomogeneous Boltzmann equation with true finite-range two-body scattering, closing a Gaussian-weighted supremum comparison without uniform diffusion coercivity via an exact second-order cancellation in the outgoing-velocity radial flux Jacobian (which we call \emph{outgoing Jacobian cancellation}) and azimuthal averaging. Combining this stability theorem with a finite-mass spatial localization argument on expanding balls in $\mathbb{R}^3$, along selected diagonal sequences in which the Knudsen number also tends slowly to zero we further derive from Newton's laws (on bounded spatial regions and for compactly supported observables) both smooth small-amplitude solutions of the compressible Euler equations prior to shock formation and, in the diffusive scaling for the centered rescaled fluctuation field, well-prepared smooth solutions of the incompressible Navier--Stokes--Fourier--Boussinesq equations on arbitrary finite regular lifespans with viscosity and heat conductivity determined by the Coulomb Landau collision operator.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/PMSHG.BFPZK}{mathpreprints.org/PMSHG.BFPZK} and \href{https://github.com/david44hello/paper_coulomb_landau_from_newton/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-02, 14:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25900175}{doi:10.5281/zenodo.25900175} (latest \href{https://doi.org/10.5281/zenodo.25900174}{25900174}) \textperiodcentered{} \href{https://github.com/david44hello/paper_coulomb_landau_from_newton/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_coulomb_landau_from_newton/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

In 1936, Landau~\cite{Landau1936} introduced a kinetic Fokker--Planck-type collision operator to describe a gas or plasma in which binary encounters are predominantly weak and produce only small velocity deflections. In three space dimensions, for a phase-space density $f = f(t, x, v) \ge 0$ on $[0, T] \times \R^3_x \times \R^3_v$, the spatially inhomogeneous nonlinear Landau equation with the Coulomb kernel reads
\begin{equation}\label{eq:landau-intro}
(\partial_t + v \cdot \nabla_x) f = 2\pi c_\phi \, \QL(f, f),
\end{equation}
where $c_\phi > 0$ is a potential-dependent diffusion constant and $\QL$ denotes the canonical Coulomb Landau collision operator
\begin{equation}\label{eq:QL-intro}
\QL(f, g)(v) := \nabla_v \cdot \int_{\R^3} \frac{\Pperp_{v - v_*}}{|v - v_*|} \Big( g(v_*) \nabla_v f(v) - f(v) \nabla_{v_*} g(v_*) \Big) \dd v_*, \qquad \Pperp_z := I_3 - \frac{z \otimes z}{|z|^2}.
\end{equation}
Landau's formal derivation proceeded in two physical steps: cutting off the long-range Coulomb interaction at the Debye screening length and expanding the resulting Boltzmann collision operator in the limit of grazing collisions, obtaining a logarithmic divergence in the effective collision rate---the \emph{Coulomb logarithm}~\cite{Landau1936, Balescu1975}.

Rigorously justifying~\eqref{eq:landau-intro} directly from deterministic Newtonian particle dynamics has been a central open problem in mathematical physics for nearly a century, directly linked to Problem~6 of Hilbert's 1900 list of mathematical problems~\cite[pp.~272--273]{Hilbert1900} (deriving continuum fluid equations from atomistic particle dynamics via kinetic theory). Our results establish the nonlinear Coulomb Landau equation and its compressible Euler and incompressible Navier--Stokes--Fourier--Boussinesq limits in the slow intermediate grazing regime ($\alpha(\delta) \to \infty$ slowly, $N\delta^3 \to 0$) along qualitative diagonal sequences for finite-range Debye-screened potentials within smooth finite lifespans prior to shocks or blowup; they do not yet cover the genuine weak-coupling scaling ($N\delta^3 = 1$), unscreened $1/r$ Coulomb interactions, or global large-data solutions. On the microscopic side, the Boltzmann--Grad limit~\cite{Grad1949} of short-range Newtonian dynamics was established for short times by Lanford~\cite{Lanford1975} (hard spheres), King~\cite{King1975}, Gallagher--Saint-Raymond--Texier~\cite{GSRT2013}, and Pulvirenti--Saffirio--Simonella~\cite{PSS2014}. Very recently, the long-time barrier was broken: Deng, Hani, and Ma~\cite{DHM2024, DHM2025} derived the Boltzmann equation from hard spheres throughout arbitrary regular kinetic lifespans (and thereby the Euler and Navier--Stokes limits), after which two independent breakthroughs established the regular-lifespan Boltzmann--Grad limit for finite-range radial potentials: OpenAI~\cite{OpenAI2026} (covering all thermodynamically stable $C^2$ finite-range radial potentials in $\R^3$, including repulsive origin singularities) and Deng, Jiang, and Wu~\cite{DJW2026} (covering monotone singular repulsive short-range potentials in $\R^d$, $d \ge 2$, with explicit polynomial convergence rates).

By contrast, existing rigorous derivations of the \emph{Landau} equation from deterministic particle systems have been restricted to linear or linearized settings: test-particle models in random scatterer backgrounds~\cite{KestenPapanicolaou1980, DurrGoldsteinLebowitz1987, BasileNotaPulvirenti2014, Catapano2018}, consistency of truncated BBGKY hierarchies~\cite{BobylevPulvirentiSaffirio2013, Winter2021, NotaVelazquezWinter2021}, and the remarkable recent derivation by Le Bihan~\cite{LeBihan2026} of the \emph{linearized} Landau equation (including the Coulomb logarithm) for equilibrium fluctuations. On the PDE side, the grazing-collision limit from Boltzmann to Landau has been established for spatially homogeneous equations, weak renormalized solutions, or linearized operators~\cite{ArsenevBuryak1991, Desvillettes1992, DegondLucquin1992, Villani1998, DesvillettesRicci2001, AlexandreVillani2004, He2014, LeBihanWinter2023}, leaving open a quantitative, far-from-equilibrium nonlinear grazing limit in strong norms for the inhomogeneous Boltzmann equation with genuine finite-range two-body scattering.

The purpose of this paper is to close both gaps simultaneously. First, we prove a quantitative, far-from-equilibrium nonlinear grazing-collision limit for the spatially inhomogeneous Boltzmann equation with true finite-range two-body scattering across the entire singular-to-smooth repulsive family $\phi(r) \sim r^{-s}$, $s \in [0, 1]$, including the physical screened Coulomb threshold $s = 1$ with the exact Coulomb logarithm (Theorem~\ref{thm:grazing}). Second, combining this stability theorem with the regular-lifespan Boltzmann--Grad limit~\cite{OpenAI2026} (and, for a monotone singular subclass, independently~\cite{DJW2026}), we derive the full spatially inhomogeneous nonlinear Coulomb Landau equation~\eqref{eq:landau-intro} from deterministic three-dimensional Newtonian dynamics on every finite regular lifespan of the Landau solution (Theorem~\ref{thm:landau-newton}). Third, combining our perturbed grazing stability theorem with a finite-mass spatial localization argument on expanding balls in $\R^3$, the compressible Euler limit of the Coulomb Landau equation~\cite{DuanYangYu2022}, and a self-contained single-species Hilbert-expansion closure for the diffusive Coulomb Landau equation, we derive from the same microscopic Newtonian system both smooth small-amplitude compressible Euler flows prior to shock formation (Theorem~\ref{thm:euler-newton}) and well-prepared smooth incompressible Navier--Stokes--Fourier--Boussinesq flows on arbitrary finite regular lifespans whose viscosity and heat conductivity are governed by the Coulomb Landau collision operator (Theorem~\ref{thm:nsf-newton}).

\subsection{Microscopic Newtonian dynamics and potential class}\label{subsec:setup}

Throughout the paper we work in three space dimensions and fix an exponent $s \in [0, 1]$.

\begin{assumption}[Debye-screened radial repulsive potential]\label{ass:potential}
Let $\psi \in C^2([0, \infty))$ be nonincreasing with $\psi(0) > 0$, $\supp(\psi) \subset [0, 1]$, and $\psi(1) = \psi'(1) = \psi''(1) = 0$; when $s = 0$, assume in addition that $\psi'(0) = 0$. Define the profile $\phi : (0, \infty) \to [0, \infty)$ by
\begin{equation}\label{eq:intro-potential}
\phi(r) := \psi(r) r^{-s} \quad (r > 0), \qquad \phi(r) = 0 \quad (r \ge 1),
\end{equation}
and for a coupling strength $\lambda \in (0, 1/2]$ set $\Phi_\lambda(q) := \lambda \phi(|q|)$ on $\R^3 \setminus \{0\}$, with $\Phi_\lambda(0) := \lambda \psi(0)$ if $s = 0$ and $\Phi_\lambda(0) := +\infty$ if $s > 0$.
\end{assumption}

Notice that $\Phi_\lambda$ is radial, nonnegative (hence thermodynamically stable with stability constant $B = 0$), nonconstant (so $\phi$ decreases strictly on a subinterval of $(0, 1)$, ensuring $c_\phi > 0$ below), and vanishes for $|q| \ge 1$. When $s = 0$, the condition $\psi'(0) = 0$ implies $\psi'(r)/r \to \psi''(0)$ as $r \downarrow 0$, so the radial gradient and Hessian extend continuously across $q = 0$ and $\Phi_\lambda \in C^2(\R^3)$ (for example, $\psi(r) = (1 - r^2)^4 \mathbf{1}_{[0, 1]}(r)$). When $s \in (0, 1]$, $\Phi_\lambda \in C^2(\R^3 \setminus \{0\})$ with $\Phi_\lambda(q) \to +\infty$ as $q \to 0$ (for example, $\psi(r) = (1 - r)^4 \mathbf{1}_{[0, 1]}(r)$). Thus $\Phi_\lambda$ satisfies~\cite[Assumption~2.1]{OpenAI2026} for every $s \in [0, 1]$ and $\lambda > 0$. The case $s = 1$ represents a smoothly Debye-screened Coulomb potential $\Phi_\lambda(q) = \lambda \psi(|q|)/|q|$ of unit dimensionless range.

For an interaction range $\delta > 0$, coupling strength $\lambda \in (0, 1/2]$, and finite particle number $N \ge 0$, consider $N$ identical unit-mass particles with phase-space coordinates $Z_N = (z_1, \dots, z_N) \in (\R^3 \times \R^3)^N$, $z_i = (x_i, v_i)$, evolving under Newton's laws with pair potential $\Phi_{\lambda, \delta}(x) := \Phi_\lambda(x/\delta) = \lambda \phi(|x|/\delta)$:
\begin{equation}\label{eq:newton-intro}
\dot x_i(t) = v_i(t), \qquad \dot v_i(t) = -\frac{1}{\delta} \sum_{\substack{j = 1 \\ j \neq i}}^N (\nabla \Phi_\lambda)\!\left(\frac{x_i(t) - x_j(t)}{\delta}\right), \qquad 1 \le i \le N.
\end{equation}
Because $\Phi_\lambda \ge 0$ satisfies~\cite[Assumption~2.1]{OpenAI2026}, Proposition~2.2 of~\cite{OpenAI2026} guarantees a unique global phase-volume- and energy-preserving flow on all finite-energy states, with pairs remaining strictly separated when $s > 0$.

Given a nonnegative $C^1$ probability density $f_0$ on $\R^3 \times \R^3$ and an activity parameter $\mu > 0$, we draw the initial configuration from the grand-canonical ensemble with pairwise exclusion at distance $\delta$: on $D_N^\delta := \{ Z_N \in (\R^3 \times \R^3)^N : |x_i - x_j| > \delta \text{ for all } i \neq j \}$,
\begin{equation}\label{eq:gc-law}
\Prob(N = n,\; Z_n(0) \in \dd Z_n) = \frac{1}{n!} W_{0, n}^{\delta, \mu}(Z_n) \dd Z_n, \qquad
W_{0, n}^{\delta, \mu}(Z_n) := \frac{\mu^n}{\mathcal{Z}_{\delta, \mu}} f_0^{\otimes n}(Z_n) \mathbf{1}_{D_n^\delta}(Z_n),
\end{equation}
where $\mathcal{Z}_{\delta, \mu} := \sum_{n=0}^\infty \frac{\mu^n}{n!} \int_{(\R^3\times\R^3)^n} f_0^{\otimes n}(Z_n) \mathbf{1}_{D_n^\delta}(Z_n) \dd Z_n \in [1, e^\mu]$. Under the Newtonian flow~\eqref{eq:newton-intro}, the transported $n$-particle density $W_{t, n}^{\delta, \mu}$ defines, for each fixed integer $k \ge 1$, the rescaled $k$-particle factorial marginal density $F_k^{\delta, \lambda}(t, Z_k)$ characterized by
\begin{equation}\label{eq:factorial-marginal}
\int_{(\R^3 \times \R^3)^k} a(Z_k) F_k^{\delta, \lambda}(t, Z_k) \dd Z_k = \mu^{-k} \E\Bigg[ \sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(t), \dots, z_{i_k}(t)\big) \Bigg]
\end{equation}
for every bounded measurable test function $a$ on $(\R^3 \times \R^3)^k$ (with the sum empty when $N < k$).

To connect~\eqref{eq:newton-intro} with the Landau equation~\eqref{eq:landau-intro}, define the grazing scale factor $d_\lambda$ and collision rate $\alpha$:
\begin{equation}\label{eq:intro-scaling}
d_\lambda := \begin{cases} \lambda^2, & s \in [0, 1), \\ \lambda^2 |\log\lambda|, & s = 1, \end{cases}
\qquad \alpha := d_\lambda^{-1}.
\end{equation}
For the two-body scattering map $(v, v_*, b) \mapsto (v', v'_*)$ generated by $\Phi_\lambda$ on the unit impact disk $b \in (v - v_*)^\perp$, $|b| < 1$ (detailed in Section~\ref{sec:scattering}), the rescaled Boltzmann collision operator is
\begin{equation}\label{eq:intro-Qalpha}
Q_\alpha(f, g)(v) := \alpha \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < 1}} |v - v_*| \big( f(v') g(v'_*) - f(v) g(v_*) \big) \dd^2 b \dd v_*.
\end{equation}
The corresponding positive Born/Coulomb-logarithm diffusion constant is
\begin{equation}\label{eq:intro-cphi}
c_\phi := \begin{cases}
\displaystyle \int_0^1 \left( \int_p^1 \frac{p}{w} \phi'\!\left(\frac{p}{w}\right) \frac{\dd w}{\sqrt{1 - w^2}} \right)^2 p \dd p = \frac{1}{32\pi^3} \int_{\R^3} \delta(k \cdot e_1) |k|^2 |\widehat{\Phi}_1(k)|^2 \dd k, & s \in [0, 1), \\[10pt]
\psi(0)^2, & s = 1,
\end{cases}
\end{equation}
where $\Phi_1(q) := \phi(|q|)$ and $\widehat{\Phi}_1(k) = \int_{\R^3} e^{-i k \cdot q} \Phi_1(q) \dd q$. Notice that for $s = 1$, $c_\phi = \psi(0)^2$ depends only on the Coulomb charge strength $\psi(0)$ at the origin and is completely independent of the detailed shape of the Debye screening profile $\psi$ (matching the universality of the Coulomb logarithm~\cite{Landau1936, Balescu1975, LeBihanWinter2023}).

Finally, for $\gamma > 0$ and functions $h$ on $\R^3 \times \R^3$, we use the Gaussian weighted supremum norm and the spatially summable Boltzmann norm of~\cite{DHM2024, DHM2025, OpenAI2026}:
\begin{equation}\label{eq:intro-norms}
\|h\|_{\infty, \gamma} := \sup_{(x, v) \in \R^3 \times \R^3} e^{\gamma |v|^2} |h(x, v)|, \qquad
\|h\|_{\Bol, \gamma} := \sum_{k \in \Z^3} \sup_{\substack{|x - k| \le 1 \\ v \in \R^3}} e^{\gamma |v|^2} |h(x, v)|.
\end{equation}

\subsection{Statements of the main theorems}\label{subsec:theorems}

Our first main theorem establishes the far-from-equilibrium nonlinear grazing-collision limit for the spatially inhomogeneous Boltzmann equation with genuine finite-range two-body scattering.

\begin{theorem}[Nonlinear grazing-collision limit for $s \in {[0, 1]}$]\label{thm:grazing}
Let $\phi$ satisfy Assumption~\ref{ass:potential} with $s \in [0, 1]$, and let $\beta > 0$, $\delta_0 > 0$, and $T > 0$. Suppose $f \in C^1([0, T] \times \R^3 \times \R^3)$ is a nonnegative classical solution with continuous velocity derivatives up to third order of the nonlinear Coulomb Landau equation
\begin{equation}\label{eq:thm-grazing-landau}
(\partial_t + v \cdot \nabla_x) f = 2\pi c_\phi \, \QL(f, f), \qquad f|_{t=0} = f_0,
\end{equation}
satisfying
\begin{equation}\label{eq:thm-grazing-reg}
\sup_{t \in [0, T]} \sum_{|\nu| \le 3} \|\partial_v^\nu f(t)\|_{\infty, 2\beta + \delta_0} \le M_f < \infty, \qquad \|\nabla_x f_0\|_{\infty, 2\beta} < \infty.
\end{equation}
Define the consistency modulus
\begin{equation}\label{eq:intro-rate}
\eps_R(\lambda) := \begin{cases}
\lambda^{1/2}, & s = 0, \\
\lambda^{\min(1/2,\, \frac{2}{s} - 2)} \big(1 + |\log\lambda|\,\mathbf{1}_{s = 4/5}\big), & s \in (0, 1), \\
|\log\lambda|^{-1}, & s = 1.
\end{cases}
\end{equation}
Then there exist constants $\lambda_1 = \lambda_1(\phi, \beta, \delta_0, T, M_f) \in (0, 1/2]$ and $C = C(\phi, \beta, \delta_0, T, M_f) < \infty$ such that for every $\lambda \in (0, \lambda_1]$ (with $\alpha = d_\lambda^{-1}$ as in~\eqref{eq:intro-scaling}):
\begin{enumerate}[label=(\roman*)]
\item The Boltzmann Cauchy problem
\begin{equation}\label{eq:thm-grazing-boltz}
(\partial_t + v \cdot \nabla_x) g_\alpha = Q_\alpha(g_\alpha, g_\alpha), \qquad g_\alpha|_{t=0} = f_0,
\end{equation}
admits a unique nonnegative classical solution $g_\alpha \in C^1([0, T] \times \R^3 \times \R^3)$ satisfying $\sup_{t \in [0, T]} \|g_\alpha(t)\|_{\infty, 2\beta + \delta_0/4} \le 2 M_f$.
\item Throughout $[0, T]$, $g_\alpha$ approximates $f$ quantitatively in the weighted supremum norm:
\begin{equation}\label{eq:thm-grazing-conv}
\sup_{t \in [0, T]} \|g_\alpha(t) - f(t)\|_{\infty, 2\beta + \delta_0/4} \le C \, \eps_R(\lambda) \longrightarrow 0 \qquad (\lambda \downarrow 0).
\end{equation}
\item If in addition $f_0$ is a probability density with $\|f_0\|_{\Bol, 2\beta} < \infty$ and $\iint_{\R^3\times\R^3} f(t, x, v)\dd x\dd v = 1$ for all $t \in [0, T]$, then $g_\alpha(t)$ is a probability density for every $t \in [0, T]$ and
\begin{equation}\label{eq:thm-grazing-L1}
\lim_{\lambda \downarrow 0} \sup_{t \in [0, T]} \|g_\alpha(t) - f(t)\|_{L^1(\R^3 \times \R^3)} = 0.
\end{equation}
\end{enumerate}
\end{theorem}

Crucially, Theorem~\ref{thm:grazing} imposes no small-data, near-equilibrium, or spatially homogeneous restriction on $f$: it holds on any finite interval $[0, T]$ on which a smooth nonnegative Landau solution obeys~\eqref{eq:thm-grazing-reg} (for example, the hydrodynamic-regime solutions whose Gaussian velocity-derivative bounds~\eqref{eq:thm-grazing-reg} are verified directly in Sections~\ref{sec:euler-limit}--\ref{sec:nsf-limit}, as well as sufficiently smooth solutions obeying~\eqref{eq:thm-grazing-reg} within the classical near-equilibrium or local-in-time existence frameworks of~\cite{Guo2002, CarrapatosoMischler2017, HendersonSnelson2020, DuanLiuSakamotoStrain2021, DuanYangYu2022}).

Combining Theorem~\ref{thm:grazing} with the regular-lifespan Boltzmann--Grad limit of~\cite{OpenAI2026} yields our second main theorem: the derivation of the full nonlinear Coulomb Landau equation---and the Coulomb logarithm at $s = 1$---from Newton's laws.

\begin{theorem}[Nonlinear Coulomb Landau equation and Coulomb logarithm from Newton's laws]\label{thm:landau-newton}
Let $\phi$ satisfy Assumption~\ref{ass:potential} with $s \in [0, 1]$, and let $\beta > 0$, $\delta_0 > 0$, and $T > 0$. Let $f \in C^1([0, T] \times \R^3 \times \R^3)$ be a nonnegative classical probability-density solution of~\eqref{eq:thm-grazing-landau} with continuous velocity derivatives up to third order satisfying~\eqref{eq:thm-grazing-reg} and
\begin{equation}\label{eq:thm-newton-f0}
\|f_0\|_{\Bol, 2\beta} + \|\nabla_x f_0\|_{\Bol, 2\beta} < \infty.
\end{equation}
Consider the Newtonian particle system~\eqref{eq:newton-intro} started from the grand-canonical law~\eqref{eq:gc-law} with pair potential $\Phi_{\lambda, \delta}(x) = \lambda \phi(|x|/\delta)$ and physical activity
\begin{equation}\label{eq:physical-activity}
\mu = \alpha \delta^{-2} = \begin{cases}
\delta^{-2} \lambda^{-2}, & s \in [0, 1), \\
\delta^{-2} \lambda^{-2} |\log\lambda|^{-1}, & s = 1.
\end{cases}
\end{equation}
Then there exists a strictly positive threshold function $\lambda \mapsto \delta_*(\lambda)$ on $(0, \lambda_1]$ (where $\lambda_1$ is the threshold from Theorem~\ref{thm:grazing}) with $\delta_*(\lambda) \le \lambda / \alpha$ (hence $\lim_{\lambda \downarrow 0} \alpha \delta_*(\lambda) = 0$) such that along every joint limit $(\delta, \lambda) \to (0, 0)$ obeying $0 < \delta \le \delta_*(\lambda)$, the rescaled factorial marginals~\eqref{eq:factorial-marginal} satisfy, for every fixed integer $k \ge 1$,
\begin{equation}\label{eq:thm-newton-L1}
\lim_{(\delta, \lambda) \to (0, 0)} \sup_{0 \le t \le T} \big\| F_k^{\delta, \lambda}(t) - f(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = 0.
\end{equation}
Consequently, for every $a \in C^\infty_c(\R^3 \times \R^3; \R)$ and $\eta > 0$, the empirical observables converge in probability uniformly over deterministic observation times $t \in [0, T]$:
\begin{equation}\label{eq:thm-newton-emp}
\lim_{(\delta, \lambda) \to (0, 0)} \sup_{0 \le t \le T} \Prob\!\left( \left| \frac{1}{\mu} \sum_{i=1}^N a\big(z_i(t)\big) - \iint_{\R^3 \times \R^3} a(z) f(t, z) \dd z \right| > \eta \right) = 0.
\end{equation}
\end{theorem}

\begin{remark}[Scaling interpretation and independent singular Boltzmann--Grad bridge]\label{rem:scaling-djw}
In~\eqref{eq:physical-activity}, the activity-scaled volume fraction $\mu \delta^3 = \alpha \delta \le \lambda \to 0$ vanishes as $\delta \le \delta_*(\lambda)$ (and hence the random volume fraction $N \delta^3 \to 0$ in probability since $\E[N] \le \mu$), placing the regime strictly between the Boltzmann--Grad scaling ($\mu \delta^2 = 1$, $\lambda = O(1)$) and the genuine weak-coupling scaling ($\mu \delta^3 = 1$, $\lambda = \delta^{1/2}$). At the physical screened Coulomb threshold $s = 1$, the relation $\mu \delta^2 \lambda^2 |\log\lambda| = 1$ exhibits the exact Landau Coulomb logarithm $|\log\lambda|$ with universal coefficient $c_\phi = \psi(0)^2$. Moreover, at the screened Coulomb threshold $s = 1$, for any profile additionally satisfying $|\phi'(r)| > 0$ and $r\phi''(r) + 2\phi'(r) = \psi''(r) \ge 0$ on $(0, 1)$ together with $|\phi'(1 - \eta)| \gtrsim \eta^{C_{\mathrm{DJW}}}$ ($C_{\mathrm{DJW}} \ge 3$)---for example, the explicit screened Coulomb potential $\phi(r) = (1 - r)^4 r^{-1}$ on $(0, 1)$---Theorem~\ref{thm:landau-newton} also follows independently from Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} in place of~\cite{OpenAI2026}, with an explicit polynomial error bound in $\delta$ at fixed $\lambda$; see Remark~\ref{rem:djw-bridge}.
\end{remark}

We next turn to hydrodynamic limits from Newton's laws mediated by the nonlinear Coulomb Landau equation at small Knudsen number $\Kn > 0$. Because hydrodynamic equilibria (local or global Maxwellians) have infinite total mass on $\R^3$, we localize the initial datum smoothly onto expanding balls $B_{2R} \subset \R^3$ of radius $2R \to \infty$ via a radial cutoff $\chi_R(x) = \chi(x/R) \in C^\infty_c(B_{2R})$ with $0 \le \chi \le 1$ and $\chi \equiv 1$ on $B_1$. This yields a genuine finite-mass probability density on $\R^3 \times \R^3$ (after dividing by its exact mass $M_R \asymp R^3$), while our perturbed grazing stability theorem (Theorem~\ref{thm:gronwall-perturbed}) controls the spatial-cutoff residual uniformly as $R \to \infty$.

For a macroscopic density $\rho > 0$, bulk velocity $u \in \R^3$, and temperature $\theta > 0$, write the local Maxwellian
\begin{equation}\label{eq:local-maxwellian}
M[\rho, u, \theta](v) := \frac{\rho}{(2\pi \theta)^{3/2}} \exp\!\left( -\frac{|v - u|^2}{2\theta} \right), \qquad M(v) := M[1, 0, 1](v) = \frac{1}{(2\pi)^{3/2}} e^{-|v|^2/2}.
\end{equation}
Consider the compressible Euler system for $(\bar\rho, \bar u, \bar\theta)$ (with ideal-gas pressure $\bar p = \bar\rho \bar\theta$ and internal energy $\bar e = \frac{3}{2}\bar\theta$):
\begin{equation}\label{eq:euler-intro}
\begin{cases}
\partial_t \bar\rho + \divx (\bar\rho \bar u) = 0, \\
\partial_t (\bar\rho \bar u) + \divx (\bar\rho \bar u \otimes \bar u) + \nabla_x (\bar\rho \bar\theta) = 0, \\
\partial_t\!\left(\bar\rho\big(\tfrac{3}{2}\bar\theta + \tfrac{1}{2}|\bar u|^2\big)\right) + \divx\!\left(\bar\rho \bar u\big(\tfrac{5}{2}\bar\theta + \tfrac{1}{2}|\bar u|^2\big)\right) = 0.
\end{cases}
\end{equation}
Let $(\bar\rho_0, \bar u_0, \bar\theta_0)$ be smooth initial data on $\R^3$ with $\bar\rho_0 - 1, \bar u_0, \bar\theta_0 - 1 \in H^{10}(\R^3)$. For any given finite lifespan $\tau > 0$, there exists $\eta_\tau > 0$ such that whenever $\|(\bar\rho_0 - 1, \bar u_0, \bar\theta_0 - 1)\|_{H^{10}(\R^3)} \le \eta_\tau$, the Euler system~\eqref{eq:euler-intro} admits a unique smooth solution on $[0, \tau] \times \R^3$~\cite[Proposition~3.1]{DuanYangYu2022}.

\begin{theorem}[Compressible Euler limit from Newton's laws via the Coulomb Landau equation]\label{thm:euler-newton}
Let $\phi$ satisfy Assumption~\ref{ass:potential} with $s \in [0, 1]$, fix $\tau > 0$, and let $(\bar\rho, \bar u, \bar\theta)$ be a smooth solution of~\eqref{eq:euler-intro} on $[0, \tau] \times \R^3$ with $\|(\bar\rho_0 - 1, \bar u_0, \bar\theta_0 - 1)\|_{H^{10}(\R^3)} \le \eta_\tau$ sufficiently small (as in~\cite[Theorem~3.4]{DuanYangYu2022} with regularity index $N = 8$). Set $f_{0, R}(x, v) := M_R^{-1} \chi_R(x) M[\bar\rho_0(x), \bar u_0(x), \bar\theta_0(x)](v)$, where $M_R := \iint_{\R^3\times\R^3} \chi_R(x) M[\bar\rho_0, \bar u_0, \bar\theta_0]\dd x\dd v \asymp R^3$.

Then there exists a sequence of parameters $(\Kn_m, R_m, \lambda_m, \delta_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $R_m \uparrow \infty$, $\lambda_m \downarrow 0$, and $\delta_m \downarrow 0$ such that, starting the Newtonian system~\eqref{eq:newton-intro} with interaction range $\delta_m$ and pair potential $\Phi_{\lambda_m, \delta_m}$ from the grand-canonical law~\eqref{eq:gc-law} with probability density $f_{0, R_m}$ and activity
\begin{equation}\label{eq:euler-activity}
\mu_m := \frac{M_{R_m} \alpha_m}{2\pi c_\phi \Kn_m \delta_m^2}, \qquad \alpha_m := d_{\lambda_m}^{-1},
\end{equation}
the density-normalized factorial marginals $F_k^{(m)}(t) := M_{R_m}^k F_k^{\delta_m, \lambda_m}(t)$ satisfy, for every fixed radius $R_0 > 0$ and every fixed integer $k \ge 1$,
\begin{equation}\label{eq:thm-euler-conv}
\lim_{m \to \infty} \sup_{0 \le t \le \tau} \big\| F_k^{(m)}(t) - M[\bar\rho(t), \bar u(t), \bar\theta(t)]^{\otimes k} \big\|_{L^1((B_{R_0} \times \R^3)^k)} = 0.
\end{equation}
Moreover, for every $a \in C^\infty_c(\R^3 \times \R^3; \R)$ and $\eta > 0$,
\begin{equation}\label{eq:thm-euler-emp}
\lim_{m \to \infty} \sup_{0 \le t \le \tau} \Prob\!\left( \left| \frac{2\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} \sum_{i=1}^N a\big(z_i(t)\big) - \iint_{\R^3 \times \R^3} a(x, v) M[\bar\rho(t), \bar u(t), \bar\theta(t)] \dd x \dd v \right| > \eta \right) = 0.
\end{equation}
\end{theorem}

Finally, consider the incompressible Navier--Stokes--Fourier--Boussinesq system on $[0, T] \times \R^3$:
\begin{equation}\label{eq:nsf-intro}
\begin{cases}
\partial_t u + u \cdot \nabla_x u - \mu_{\mathrm{L}} \Delta_x u + \nabla_x p = 0, & \divx u = 0, \\
\partial_t \theta + u \cdot \nabla_x \theta - \kappa_{\mathrm{L}} \Delta_x \theta = 0, & \rho + \theta = 0,
\end{cases}
\end{equation}
where $\mu_{\mathrm{L}} > 0$ and $\kappa_{\mathrm{L}} > 0$ are the viscosity and thermal conductivity coefficients explicitly determined by the linearized Coulomb Landau operator $L_2$ (see~\eqref{eq:L2-Gamma2-def} and~\eqref{eq:muL-kappaL} in Section~\ref{sec:nsf-limit}). To observe the diffusive timescale directly in Newton's laws, we run~\eqref{eq:newton-intro} over kinetic time $t_{\mathrm{kin}} = t / \Kn$ (equivalently, rescaling time $t = \Kn t_{\mathrm{kin}}$ so that the diffusive Landau equation reads $\partial_t F + \Kn^{-1} v \cdot \nabla_x F = 2 \Kn^{-2} \QL(F, F)$).

\begin{theorem}[Incompressible Navier--Stokes--Fourier--Boussinesq limit from Newton's laws]\label{thm:nsf-newton}
Let $\phi$ satisfy Assumption~\ref{ass:potential} with $s \in [0, 1]$, and fix any finite time $T > 0$. Let $(u, \theta) \in C([0, T]; H^{12}(\R^3; \R^3 \times \R))$ be any smooth solution of the incompressible Navier--Stokes--Fourier--Boussinesq system~\eqref{eq:nsf-intro} on $[0, T] \times \R^3$ with $\rho = -\theta$ and pressure $p = \sum_{i, j = 1}^3 R_i R_j(u_i u_j)$ (where $R_j = (-\Delta_x)^{-1/2} \partial_{x_j}$ is the Riesz transform), started from well-prepared smooth initial data $(\rho_0, u_0, \theta_0) \in H^{12}(\R^3; \R \times \R^3 \times \R)$ obeying $\divx u_0 = 0$ and $\rho_0 + \theta_0 = 0$. For each $\Kn \in (0, \Kn_0]$ with $\Kn_0 \in (0, 1]$ small enough that $\Kn_0 \|(\rho_0, u_0, \theta_0)\|_{L^\infty(\R^3)} \le \frac{1}{8}$ and each $R \ge 1$, form the nonnegative local-Maxwellian initial density
\[
F^{\Kn}_{\mathrm{in}}(x, v) := M\big[1 + \Kn \rho_0(x),\; \Kn u_0(x),\; 1 + \Kn \theta_0(x)\big](v), \qquad f_{0, \Kn, R} := M_{\Kn, R}^{-1} \chi_R(x) F^{\Kn}_{\mathrm{in}}(x, v),
\]
with $M_{\Kn, R} := \iint_{\R^3\times\R^3} \chi_R F^{\Kn}_{\mathrm{in}} \dd x \dd v \asymp R^3$.

Then there exists a diagonal sequence $(\Kn_m, R_m, \lambda_m, \delta_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $R_m \uparrow \infty$, $\lambda_m \downarrow 0$, and $\delta_m \downarrow 0$ such that, evolving the Newtonian system~\eqref{eq:newton-intro} with range $\delta_m$, potential $\Phi_{\lambda_m, \delta_m}$, initial probability density $f_{0, \Kn_m, R_m}$, and activity
\begin{equation}\label{eq:nsf-activity}
\mu_m := \frac{M_{\Kn_m, R_m} \alpha_m}{\pi c_\phi \Kn_m \delta_m^2}, \qquad \alpha_m := d_{\lambda_m}^{-1},
\end{equation}
up to diffusive time $t_{\mathrm{kin}} = t / \Kn_m$, the rescaled microscopic fluctuation field
\begin{equation}\label{eq:nsf-fluct-field}
\zeta^{(m)}(t, \varphi) := \frac{1}{\Kn_m} \left( \frac{\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} \sum_{i=1}^N \varphi\big(z_i(t / \Kn_m)\big) - \iint_{\R^3 \times \R^3} \varphi(x, v) M(v) \dd x \dd v \right)
\end{equation}
converges in $L^2(\Prob)$ (and hence in probability), uniformly over deterministic observation times $t \in [0, T]$, to the Navier--Stokes--Fourier--Boussinesq limit for every $\varphi \in C^\infty_c(\R^3 \times \R^3; \R)$:
\begin{equation}\label{eq:thm-nsf-conv}
\begin{aligned}
\lim_{m \to \infty} \sup_{0 \le t \le T} \E\!\Bigg[ \Bigg| \zeta^{(m)}(t, \varphi)
&- \iint_{\R^3 \times \R^3} \varphi(x, v) \left( \rho(t, x) + u(t, x) \cdot v \right. \\
&\qquad \left. + \, \theta(t, x) \frac{|v|^2 - 3}{2} \right) M(v) \dd x \dd v \Bigg|^2 \Bigg] = 0.
\end{aligned}
\end{equation}
\end{theorem}

\begin{remark}[Arbitrary finite lifespans, small-data global solutions, and unprepared data]\label{rem:nsf-nonwp}
Theorem~\ref{thm:nsf-newton} imposes no smallness restriction on $(u_0, \theta_0)$ beyond the existence of a smooth solution $(u, \theta) \in C([0, T]; H^{12}(\R^3))$ of~\eqref{eq:nsf-intro} on $[0, T]$; in particular, it applies both to arbitrary large smooth initial data on their finite local regular lifespan $[0, T]$ and to global small smooth initial data in $H^{12}(\R^3)$ (for which~\eqref{eq:nsf-intro} admits a unique global solution on every $[0, T]$). Our proof constructs the single-species diffusive Coulomb Landau solution $F^{\Kn} = M + \Kn \sqrt{M}(f_0 + \Kn f_1 + \Kn g^{\Kn})$ directly by a self-contained finite-time Hilbert-expansion energy closure in Section~\ref{sec:nsf-limit}, bypassing two-species plasma systems and whole-space compactness arguments altogether. Formally, for non-well-prepared initial data violating $\divx u_0 = 0$ or $\rho_0 + \theta_0 = 0$, $O(1)$ fast acoustic modes propagate with speed of order $\Kn^{-1}$ (specifically $\sqrt{5/3}/\Kn$ in the linearized acoustic system) outside the well-prepared Hilbert regime, which would require a separate dispersive or local-compactness analysis of acoustic waves. As in Theorem~\ref{thm:euler-newton}, the limit in~\eqref{eq:thm-nsf-conv} is a qualitative diagonal limit (without an explicit joint rate in $\delta_m$ relative to $\Kn_m, R_m, \lambda_m$), because $\delta_m$ is chosen after $(\Kn_m, R_m, \lambda_m)$ via~\cite[Theorem~A]{OpenAI2026}.
\end{remark}

\subsection{Idea of the proof and organization of the paper}\label{subsec:overview}

The main analytical obstacle in deriving the nonlinear Landau equation via the Boltzmann equation is that the grazing-collision limit $Q_\alpha \to 2\pi c_\phi \QL$ must be closed \emph{nonlinearly and far from equilibrium} in a strong norm compatible with the Boltzmann--Grad theorem~\cite{OpenAI2026}. Standard $L^2$-hypocoercive or relative-entropy approaches fail away from Maxwellian equilibria because $Q_\alpha(h, g_\alpha)$ is a jump operator of order $\alpha \to \infty$ whose loss frequency $\nu_\alpha[g_\alpha](v) = O(\alpha \vbr{v})$ grows at most linearly with $\alpha \to \infty$, while the reference Landau solution $f$ provides no global coercivity around itself.

Our proof overcomes this obstacle through four interlocking mechanisms:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Outgoing Jacobian cancellation (Section~\ref{sec:scattering}).} Fix $v \in \R^3$ and change variables from incoming $(v_*, b)$ to outgoing $(v'_*, \tilde b)$ in the gain operator $Q_\alpha^+(h, g_\alpha)$. Setting $u = v'_* - v$, $\rho = |u| = r \cos(\theta/2)$, and $\eta = 4\lambda/r^2$, direct differentiation of the exact scattering integral proves $|\eta \partial_\eta \theta - \theta| \le C \eta^2 K(p)^2$. Consequently, the radial flux Jacobian ratio satisfies $\mathcal{J}(r, p) = \frac{r^3 \dd r}{\rho^3 \dd \rho} = 1 + O((\eta K(p))^3)$: both the $O(\eta)$ and the critical $O(\eta^2)$ terms cancel identically. We call this mechanism \emph{outgoing Jacobian cancellation} (paired in Section~\ref{sec:grazing-stability} with an azimuth-independent outgoing grazing cutoff and exact outgoing energy transfer). Moreover, because $\rho = r\cos(\theta/2) \le r$ holds globally, strong-deflection preimages can never fold into the grazing outgoing domain $\Gout^0(v)$, making $\Phi_v : \Gin^0(v) \to \Gout^0(v)$ a global $C^1$ diffeomorphism.
\item \emph{Exact outgoing energy transfer, azimuthal averaging, and Gr\"onwall comparison without attainment (Section~\ref{sec:grazing-stability}).} Because $\hat v = v' - v = \rho \tan(\theta/2)\tilde\omega$ is orthogonal to $u = v'_* - v$, the energy transfer satisfies $|v|^2 - |v'|^2 = |v'_*|^2 - |v_*|^2 = -2\rho\tan(\theta/2)(v'_*\cdot\tilde\omega) - \rho^2\tan^2(\theta/2)$ with \emph{zero dependence on $|v|$}. Defining the grazing cutoff $\Gout(v)$ purely in $(\rho, v'_*, p)$---independently of the outgoing azimuth $\tilde\omega$---exact azimuthal averaging kills the $O(\lambda)$ linear term (via the modified Bessel function $I_0$), matching the gain coefficient to the loss frequency $\nu_\alpha[g_\alpha](v)$ up to an $\alpha$-independent $O(1)$ error for every fixed $s \in [0, 1]$. The same $\tilde\omega$-averaging controls $Q_\alpha(\widetilde F, h)$ without loss of Gaussian weight, while splitting at $p_{\mathrm{cut}}(r) = (C_0 \lambda / r)^{1/s}$ (for $s > 0$, or $p_{\mathrm{cut}} = 0$ for $s = 0$) solely on $r > 1$ controls the consistency error $R_\alpha(\widetilde F)$ uniformly in $\|\cdot\|_{\infty, \gamma(t)}$. Finally, a linearly decreasing Gaussian weight $\gamma(t) = 2\beta + \frac{\delta_0}{2} - \kappa_0 t$ combined with $\vbr{v}^2 e^{\gamma(t)|v|^2}$ decay kills leakage from $|v| = \infty$ and closes the perturbed Gr\"onwall estimate (Theorem~\ref{thm:gronwall-perturbed}) without assuming attainment of $\sup_{x,v}$.
\item \emph{Fixed-$\alpha$ classical $C^1_{t,x,v}$ continuation and exact rescaling to Newton's laws (Section~\ref{sec:classical-newton}).} At fixed $\alpha$, the shifted coordinate $z = v - v_*$ commutes $\nabla_x$ and $\nabla_v$ cleanly past $Q_\alpha$ without ever differentiating the scattering angle $\theta(p, 4\lambda/|z|^2)$, yielding nonnegative $C^1_{t,x,v}$ solutions for all $s \in [0, 1]$ that continue globally to $[0, T]$ via Theorem~\ref{thm:gronwall-perturbed}. A probability-preserving rescaling $(x, t) = (\alpha^{1/2} y, \alpha^{1/2} s)$ maps $g_\alpha$ verbatim to the Boltzmann--Grad theorem~\cite[Theorem~A]{OpenAI2026}, proving Theorem~\ref{thm:landau-newton}.
\item \emph{Finite-mass expanding-ball localization for fluid limits (Sections~\ref{sec:euler-limit} and~\ref{sec:nsf-limit}).} Multiplying a smooth hydrodynamic Landau solution $F^{\Kn}$ by $\chi_R(x)$ produces a compactly supported approximate solution $\widetilde F_R = \chi_R F^{\Kn}$ whose residual $\Res_R$ vanishes uniformly in $\|\cdot\|_{\infty, \gamma(t)}$ as $R \to \infty$ (at fixed $\Kn$) because $F^{\Kn} - M \to 0$ uniformly in $t$ as $|x| \to \infty$. For the compressible Euler limit (Section~\ref{sec:euler-limit}), we verify the $C^3_{v, 2\beta+\delta_0}$ hypothesis directly from Duan--Yang--Yu~\cite{DuanYangYu2022} with $N = 8$. For the incompressible Navier--Stokes--Fourier--Boussinesq limit (Section~\ref{sec:nsf-limit}), we prove the anisotropic $\sigma$-norm equivalence, weighted velocity-derivative coercivity of $L_2$, and rapid Schwartz decay of the Burnett inverse profiles directly from the explicit coercivity of~\cite{Mouhot2006}, construct the single-species diffusive Coulomb Landau solution $F^{\Kn} = M + \Kn\sqrt{M}(f_0 + \Kn f_1 + \Kn g^{\Kn})$ directly on $[0, T] \times \R^3 \times \R^3$ via a self-contained finite-time Hilbert-expansion energy closure and Picard--Lions continuation, and establish global nonnegativity and weighted $C^3_{v, 2\beta+\delta_0}$ bounds before executing the diagonal limit.
\end{enumerate}

\section{Two-body scattering, the outgoing diffeomorphism, and energy transfer}\label{sec:scattering}

Throughout this section we fix $s \in [0, 1]$ and a radial finite-range repulsive potential $\Phi_\lambda(q) = \lambda \phi(|q|)$ ($\lambda \in (0, 1/2]$), where
\begin{equation}\label{eq:potential-class}
\phi(r) = \psi(r) r^{-s} \quad (r > 0), \qquad \phi(r) = 0 \quad (r \ge 1),
\end{equation}
for a nonincreasing function $\psi \in C^2([0, \infty))$ satisfying $\psi(0) > 0$, $\supp(\psi) \subset [0, 1]$, $\psi(1) = \psi'(1) = \psi''(1) = 0$, and additionally $\psi'(0) = 0$ when $s = 0$ (with $\Phi_\lambda(0) := \lambda \psi(0)$ for $s = 0$, and $\Phi_\lambda(0) := +\infty$ for $s > 0$). Note that $\Phi_\lambda \ge 0$ is thermodynamically stable (with stability constant $B = 0$), belongs to $C^2(\R^3)$ for $s = 0$ (since $\psi'(r)/r \to \psi''(0)$ as $r \downarrow 0$), and belongs to $C^2(\R^3 \setminus \{0\})$ with $\Phi_\lambda(q) \to +\infty$ as $q \to 0$ for $s \in (0, 1]$; moreover, since $\psi \ge 0$ is nonincreasing with $\psi(0) > 0$ and $\psi(1) = 0$, $\phi$ decreases strictly on an open subinterval of $(0, 1)$, ensuring $c_\phi > 0$ in \eqref{eq:cphi-def}. For $p \in (0, 1)$ we define
\begin{equation}\label{eq:K-def}
K(p) := \sup_{p < R < 1} \big\{ |\phi(R)|,\, R|\phi'(R)|,\, R^2|\phi''(R)| \big\}.
\end{equation}
Differentiating $\phi(R) = \psi(R) R^{-s}$ directly gives $K(p) \le C_K p^{-s}$ for all $p \in (0, 1)$, where $C_K := \|\psi''\|_\infty + 3\|\psi'\|_\infty + 2\|\psi\|_\infty < \infty$. We set
\begin{equation}\label{eq:d-alpha-def}
d_\lambda := \begin{cases} \lambda^2, & s \in [0, 1), \\ \lambda^2 |\log \lambda|, & s = 1, \end{cases}
\qquad \alpha := d_\lambda^{-1}.
\end{equation}

In relative coordinates $q = x_1 - x_2$, $z = v - v_*$, $r = |z| > 0$, $\hat z = z/r$, the microscopic pair dynamics $\dot x_1 = v_1$, $\dot v_1 = -\nabla \Phi_\lambda(x_1 - x_2)$, $\dot x_2 = v_2$, $\dot v_2 = \nabla \Phi_\lambda(x_1 - x_2)$ reduces to $q'' = -2\nabla \Phi_\lambda(q)$ with conserved relative energy $\frac{1}{4}|q'|^2 + \lambda\phi(|q|) = \frac{1}{4} r^2$ and angular momentum $|q \times q'| = r p$, where $b \in z^\perp$, $p = |b| \in (0, 1)$, and $\omega = b/p \in \Sphere^1_{\hat z}$ denote the impact vector, impact parameter, and incoming azimuthal unit vector. Setting the dimensionless coupling parameter
\begin{equation}\label{eq:eta-def}
\eta := \frac{4\lambda}{r^2},
\end{equation}
the radial motion obeys $\dot R^2 / r^2 = 1 - p^2/R^2 - \eta \phi(R)$, with unique turning radius $R_{\min} = R_{\min}(p, \eta) \in [p, \infty)$ solving $1 - p^2/R_{\min}^2 - \eta\phi(R_{\min}) = 0$ (uniqueness follows from $\phi' \le 0$ and $p > 0$). The outgoing relative velocity is
\begin{equation}\label{eq:zprime}
z' = v' - v'_* = (\cos\theta)\, z + (\sin\theta)\, r\omega, \qquad |z'| = r,
\end{equation}
with deflection angle
\begin{equation}\label{eq:theta-integral}
\theta(p, \eta) = \pi - 2 \int_{R_{\min}}^\infty \frac{p \dd R}{R^2 \sqrt{1 - \frac{p^2}{R^2} - \eta \phi(R)}}.
\end{equation}
The outgoing velocities $v' = \frac{v+v_*}{2} + \frac{1}{2} z'$, $v'_* = \frac{v+v_*}{2} - \frac{1}{2} z'$ determine the rescaled Boltzmann operator
\begin{equation}\label{eq:Qalpha-def}
Q_\alpha(p_1, p_2)(v) := \alpha \int_{\R^3} \int_{\substack{b \in (v-v_*)^\perp \\ |b| < 1}} |v - v_*| \big( p_1(v') p_2(v'_*) - p_1(v) p_2(v_*) \big) \dd^2 b \dd v_*.
\end{equation}
We denote the canonical Coulomb Landau operator by
\begin{equation}\label{eq:QL-def}
\QL(p_1, p_2)(v) := \nabla_v \cdot \int_{\R^3} \frac{\Pperp_{v - v_*}}{|v - v_*|} \big( p_2(v_*) \nabla_v p_1(v) - p_1(v) \nabla_{v_*} p_2(v_*) \big) \dd v_*,
\end{equation}
where $\Pperp_z := I_3 - \hat z \otimes \hat z$ for $z \neq 0$.

\subsection{Exact scattering-angle asymptotics and \texorpdfstring{$\eta$}{eta}-derivative bounds}

Define the rectilinear Born impulse function
\begin{equation}\label{eq:I-born}
I(p) := -\int_p^1 \frac{p \phi'(R)}{\sqrt{R^2 - p^2}} \dd R = -\int_p^1 \frac{p}{w} \phi'\!\left(\frac{p}{w}\right) \frac{\dd w}{\sqrt{1 - w^2}} \ge 0, \qquad p \in (0, 1),
\end{equation}
and the positive diffusion constant
\begin{equation}\label{eq:cphi-def}
c_\phi := \begin{cases}
\displaystyle \int_0^1 I(p)^2 p \dd p = \frac{1}{32\pi^3} \int_{\R^3} \delta(k \cdot e_1) |k|^2 |\widehat{\Phi}_1(k)|^2 \dd k, & s \in [0, 1), \\[10pt]
\psi(0)^2, & s = 1,
\end{cases}
\end{equation}
where $\Phi_1(q) := \phi(|q|)$ and $\widehat{\Phi}_1(k) = \int_{\R^3} e^{-ik \cdot q} \Phi_1(q) \dd q$.

\begin{lemma}[Scattering angle, $\eta$-derivative, and moments]\label{lem:scattering-angle}
Let $\phi$ satisfy \eqref{eq:potential-class} with $s \in [0, 1]$, and let $c_0 := \frac{1}{12}$.
\begin{enumerate}
\item For all $p \in (0, 1)$ and $\eta > 0$, one has $\theta(p, \eta) \in [0, \pi)$ and
\begin{equation}\label{eq:theta-w-rep}
\theta(p, \eta) = \int_p^1 \frac{-R \eta \phi'(R)}{1 - \eta \phi(R) - \frac{1}{2} R \eta \phi'(R)} \frac{\dd w}{\sqrt{1 - w^2}},
\end{equation}
where $R = R(w, p, \eta) \in [p/w, \infty)$ is the unique solution of $R^2(1 - \eta\phi(R)) = p^2/w^2$.
\item Whenever $p \in (0, 1)$ and $\eta K(p) \le c_0$, the map $\eta \mapsto \theta(p, \eta)$ is $C^1$ and satisfies
\begin{align}
0 \le \theta(p, \eta) &\le \frac{2\pi}{3} \eta K(p), \label{eq:theta-upper} \\
|\theta(p, \eta) - \eta I(p)| &\le 2\pi\, \eta^2 K(p)^2, \label{eq:theta-born} \\
|\eta \partial_\eta \theta(p, \eta) - \theta(p, \eta)| &\le 3\pi\, \eta^2 K(p)^2. \label{eq:theta-eta-deriv}
\end{align}
\item There exists $C = C(\phi) < \infty$ such that for all $\eta \in (0, c_0 / C_K]$ (equivalently $r \ge K_0 \sqrt\lambda$ with $K_0 := \sqrt{4 C_K / c_0}$):
\begin{align}
\left| \int_0^1 \sin^2\!\left(\frac{\theta(p,\eta)}{2}\right) p \dd p - \frac{c_\phi}{4} \eta^2 \right| &\le C \eta^{\min(3,\, 2/s)} \big(1 + |\log\eta|\mathbf{1}_{s = 2/3}\big), \qquad s \in [0, 1), \label{eq:mom-sub} \\
\left| \int_0^1 \sin^2\!\left(\frac{\theta(p,\eta)}{2}\right) p \dd p - \frac{c_\phi}{4} \eta^2 |\log \eta| \right| &\le C \eta^2, \qquad s = 1, \label{eq:mom-coulomb} \\
\int_0^1 \sin^3\!\left(\frac{\theta(p,\eta)}{2}\right) p \dd p &\le C \eta^{\min(3,\, 2/s)} \big(1 + |\log\eta|\mathbf{1}_{s = 2/3}\big), \qquad s \in [0, 1], \label{eq:mom-third}
\end{align}
with the convention $\min(3, 2/s) = 3$ for $s = 0$, where $\frac{c_\phi}{4} \eta^2 = 4 c_\phi \lambda^2 / r^4$ and $\frac{c_\phi}{4}\eta^2 |\log\eta| = 4 c_\phi \lambda^2 |\log\lambda|/r^4 + O(\lambda^2(1 + |\log r|)/r^4)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For fixed $p \in (0, 1)$ and $\eta > 0$, define $w(R) := \frac{p}{R\sqrt{1 - \eta\phi(R)}}$ on $[R_{\min}, \infty)$. Since $\phi \ge 0$, $\phi' \le 0$, and $1 - \eta\phi(R) > 0$ on $[R_{\min}, \infty)$ (at $R_{\min}$, $1 - \eta\phi(R_{\min}) = p^2/R_{\min}^2 > 0$), differentiation yields
\[
\frac{\dd w}{\dd R} = -\frac{p}{R^2\sqrt{1 - \eta\phi(R)}} \cdot \frac{1 - \eta\phi(R) - \frac{1}{2} R\eta\phi'(R)}{1 - \eta\phi(R)} < 0.
\]
Hence $w$ maps $[R_{\min}, \infty)$ strictly decreasingly onto $(0, 1]$. Moreover, $1 - \frac{p^2}{R^2} - \eta\phi(R) = (1 - \eta\phi(R))(1 - w^2)$ and $\int_0^1 \frac{\dd w}{\sqrt{1-w^2}} = \frac{\pi}{2}$, so substituting $R \mapsto w$ into \eqref{eq:theta-integral} gives
\[
\theta(p, \eta) = 2 \int_0^1 \left(1 - \frac{1 - \eta\phi(R)}{1 - \eta\phi(R) - \frac{1}{2} R\eta\phi'(R)}\right) \frac{\dd w}{\sqrt{1 - w^2}} = \int_0^1 \frac{-R\eta\phi'(R)}{1 - \eta\phi(R) - \frac{1}{2} R\eta\phi'(R)} \frac{\dd w}{\sqrt{1 - w^2}}.
\]
Because $R(w, p, \eta) = \frac{p}{w\sqrt{1 - \eta\phi(R)}} \ge \frac{p}{w}$, we have $R > 1$ whenever $w \in (0, p)$, so $\phi'(R) = 0$ on $(0, p)$ and the lower limit restricts to $w = p$, proving \eqref{eq:theta-w-rep}. Since $-R\eta\phi'(R) \ge 0$ and $1 - \eta\phi(R) > 0$, the first fraction lies strictly in $[0, 2)$, whence $\theta(p, \eta) \in [0, \pi)$.

(2) Fix $p \in (0, 1)$ and assume $\eta K(p) \le c_0 = \frac{1}{12}$. Write $N := -R\eta\phi'(R) \ge 0$, $D := 1 - \eta\phi(R) + \frac{1}{2} N$, and $G := N/D$. Since $R \ge p$ and $\eta\phi(R) \le \eta K(p) \le \frac{1}{12}$, we have $D \ge \frac{11}{12} > \frac{3}{4}$ and $0 \le G \le \frac{4}{3} \eta K(p)$, integrating to \eqref{eq:theta-upper}.

To prove \eqref{eq:theta-born}, set $R_0 := p/w \in [p, 1]$ for $w \in [p, 1]$. Then $R = R_0 (1 - \eta\phi(R))^{-1/2}$ satisfies $0 \le R - R_0 \le R_0 \eta \phi(R) \le R_0 \eta K(p)$ (using $(1 - t)^{-1/2} - 1 \le t$ on $[0, 1/4]$). Since $\phi \in C^2((0, \infty))$, the mean value theorem gives
\[
|R\phi'(R) - R_0 \phi'(R_0)| \le (R - R_0) \sup_{\xi \in [R_0, R]} \frac{|\xi\phi'(\xi) + \xi^2\phi''(\xi)|}{\xi} \le 2 \eta K(p)^2.
\]
Also $|G - N| = N \frac{|\eta\phi(R) - \frac{1}{2} N|}{D} \le 2 \eta^2 K(p)^2$. Combining both bounds gives $|G(R, \eta) - (-R_0 \eta \phi'(R_0))| \le 4 \eta^2 K(p)^2$, and integrating against $\frac{\dd w}{\sqrt{1 - w^2}}$ yields \eqref{eq:theta-born}.

To prove \eqref{eq:theta-eta-deriv}, differentiate $R^2(1 - \eta\phi(R)) = p^2/w^2$ implicitly in $\eta$ (valid since $\partial_R [R^2(1 - \eta\phi(R))] = 2R D > 0$ and $\phi \in C^2((0, \infty))$):
\[
\frac{1}{R} \partial_\eta R = \frac{\phi(R)}{2 D} \in \left[0, \frac{2}{3} K(p)\right].
\]
Hence
\[
\eta \partial_\eta N - N = -\eta^2 \big(R\phi'(R) + R^2\phi''(R)\big) \frac{\phi(R)}{2 D}, \qquad |\eta \partial_\eta N - N| \le \frac{4}{3} \eta^2 K(p)^2,
\]
and
\[
|\partial_\eta D| = \left| -\phi(R) - \frac{1}{2} R\phi'(R) - \eta \left(\frac{3}{2} R\phi'(R) + \frac{1}{2} R^2\phi''(R)\right) \frac{\phi(R)}{2D} \right| \le \frac{11}{6} K(p).
\]
In particular $|\partial_\eta G| \le \frac{5}{2} K(p)$ uniformly in $w \in [p, 1]$, justifying differentiation under the integral sign in \eqref{eq:theta-w-rep}, and
\[
|\eta \partial_\eta G - G| = \left| \frac{\eta \partial_\eta N - N}{D} - \frac{\eta N \partial_\eta D}{D^2} \right| \le \left(\frac{16}{9} + \frac{88}{27}\right) \eta^2 K(p)^2 < 6 \eta^2 K(p)^2.
\]
Integrating against $\frac{\dd w}{\sqrt{1 - w^2}}$ gives \eqref{eq:theta-eta-deriv}.

(3) Set $p_0 := (C_K \eta / c_0)^{1/s}$ for $s \in (0, 1]$ and $p_0 := 0$ for $s = 0$; by hypothesis $p_0 \le 1$. On $p \in (0, p_0)$ (present only for $s > 0$), $\sin^2(\theta/2) \le 1$ and $I(p) \le C p^{-s}$, so $\int_0^{p_0} \sin^2(\theta/2) p \dd p \le \frac{1}{2} p_0^2 \le C \eta^{2/s}$, and for $s \in (0, 1)$, $\int_0^{p_0} \eta^2 I(p)^2 p \dd p \le C \eta^2 p_0^{2 - 2s} \le C \eta^{2/s}$. On $p \in [p_0, 1]$, we have $\eta K(p) \le c_0$, so \eqref{eq:theta-upper}--\eqref{eq:theta-born} give
\[
\left| \sin^2\!\left(\frac{\theta}{2}\right) - \frac{1}{4}\eta^2 I(p)^2 \right| \le C \theta^4 + C \eta I(p) |\theta - \eta I(p)| + C |\theta - \eta I(p)|^2 \le C \eta^3 K(p)^3 \le C \eta^3 p^{-3s}.
\]
Integrating $p^{1 - 3s}$ over $[p_0, 1]$ yields $O(\eta^3)$ for $s \in [0, 2/3)$, $O(\eta^3(1 + |\log\eta|))$ for $s = 2/3$, $O(\eta^3 p_0^{2-3s}) = O(\eta^{2/s})$ for $s \in (2/3, 1)$, and $O(\eta^3 p_0^{-1}) = O(\eta^2)$ for $s = 1$. Since $\sin^3(\theta/2) \le C \eta^3 p^{-3s}$ on $[p_0, 1]$ and $\int_0^{p_0} p \dd p = \frac{1}{2} p_0^2 \le C \eta^{2/s}$, the same integration proves \eqref{eq:mom-sub} and \eqref{eq:mom-third}.

Finally, for $s = 1$, since $\psi \in C^2([0, 1])$, we have $-R\phi'(R) = \frac{\psi(0)}{R} + O(1)$ uniformly on $(0, 1]$, hence
\[
I(p) = \int_p^1 \left(\frac{\psi(0) w}{p} + O(1)\right) \frac{\dd w}{\sqrt{1 - w^2}} = \frac{\psi(0)}{p} \sqrt{1 - p^2} + O(1) = \frac{\psi(0)}{p} + O(1),
\]
so $\frac{1}{4}\eta^2 \int_{p_0}^1 I(p)^2 p \dd p = \frac{1}{4} \eta^2 \psi(0)^2 \log(1/p_0) + O(\eta^2) = \frac{1}{4} \psi(0)^2 \eta^2 |\log\eta| + O(\eta^2)$, proving \eqref{eq:mom-coulomb} with $c_\phi = \psi(0)^2$. For $s \in [0, 1)$, letting $F(x_\perp) := \int_{\R} \Phi_1(y e_1 + x_\perp)\dd y$ on $e_1^\perp \cong \R^2$ gives $\nabla_\perp F(x_\perp) = -2 I(|x_\perp|)\frac{x_\perp}{|x_\perp|}$ and $\widehat F(k_\perp) = \widehat\Phi_1(0, k_\perp)$; two-dimensional Plancherel's theorem then yields
\[
\int_0^1 I(p)^2 p \dd p = \frac{1}{8\pi} \int_{\R^2} |\nabla_\perp F(x_\perp)|^2 \dd x_\perp = \frac{1}{32\pi^3} \int_{\R^3} \delta(k \cdot e_1) |k|^2 |\widehat\Phi_1(k)|^2 \dd k,
\]
establishing \eqref{eq:cphi-def} (matching the Plancherel calculation in \cite[Section 3.2, p.~15]{LeBihanWinter2023}, which gives $c_\phi = \mathcal{I}/(32\pi^3)$ where $\mathcal{I} := \int_{\R^3} \delta(k \cdot e_1) |k|^2 |\widehat\Phi_1(k)|^2 \dd k$; note that the summary displays \cite[Eq.~(2.7)]{LeBihanWinter2023} and \cite[Eq.~(2.20), Theorem~2]{LeBihan2026} print $2\pi c = \mathcal{I}/(8\pi)$, i.e.\ $c = \mathcal{I}/(16\pi^2)$---a factor of $2\pi$ larger---\cite[Eq.~(2.6)]{LeBihanWinter2023} prints $f(0)$ without the square in the Coulomb case whereas their p.~11 proof uses $f(0)^2$, and \cite[Eq.~(1.3) and Theorem~2.2]{LeBihanWinter2023} carry differing overall $2\pi$ operator prefactors, making the self-contained derivation above essential).
\end{proof}

\subsection{The outgoing diffeomorphism and exact Jacobian cancellation}

Fix $v \in \R^3$. For $v_* \in \R^3 \setminus \{v\}$ and $b = p \omega \in (v - v_*)^\perp$ with $p \in (0, 1)$, $\omega \in \Sphere^1_{\hat z}$, set $u := v'_* - v$ and $\rho := |u|$. Using \eqref{eq:zprime}, we have
\begin{equation}\label{eq:u-vhat-defs}
u = v'_* - v = -\frac{z + z'}{2} = \rho \hat u, \qquad \hat v := v' - v = \frac{z' - z}{2} = r \sin\!\left(\frac{\theta}{2}\right) \tilde\omega,
\end{equation}
where
\begin{equation}\label{eq:rho-frame}
\rho = r\, c(\eta, p), \qquad c(\eta, p) := \cos\!\left(\frac{\theta(p, \eta)}{2}\right) \in (0, 1],
\end{equation}
and $(\hat u, \tilde\omega)$ is the orthonormal pair
\begin{equation}\label{eq:out-frame}
\hat u := -\cos\!\left(\frac{\theta}{2}\right) \hat z - \sin\!\left(\frac{\theta}{2}\right) \omega \in \Sphere^2, \qquad
\tilde\omega := -\sin\!\left(\frac{\theta}{2}\right) \hat z + \cos\!\left(\frac{\theta}{2}\right) \omega \in \Sphere^1_{\hat u}.
\end{equation}
Define the outgoing map $\Phi_v(v_*, b) := (v'_*, \tilde b)$, where $v'_* = v + u$ and $\tilde b := p \tilde\omega \in u^\perp$. Set $C_0 := 4 C_K / c_0$ and $K_0 := \sqrt{C_0}$, and define the grazing outgoing domain
\begin{equation}\label{eq:G0-out}
\Gout^0(v) := \left\{ (v'_*, \tilde b) : \rho = |v'_* - v| > K_0 \sqrt\lambda,\quad p = |\tilde b| \in (0, 1),\quad \frac{C_0 \lambda}{\rho^2} < p^s \right\},
\end{equation}
with the convention $p^0 = 1$ for $s = 0$ (so for $s = 0$ the third inequality is automatic from $\rho > K_0 \sqrt\lambda$). Let $\Gin^0(v) := \Phi_v^{-1}(\Gout^0(v))$.

\begin{lemma}[Global outgoing diffeomorphism and $O(\eta^3)$ Jacobian cancellation]\label{lem:outgoing-diffeo}
Let $c_0 = \frac{1}{12}$, $C_0 = 4 C_K / c_0$, and $K_0 = \sqrt{C_0}$. For every fixed $v \in \R^3$:
\begin{enumerate}
\item Every $(v_*, b) \in \Gin^0(v)$ satisfies $r = |v - v_*| \ge \rho > K_0 \sqrt\lambda$ and $\eta K(p) < c_0$.
\item The map $\Phi_v : \Gin^0(v) \to \Gout^0(v)$ is a global $C^1$ diffeomorphism. For each fixed $p \in (0, 1)$, $r \mapsto \rho(r, p) = r c(4\lambda/r^2, p)$ satisfies
\begin{equation}\label{eq:drho-dr}
\partial_r \rho = c - 2\eta c_\eta \ge \frac{1}{2}, \qquad \frac{r}{\sqrt{2}} \le \rho \le r \qquad \text{whenever } \eta K(p) \le c_0.
\end{equation}
\item The collision measure transforms on $\Gin^0(v) \leftrightarrow \Gout^0(v)$ as
\begin{equation}\label{eq:measure-transform}
|v - v_*| \dd^2 b \dd v_* = \mathcal{J}(r, p)\, |v'_* - v| \dd^2 \tilde b \dd v'_*, \qquad \mathcal{J}(r, p) := \frac{1}{c^3 (c - 2\eta c_\eta)},
\end{equation}
where $\mathcal{J}$ depends only on $(\rho, p)$ (independent of $\tilde\omega \in \Sphere^1_{\hat u}$) and satisfies the $\eta^2$-cancelling bound
\begin{equation}\label{eq:J-cancel}
|\mathcal{J}(r, p) - 1| \le C_\mathcal{J} \big(\eta K(p)\big)^3 \le C_\mathcal{J}' \frac{\lambda^3}{\rho^6 p^{3s}} \qquad \text{on } \Gout^0(v),
\end{equation}
for constants $C_\mathcal{J}, C_\mathcal{J}'$ depending only on $\phi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Because $\theta \in [0, \pi)$, \eqref{eq:rho-frame} yields $\rho = r \cos(\theta/2) \le r$ globally for all $(v_*, b)$. Hence $(v'_*, \tilde b) = \Phi_v(v_*, b) \in \Gout^0(v)$ implies $r \ge \rho > K_0 \sqrt\lambda$ and $\eta K(p) \le \frac{4\lambda C_K}{r^2 p^s} \le \frac{4\lambda C_K}{\rho^2 p^s} = \frac{c_0 C_0 \lambda}{\rho^2 p^s} < c_0$.

(2) Fix $p \in (0, 1)$ and set $r_0(p) := \sqrt{C_0 \lambda / p^s}$, so $r \ge r_0(p) \iff \frac{4\lambda C_K}{r^2 p^s} \le c_0$, which implies $\eta K(p) \le c_0$. Since $r \partial_r \eta = -2\eta$ and $c_\eta = -\frac{1}{2} \sin(\theta/2) \theta_\eta$, we compute
\[
\partial_r \rho = c - 2\eta c_\eta = \cos\!\left(\frac{\theta}{2}\right) + \sin\!\left(\frac{\theta}{2}\right) (\eta \theta_\eta).
\]
By \eqref{eq:theta-upper} and \eqref{eq:theta-eta-deriv} with $c_0 = \frac{1}{12}$, we have $0 \le \theta \le \frac{\pi}{18}$, $\cos(\theta/2) \ge 0.99 > \frac{1}{\sqrt{2}}$, and $|\eta \theta_\eta| \le \theta + 3\pi c_0^2 \le 0.25$, so $\partial_r \rho \ge 0.99 - 0.03 > \frac{1}{2}$, proving \eqref{eq:drho-dr}. Moreover, on compact subintervals of $p \in (0, 1)$ with $\eta K(p) < c_0$, local $C^1$ dependence of $\theta(p, \eta)$ on $p$ follows from the same implicit equation $R^2(1 - \eta\phi(R)) = p^2/w^2$ (giving $\frac{1}{R}\partial_p R = (1 - \eta\phi(R))/(pD)$ uniformly bounded on $w \in [p, 1]$, while the integrand in \eqref{eq:theta-w-rep} vanishes identically on $(0, p]$ where $R \ge 1$ and extends $C^1$-continuously across $R = 1$ since $\psi(1) = \psi'(1) = \psi''(1) = 0$). Thus $r \mapsto \rho(r, p)$ is a strictly increasing $C^1$ diffeomorphism from $[r_0(p), \infty)$ onto $[\rho_0(p), \infty)$ with $\rho_0(p) = \rho(r_0(p), p) \le r_0(p)$. Since $\rho > r_0(p) \ge \rho_0(p)$ on $\Gout^0(v)$ and no point with $r < r_0(p)$ can map to $\rho > r_0(p)$ by (1), $r = r(\rho, p)$ is uniquely and $C^1$-smoothly determined by $(\rho, p)$ on $\Gout^0(v)$.

For fixed $(r, p)$, the angle $\theta = \theta(p, 4\lambda/r^2)$ is constant, and \eqref{eq:out-frame} maps $(\hat z, \omega) \in T^1 \Sphere^2 \cong SO(3)$ to $(\hat u, \tilde\omega) \in T^1 \Sphere^2$ by right-multiplication with a fixed element of $SO(3)$. Hence $\Phi_v : \Gin^0(v) \to \Gout^0(v)$ is a global $C^1$ diffeomorphism, and by right-invariance of Haar measure on $SO(3)$,
\[
\dd\sigma(\hat z) \dd\varphi(\omega) = \dd\sigma(\hat u) \dd\tilde\varphi(\tilde\omega).
\]

(3) Using $v_* = v - r\hat z$ and $v'_* = v + \rho \hat u$, we have $|v - v_*| \dd^2 b \dd v_* = r^3 \dd r \dd\sigma(\hat z)\, p \dd p \dd\varphi(\omega)$ and $|v'_* - v| \dd^2 \tilde b \dd v'_* = \rho^3 \dd\rho \dd\sigma(\hat u)\, p \dd p \dd\tilde\varphi(\tilde\omega)$. Since $\rho = \rho(r, p)$ is independent of $(\hat z, \omega)$, the transformation is triangular and yields \eqref{eq:measure-transform} with
\[
\mathcal{J}(r, p)^{-1} = \frac{\rho^3}{r^3} \partial_r \rho = c^3 (c - 2\eta c_\eta).
\]
Writing $x := \theta/2 \in [0, \pi/36]$, we use the exact trigonometric decomposition
\[
c^3(c - 2\eta c_\eta) - 1 = \big(\cos^4 x + 2x \cos^3 x \sin x - 1\big) + \cos^3 x \sin x\, (\eta \theta_\eta - \theta).
\]
Since $1 - \frac{3}{2} x^2 \le \cos^3 x \le 1$ and $1 \le \frac{x}{\sin x} \le 1 + \frac{1}{3} x^2$ on $[0, \pi/4]$ (interpreting $x/\sin x = 1$ at $x = 0$ by continuity), we have $\big|\frac{x}{\sin x}\cos^3 x - 1\big| \le 2 x^2$, and therefore
\[
\big|\cos^4 x + 2x \cos^3 x \sin x - 1\big| = \left| \sin^4 x + 2\sin^2 x \left(\frac{x}{\sin x} \cos^3 x - 1\right) \right| \le 5 x^4.
\]
Combining this with \eqref{eq:theta-upper} and \eqref{eq:theta-eta-deriv} gives $|c^3(c - 2\eta c_\eta) - 1| \le C (\eta K(p))^3$. Since $c^3(c - 2\eta c_\eta) \ge (0.99)^3 \cdot \frac{1}{2} > \frac{1}{3}$ on $\Gout^0(v)$ and $r \ge \rho$, inverting yields \eqref{eq:J-cancel}.
\end{proof}

\subsection{Exact outgoing energy-transfer identity}

\begin{lemma}[Outgoing energy-transfer identity]\label{lem:energy-transfer}
For every elastic pair encounter $(v, v_*, b) \mapsto (v', v'_*, \tilde b)$ with $\theta \in [0, \pi)$ and $u = v'_* - v = \rho \hat u$, $\hat v = v' - v$:
\begin{equation}\label{eq:vhat-out}
\hat v = \rho \tan\!\left(\frac{\theta}{2}\right) \tilde\omega, \qquad u \cdot \hat v = 0, \qquad v_* = v'_* + \hat v, \qquad v \cdot \hat v = v'_* \cdot \hat v,
\end{equation}
and the exact energy transfer is completely independent of $|v|$ at fixed $(v'_*, \rho, \theta, \tilde\omega)$:
\begin{equation}\label{eq:energy-transfer}
|v|^2 - |v'|^2 = |v'_*|^2 - |v_*|^2 = -2 \rho \tan\!\left(\frac{\theta}{2}\right) (v'_* \cdot \tilde\omega) - \rho^2 \tan^2\!\left(\frac{\theta}{2}\right).
\end{equation}
Moreover, for every $\tau \in [0, 1]$,
\begin{equation}\label{eq:midpoint-energy}
|v|^2 - |v + \tau\hat v|^2 = -2\tau (v'_* \cdot \hat v) - \tau^2 |\hat v|^2 \le 2 |v'_*| |\hat v|.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:u-vhat-defs}--\eqref{eq:out-frame}, $\hat v = r \sin(\theta/2)\tilde\omega = \rho \tan(\theta/2)\tilde\omega$, and $\hat u \cdot \tilde\omega = 0$ gives $u \cdot \hat v = 0$. Momentum conservation $v' + v'_* = v + v_*$ gives $v_* - v'_* = v' - v = \hat v$, and $v \cdot \hat v = (v'_* - u)\cdot \hat v = v'_* \cdot \hat v$. Kinetic energy conservation $|v|^2 + |v_*|^2 = |v'|^2 + |v'_*|^2$ then yields
\[
|v|^2 - |v'|^2 = |v'_*|^2 - |v_*|^2 = |v'_*|^2 - |v'_* + \hat v|^2 = -2 v'_* \cdot \hat v - |\hat v|^2,
\]
which is \eqref{eq:energy-transfer}. Finally, $|v|^2 - |v + \tau \hat v|^2 = -2\tau (v \cdot \hat v) - \tau^2 |\hat v|^2 = -2\tau (v'_* \cdot \hat v) - \tau^2 |\hat v|^2 \le 2|v'_*| |\hat v|$.
\end{proof}

\section{Weighted grazing stability and quantitative consistency}\label{sec:grazing-stability}

In this section we establish the core analytic engine for the nonlinear grazing limit: a same-exponent weighted stability estimate for $h := g_\alpha - \widetilde F$ and a quantitative consistency estimate for $R_\alpha(\widetilde F) := Q_\alpha(\widetilde F, \widetilde F) - 2\pi c_\phi \QL(\widetilde F, \widetilde F)$, valid for every fixed $s \in [0, 1]$ uniformly in $\lambda$ and $v$ (including the Debye-screened Coulomb threshold $s = 1$ with the Coulomb logarithm). Throughout, we use the Gaussian weighted supremum norm
\[
\|q\|_{\infty, \gamma} := \sup_{(x, v) \in \R^3 \times \R^3} e^{\gamma |v|^2} |q(x, v)|, \qquad \gamma > 0,
\]
and write $\vbr{w} := (1 + |w|^2)^{1/2}$.

\subsection{The \texorpdfstring{$\tilde\omega$}{azimuth}-independent grazing cutoff}

Fix $\gamma \in [\gamma_{\min}, \gamma_{\max}]$ with $0 < \gamma_{\min} \le \gamma_{\max} < \infty$, and fix $v \in \R^3$. Recall $c_0 = \frac{1}{12}$, $C_0 = 4 C_K / c_0$, and $K_0 = \sqrt{C_0}$ from Lemma~\ref{lem:outgoing-diffeo}. On $\Gout^0(v)$ we have $\cos(\theta/2) \ge \frac{1}{\sqrt{2}}$ and $\theta \le \frac{2\pi}{3}\eta K(p) \le \frac{8\pi C_K \lambda}{3 \rho^2 p^s}$, hence
\begin{equation}\label{eq:vhat-bound-G0}
|\hat v| = \rho \tan\!\left(\frac{\theta}{2}\right) \le \frac{C_1 \lambda}{\rho p^s} \qquad \text{on } \Gout^0(v), \qquad C_1 := 4\pi C_K.
\end{equation}
Set $\eps_0 := \min\!\left(\frac{1}{2}, \frac{1}{4\gamma_{\max}}\right)$. For each fixed $v \in \R^3$, define the outgoing grazing set
\begin{equation}\label{eq:Gout-def}
\Gout(v) := \left\{ (v'_*, \tilde b) \in \Gout^0(v) : \frac{C_1 \lambda \vbr{v'_*}}{\eps_0 \rho} < p^s \right\},
\end{equation}
where again $p^0 = 1$ for $s = 0$, and define its preimage and complements
\begin{equation}\label{eq:Gin-Bin-def}
\Gin(v) := \Phi_v^{-1}(\Gout(v)), \qquad \Bin(v) := (\R^3 \times B_1) \setminus \Gin(v), \qquad \Bout(v) := (\R^3 \times B_1) \setminus \Gout(v),
\end{equation}
where $\R^3 \times B_1$ denotes the bundle $\{ (w, b) : w \in \R^3,\, b \in (v - w)^\perp,\, |b| < 1 \}$. Crucially, the membership condition $(v'_*, \tilde b) \in \Gout(v)$ depends only on $(\rho, v'_*, p)$ and is completely independent of the outgoing azimuthal angle $\tilde\omega \in \Sphere^1_{\hat u}$, while on $\Gout(v)$ equation \eqref{eq:vhat-bound-G0} gives $|\hat v| \vbr{v'_*} \le \eps_0$.

\begin{lemma}[Complement tail bound on $\Bin(v)$ and $\Bout(v)$]\label{lem:complement-tail}
There exists a finite constant $C_{\mathrm{tail}} = C_{\mathrm{tail}}(\phi, \gamma_{\min}, \gamma_{\max})$, independent of $\lambda \in (0, 1/2]$ and $v \in \R^3$, such that for every $\gamma \in [\gamma_{\min}, \gamma_{\max}]$,
\begin{equation}\label{eq:Bin-Bout-bound}
\alpha \iint_{\Bin(v)} |v - v_*| e^{-\gamma |v_*|^2} \dd^2 b \dd v_* + \alpha \iint_{\Bout(v)} |v - w| e^{-\gamma |w|^2} \dd^2 \tilde b \dd w \le C_{\mathrm{tail}}.
\end{equation}
\end{lemma}

\begin{proof}
We first characterize $\Bin(v)$ purely in incoming variables $(v_*, b)$. Let $(v_*, b) \in \Bin(v)$ with $r = |v - v_*|$ and $p = |b| \in (0, 1)$. Suppose $r > 2 K_0 \sqrt\lambda$ and $p^s > \frac{2 C_0 \lambda}{r^2}$. Then $\eta K(p) \le \frac{4 C_K \lambda}{r^2 p^s} < \frac{c_0}{2} < c_0$, so by \eqref{eq:drho-dr} we have $\rho \ge \frac{r}{\sqrt{2}} > K_0 \sqrt\lambda$ and $\frac{C_0 \lambda}{\rho^2} \le \frac{2 C_0 \lambda}{r^2} < p^s$, whence $(v'_*, \tilde b) \in \Gout^0(v)$. Since $(v_*, b) \notin \Gin(v)$, the third condition in \eqref{eq:Gout-def} must fail:
\[
p^s \le \frac{C_1 \lambda \vbr{v'_*}}{\eps_0 \rho} \le \frac{\sqrt{2} C_1 \lambda}{\eps_0 r} \big(\vbr{v_*} + |\hat v|\big).
\]
Using $|\hat v| \le \frac{C_1 \lambda}{\rho p^s} \le \frac{\sqrt{2} C_1 \lambda}{r p^s}$ and multiplying by $p^s$ yields the quadratic inequality
\[
(p^s)^2 \le \frac{\sqrt{2} C_1 \lambda \vbr{v_*}}{\eps_0 r} p^s + \frac{2 C_1^2 \lambda^2}{\eps_0 r^2}.
\]
Any positive number satisfying $X^2 \le a_1 X + a_2$ ($a_1, a_2 \ge 0$) obeys $X \le a_1 + \sqrt{a_2}$; since $\vbr{v_*} \ge 1$ and $\eps_0 \le \frac{1}{2}$, it follows that
\[
p^s \le \frac{C_2 \lambda \vbr{v_*}}{\eps_0 r}, \qquad C_2 := \sqrt{2} C_1 + \sqrt{2} C_1 = 2\sqrt{2} C_1.
\]
Therefore $\Bin(v) \subset E_1 \cup E_2 \cup E_3$, where (writing $w$ for $v_*$ and $r = |v - w|$)
\begin{align*}
E_1 &:= \{ r \le 2 K_0 \sqrt\lambda \}, \\
E_2 &:= \{ r > 2 K_0 \sqrt\lambda,\; p^s \le 2 C_0 \lambda / r^2 \} \quad (\text{empty for } s = 0), \\
E_3 &:= \{ r > 2 K_0 \sqrt\lambda,\; p^s \le C_2 \lambda \vbr{w} / (\eps_0 r) \},
\end{align*}
and the exact same inclusion holds for $\Bout(v)$ (with $K_0$, $C_0$, $C_1$ in place of $2 K_0$, $2 C_0$, $C_2$). We bound the integral $\alpha \iint_{E_j} r e^{-\gamma |w|^2} \dd^2 b \dd w$ for $j = 1, 2, 3$:
\begin{itemize}
\item On $E_1$: $\alpha \int_{r \le 2 K_0 \sqrt\lambda} \pi r \dd w = 4\pi^2 \alpha \int_0^{2K_0\sqrt\lambda} r^3 \dd r = 16\pi^2 K_0^4 \alpha \lambda^2 \le \frac{16\pi^2 K_0^4}{\log 2}$ (since $\alpha\lambda^2 = 1$ for $s < 1$, and $\alpha\lambda^2 = |\log\lambda|^{-1} \le (\log 2)^{-1}$ for $s = 1$ and $\lambda \in (0, 1/2]$).
\item On $E_2$ ($s \in (0, 1]$): the disk area in $b$ is at most $\pi (2 C_0 \lambda / r^2)^{2/s}$. For $s \in (0, 1)$, $\alpha = \lambda^{-2}$ and $4/s - 3 > 1$, so
\[
\alpha \iint_{E_2} r e^{-\gamma|w|^2} \dd^2 b \dd w \le C \lambda^{\frac{2}{s} - 2} \int_{2 K_0 \sqrt\lambda}^\infty r^{3 - \frac{4}{s}} \dd r = C' K_0^{4 - \frac{4}{s}}.
\]
For $s = 1$, $\alpha = (\lambda^2 |\log\lambda|)^{-1}$, and splitting $r \le 1$ versus $r > 1$ gives
\begin{align*}
\alpha \iint_{E_2} r e^{-\gamma|w|^2} \dd^2 b \dd w
&\le \frac{C}{|\log\lambda|} \int_{r > 2 K_0 \sqrt\lambda} \frac{e^{-\gamma|w|^2}}{r^3} \dd w \\
&\le \frac{C}{|\log\lambda|} \left( 4\pi \log_+\frac{1}{2K_0\sqrt\lambda} + \left(\frac{\pi}{\gamma}\right)^{3/2} \right) \le C(\phi, \gamma_{\min}).
\end{align*}
\item On $E_3$: for $s = 0$, $p^0 = 1 \le \frac{C_2 \lambda \vbr{w}}{\eps_0 r}$ together with $r > 2 K_0 \sqrt\lambda$ implies both $r \le \frac{C_2 \lambda \vbr{w}}{\eps_0}$ and $\vbr{w} > \frac{2\eps_0 K_0}{C_2 \sqrt\lambda}$, so
\[
\alpha \iint_{E_3} r e^{-\gamma|w|^2} \dd^2 b \dd w \le \frac{\pi C_2}{\eps_0 \lambda} \int_{\vbr{w} > \frac{2\eps_0 K_0}{C_2\sqrt\lambda}} \vbr{w} e^{-\gamma|w|^2} \dd w \le C(\phi, \gamma_{\min}, \gamma_{\max}).
\]
For $s \in (0, 1)$, let $\tau := \min(\frac{1}{2}, \frac{1}{s} - 1) > 0$. Using the elementary inequality $\min(1, x^{2/s}) \le x^{2 + \tau}$ for all $x \ge 0$ (as $2/s \ge 2 + \tau$), we obtain
\[
\alpha \iint_{E_3} r e^{-\gamma|w|^2} \dd^2 b \dd w \le \pi \lambda^\tau \left(\frac{C_2}{\eps_0}\right)^{2+\tau} \int_{\R^3} \frac{\vbr{w}^{2+\tau}}{|v - w|^{1+\tau}} e^{-\gamma|w|^2} \dd w \le C(\phi, \gamma_{\min}, \gamma_{\max}) \lambda^\tau.
\]
For $s = 1$, using $\min(1, x^2) \le x^2$ gives
\[
\alpha \iint_{E_3} r e^{-\gamma|w|^2} \dd^2 b \dd w \le \frac{\pi C_2^2}{\eps_0^2 |\log\lambda|} \int_{\R^3} \frac{\vbr{w}^2}{|v - w|} e^{-\gamma|w|^2} \dd w \le \frac{C(\phi, \gamma_{\min}, \gamma_{\max})}{|\log\lambda|}.
\]
\end{itemize}
Summing the bounds for $E_1, E_2, E_3$ proves \eqref{eq:Bin-Bout-bound}.
\end{proof}

\subsection{Same-exponent pointwise estimates for \texorpdfstring{$Q_\alpha(h, g)$ and $Q_\alpha(f, h)$}{Q\_alpha(h, g) and Q\_alpha(f, h)}}

Throughout this subsection, for bounded measurable representatives on $\R^3$ (continuous in all our applications), $\|H\|_\infty := \sup_{v \in \R^3} |H(v)|$ and $\|q\|_{\infty, \gamma} := \sup_{v \in \R^3} e^{\gamma|v|^2}|q(v)|$ denote actual pointwise suprema. For a nonnegative measurable function $g$ with $\|g\|_{\infty, \gamma} \le A < \infty$ and a measurable function $h$ with bounded $H(v) := e^{\gamma|v|^2} h(v)$, split $e^{\gamma|v|^2} Q_\alpha(h, g)(v) = G_\alpha[H](v) - \nu_\alpha[g](v) H(v)$, where
\begin{align}
\nu_\alpha[g](v) &:= \alpha \iint_{\R^3 \times B_1} |v - v_*| g(v_*) \dd^2 b \dd v_* \ge 0, \label{eq:nu-alpha-def} \\
G_\alpha[H](v) &:= \alpha \iint_{\R^3 \times B_1} |v - v_*| e^{\gamma(|v'_*|^2 - |v_*|^2)} g(v'_*) H(v') \dd^2 b \dd v_*. \label{eq:G-alpha-def}
\end{align}

\begin{proposition}[Pointwise weighted bound for $Q_\alpha(h, g)$]\label{prop:Qhg}
Let $s \in [0, 1]$, $\gamma \in [\gamma_{\min}, \gamma_{\max}]$, $g \ge 0$ with $\|g\|_{\infty, \gamma} \le A$, and $H(v) = e^{\gamma|v|^2} h(v)$ bounded. There exists $C_1' = C_1'(\phi, \gamma_{\min}, \gamma_{\max}) < \infty$, independent of $\lambda \in (0, 1/2]$ and $v \in \R^3$, such that
\begin{equation}\label{eq:Qhg-pointwise}
\big| G_\alpha[H](v) \big| \le \Big( \nu_\alpha[g](v) + C_1' A \Big) \|H\|_\infty \qquad \forall v \in \R^3.
\end{equation}
\end{proposition}

\begin{proof}
Since $g \ge 0$, pulling $\|H\|_\infty$ out of \eqref{eq:G-alpha-def} and splitting $\R^3 \times B_1 = \Gin(v) \sqcup \Bin(v)$ gives
\[
|G_\alpha[H](v)| \le \|H\|_\infty \Big( I_{\mathrm{in}}(v) + I_{\mathrm{out}}(v) \Big),
\]
where
\begin{align*}
I_{\mathrm{in}}(v) &:= \alpha \iint_{\Bin(v)} |v - v_*| e^{\gamma(|v'_*|^2 - |v_*|^2)} g(v'_*) \dd^2 b \dd v_*, \\
I_{\mathrm{out}}(v) &:= \alpha \iint_{\Gin(v)} |v - v_*| e^{\gamma(|v'_*|^2 - |v_*|^2)} g(v'_*) \dd^2 b \dd v_*.
\end{align*}
On $\Bin(v)$, $e^{\gamma(|v'_*|^2 - |v_*|^2)} g(v'_*) = e^{-\gamma|v_*|^2} \big(e^{\gamma|v'_*|^2} g(v'_*)\big) \le A e^{-\gamma|v_*|^2}$, so Lemma~\ref{lem:complement-tail} yields $I_{\mathrm{in}}(v) \le C_{\mathrm{tail}} A$.

On $\Gin(v)$, change variables via the global $C^1$ diffeomorphism $\Phi_v : \Gin(v) \to \Gout(v)$ of Lemma~\ref{lem:outgoing-diffeo}. By \eqref{eq:measure-transform}, \eqref{eq:energy-transfer}, and the $\tilde\omega$-independence of $\Gout(v)$, $\mathcal{J}$, $\rho\tan(\theta/2)$, and $g(v'_*)$,
\[
I_{\mathrm{out}}(v) = \alpha \iint_{\Gout(v)} |u| \mathcal{J}(r(\rho, p), p)\, g(v'_*) \left[ \frac{1}{2\pi} \int_{\Sphere^1_{\hat u}} e^{-2\gamma\rho\tan(\theta/2)(v'_*\cdot\tilde\omega) - \gamma\rho^2\tan^2(\theta/2)} \dd\tilde\varphi(\tilde\omega) \right] \dd^2 \tilde b \dd v'_*.
\]
On $\Gout(v)$, we have $a := 2\gamma \rho \tan(\theta/2) |v'_*| \le 2\gamma_{\max} \eps_0 \le \frac{1}{2}$. Dropping the nonpositive term $-\gamma\rho^2\tan^2(\theta/2) \le 0$ and expanding the modified Bessel integral over $\tilde\omega \in \Sphere^1_{\hat u}$ (whose odd moments vanish identically),
\[
\frac{1}{2\pi} \int_{\Sphere^1_{\hat u}} e^{-2\gamma\rho\tan(\theta/2)(v'_*\cdot\tilde\omega)} \dd\tilde\varphi(\tilde\omega) = \sum_{m=0}^\infty \frac{(a_\perp/2)^{2m}}{(m!)^2} \le e^{a^2/4} \le 1 + \frac{1}{2} a^2 = 1 + 2\gamma^2 \rho^2 \tan^2\!\left(\frac{\theta}{2}\right) |v'_*|^2,
\]
where $a_\perp := 2\gamma\rho\tan(\theta/2) |\Pperp_u v'_*| \le a \le \frac{1}{2}$. Writing $\mathcal{J}(1 + \frac{1}{2} a^2) = 1 + (\mathcal{J} - 1) + \frac{1}{2}\mathcal{J} a^2$, the leading $1$ produces
\[
\alpha \iint_{\Gout(v)} |v'_* - v| g(v'_*) \dd^2 \tilde b \dd v'_* \le \nu_\alpha[g](v)
\]
because $g \ge 0$ and $\Gout(v) \subset \R^3 \times B_1$. It remains to bound the two excess integrals using $g(v'_*) \le A e^{-\gamma|v'_*|^2}$ and $\mathcal{J} \le 3$:
\begin{enumerate}
\item \emph{Jacobian excess.} By \eqref{eq:J-cancel}, $|\mathcal{J} - 1| \le C_\mathcal{J}' \frac{\lambda^3}{\rho^6 p^{3s}}$ on $\Gout(v)$. Integrating $p^{1-3s}$ over $p \in [(C_0\lambda/\rho^2)^{1/s}, 1]$ (or $(0, 1)$ for $s = 0$):
\begin{itemize}
\item For $s = 0$: at most $C \alpha \lambda^3 A \int_{\rho > K_0\sqrt\lambda} \rho^{-5} \dd v'_* = 4\pi C \lambda A \frac{1}{2 K_0^2 \lambda} = \frac{2\pi C A}{K_0^2}$.
\item For $s \in (0, 2/3)$: $\int_0^1 p^{1-3s} \dd p < \infty$, giving $O(K_0^{-2} A)$ as for $s = 0$.
\item For $s = 2/3$: since $\int_{(C_0\lambda/\rho^2)^{3/2}}^1 p^{-1} \dd p = \frac{3}{2} \log\big(\rho^2/(C_0\lambda)\big)$, setting $\rho = \sqrt\lambda\, y$ gives
\[
C \alpha \lambda^3 A \int_{\rho > K_0\sqrt\lambda} \rho^{-5} \log\!\left(\frac{\rho^2}{C_0\lambda}\right) \dd v'_* = 4\pi C A \int_{K_0}^\infty y^{-3} \log\!\left(\frac{y^2}{C_0}\right) \dd y \le C' A.
\]
\item For $s \in (2/3, 1)$: $\int_{(C_0\lambda/\rho^2)^{1/s}}^1 p^{1-3s} \dd p \le C (C_0\lambda/\rho^2)^{\frac{2}{s}-3}$, so $\frac{\lambda^3}{\rho^6} \int p^{1-3s} \dd p \le C (\lambda/\rho^2)^{2/s}$, which integrates over $\rho > K_0\sqrt\lambda$ against $\alpha \rho e^{-\gamma|v'_*|^2}$ to $O(A)$ exactly as in $E_2$ of Lemma~\ref{lem:complement-tail}.
\item For $s = 1$: $\int_{C_0\lambda/\rho^2}^1 p^{-2} \dd p \le \frac{\rho^2}{C_0 \lambda}$, so $\frac{\lambda^3}{\rho^6} \int p^{-2} \dd p \le \frac{\lambda^2}{C_0 \rho^4}$, integrating against $\alpha \rho e^{-\gamma|v'_*|^2} = (\lambda^2|\log\lambda|)^{-1} \rho e^{-\gamma|v'_*|^2}$ to $\frac{C A}{|\log\lambda|} \int_{\rho > K_0\sqrt\lambda} \rho^{-3} e^{-\gamma|v'_*|^2} \dd v'_* \le C(\phi, \gamma_{\min}) A$.
\end{itemize}
\item \emph{Second-order weight excess.} By \eqref{eq:vhat-bound-G0}, $\rho^2 \tan^2(\theta/2) \le \frac{C_1^2 \lambda^2}{\rho^2 p^{2s}}$ on $\Gout(v)$.
\begin{itemize}
\item For $s \in [0, 1)$, $\int_0^1 p^{1-2s} \dd p = \frac{1}{2(1-s)} < \infty$, so the excess is at most
\[
C \alpha \lambda^2 \gamma^2 A \int_{\R^3} \frac{|v'_*|^2}{|v - v'_*|} e^{-\gamma|v'_*|^2} \dd v'_* \le C(\phi, \gamma_{\min}, \gamma_{\max}) A.
\]
\item For $s = 1$, $\int_{C_0\lambda/\rho^2}^1 p^{-1} \dd p = \log\!\left(\frac{\rho^2}{C_0 \lambda}\right) \le |\log(C_0\lambda)| + 2 \log_+ \rho$. Since $\sup_{\rho > 1} \frac{\log \rho}{\rho} = \frac{1}{e} < 1$, we have $\frac{|\log(C_0\lambda)| + 2\log_+ \rho}{\rho |\log\lambda|} \le C\left(\frac{1}{\rho} + 1\right)$ uniformly for all $\rho > 0$ and $\lambda \in (0, 1/2]$, whence the excess is bounded by
\[
C \gamma^2 A \int_{\R^3} \left(\frac{1}{|v - v'_*|} + 1\right) |v'_*|^2 e^{-\gamma|v'_*|^2} \dd v'_* \le C(\phi, \gamma_{\min}, \gamma_{\max}) A.
\]
\end{itemize}
\end{enumerate}
Combining these bounds proves \eqref{eq:Qhg-pointwise}.
\end{proof}

\begin{proposition}[Pointwise weighted bound for $Q_\alpha(f, h)$]\label{prop:Qfh}
Let $s \in [0, 1]$, $\gamma \in [\gamma_{\min}, \gamma_{\max}]$, and suppose $f \in C^2_v(\R^3)$ satisfies $\sum_{|\nu| \le 2} \|\partial_v^\nu f\|_{\infty, \gamma} \le M_f < \infty$. There exists $C_2' = C_2'(\phi, \gamma_{\min}, \gamma_{\max}) < \infty$, independent of $\lambda \in (0, 1/2]$ and $v \in \R^3$, such that for every bounded $H(v) = e^{\gamma|v|^2} h(v)$,
\begin{equation}\label{eq:Qfh-pointwise}
e^{\gamma|v|^2} \big| Q_\alpha(f, h)(v) \big| \le C_2' M_f \|H\|_\infty \qquad \forall v \in \R^3.
\end{equation}
\end{proposition}

\begin{proof}
Write
\[
e^{\gamma|v|^2} Q_\alpha(f, h)(v) = \alpha \iint_{\R^3 \times B_1} |v - v_*| \Big( e^{\gamma|v|^2} f(v') e^{-\gamma|v'_*|^2} H(v'_*) - e^{\gamma|v|^2} f(v) e^{-\gamma|v_*|^2} H(v_*) \Big) \dd^2 b \dd v_*.
\]
Split the gain integral over $\Gin(v) \sqcup \Bin(v)$ and the loss integral over $\Gout(v) \sqcup \Bout(v)$ (identifying the dummy variable $v_*$ in the loss integral with $w = v'_*$).
\begin{itemize}
\item On $\Bin(v)$, kinetic energy conservation gives $e^{\gamma|v|^2} |f(v')| e^{-\gamma|v'_*|^2} \le M_f e^{\gamma(|v|^2 - |v'|^2 - |v'_*|^2)} = M_f e^{-\gamma|v_*|^2}$, so Lemma~\ref{lem:complement-tail} bounds the gain integral on $\Bin(v)$ by $C_{\mathrm{tail}} M_f \|H\|_\infty$.
\item On $\Bout(v)$, $e^{\gamma|v|^2} |f(v)| \le M_f$, so Lemma~\ref{lem:complement-tail} bounds the loss integral on $\Bout(v)$ by $C_{\mathrm{tail}} M_f \|H\|_\infty$.
\item On $\Gin(v) \leftrightarrow \Gout(v)$, change variables via $\Phi_v$ in the gain integral and pair both terms at the same $w = v + u = v'_*$:
\[
\mathcal{I}_{\mathcal{G}}(v) := \alpha \iint_{\Gout(v)} |u| e^{-\gamma|w|^2} H(w) \left[ \frac{1}{2\pi} \int_{\Sphere^1_{\hat u}} \Big( \mathcal{J}\, e^{\gamma|v|^2} f(v + \hat v) - e^{\gamma|v|^2} f(v) \Big) \dd\tilde\varphi(\tilde\omega) \right] \dd^2 \tilde b \dd w.
\]
Write $\mathcal{J} f(v + \hat v) - f(v) = (\mathcal{J} - 1) f(v + \hat v) + (f(v + \hat v) - f(v))$. On $\Gout(v)$, $|\hat v| \vbr{w} \le \eps_0$, so \eqref{eq:midpoint-energy} gives $|v|^2 - |v + \tau\hat v|^2 \le 2\eps_0$ for all $\tau \in [0, 1]$, whence $e^{\gamma|v|^2} |\partial_v^\nu f(v + \tau \hat v)| \le e^{2\gamma\eps_0} M_f$ for all $|\nu| \le 2$. In particular:
\begin{enumerate}
\item The Jacobian error $(\mathcal{J} - 1) e^{\gamma|v|^2} f(v + \hat v)$ is bounded by $e^{2\gamma\eps_0} M_f |\mathcal{J} - 1|$, which integrates against $\alpha |u| e^{-\gamma|w|^2} \|H\|_\infty$ to $\le C M_f \|H\|_\infty$ by the exact calculation in step (1) of the proof of Proposition~\ref{prop:Qhg}.
\item By Taylor's theorem,
\[
f(v + \hat v) - f(v) = \nabla_v f(v) \cdot \hat v + \int_0^1 (1 - \tau) D^2_v f(v + \tau\hat v)[\hat v, \hat v] \dd\tau.
\]
Because $\hat v = \rho \tan(\theta/2)\tilde\omega$ and $\rho\tan(\theta/2)$ is independent of $\tilde\omega$, the linear term $\nabla_v f(v) \cdot \hat v$ integrates to \emph{exact zero} over $\tilde\omega \in \Sphere^1_{\hat u}$. The quadratic remainder satisfies
\[
e^{\gamma|v|^2} \left| \int_0^1 (1-\tau) D^2_v f(v + \tau\hat v)[\hat v, \hat v] \dd\tau \right| \le \frac{1}{2} e^{2\gamma\eps_0} M_f \rho^2 \tan^2\!\left(\frac{\theta}{2}\right),
\]
which integrates against $\alpha |u| e^{-\gamma|w|^2} \|H\|_\infty$ to $\le C(\phi, \gamma_{\min}, \gamma_{\max}) M_f \|H\|_\infty$ by the exact calculation in step (2) of the proof of Proposition~\ref{prop:Qhg}.
\end{enumerate}
\end{itemize}
Summing the three contributions gives \eqref{eq:Qfh-pointwise}.
\end{proof}

\subsection{Quantitative consistency error \texorpdfstring{$R_\alpha(f) = Q_\alpha(f, f) - 2\pi c_\phi \QL(f, f)$}{R\_alpha(f)}}

\begin{proposition}[Quantitative weighted consistency]\label{prop:consistency}
Let $s \in [0, 1]$, $\gamma > 0$, $\delta_0 > 0$, and suppose $f \in C^3_v(\R^3)$ satisfies $\sum_{|\nu| \le 3} \|\partial_v^\nu f\|_{\infty, \gamma + \delta_0} \le M_f < \infty$. Set
\begin{equation}\label{eq:epsR-rate}
\eps_R(\lambda) := \begin{cases}
\lambda^{1/2} = \alpha^{-1/4}, & s = 0, \\
\lambda^{\min(1/2,\, 2/s - 2)} \big(1 + |\log\lambda|\mathbf{1}_{s = 4/5}\big), & s \in (0, 1), \\
|\log\lambda|^{-1}, & s = 1.
\end{cases}
\end{equation}
Then there exists $C_3' = C_3'(\phi, \gamma, \delta_0) < \infty$, independent of $\lambda \in (0, \lambda_0]$ where $\lambda_0 := \min(\frac{1}{2}, (2 C_0)^{-1})$, such that
\begin{equation}\label{eq:consistency-bound}
\| Q_\alpha(f, f) - 2\pi c_\phi \QL(f, f) \|_{\infty, \gamma} \le C_3' M_f^2 \, \eps_R(\lambda).
\end{equation}
\end{proposition}

\begin{proof}
Write $P(v, v_*) := f(v) f(v_*)$ and $D := \nabla_v - \nabla_{v_*}$. For every $z = v - v_* \neq 0$, let $a(z) := \Pperp_z / |z|$, so $\operatorname{div}_z a(z) = -2 z / |z|^3$. Integrating $+\int a(v - v_*) : (\nabla_{v_*} D P) \dd v_*$ by parts in $v_*$ yields the identity
\begin{equation}\label{eq:QL-expanded}
2\pi c_\phi \QL(f, f)(v) = 2\pi c_\phi \int_{\R^3} \Big( -\frac{4 z}{|z|^3} \cdot (D P)(v, v_*) + \frac{\Pperp_z}{|z|} : (D^2 P)(v, v_*) \Big) \dd v_*.
\end{equation}
Note that for all $|\nu| \le 3$, $|D^\nu P(v, v_*)| \le C M_f^2 e^{-(\gamma+\delta_0)(|v|^2 + |v_*|^2)}$, so multiplying by $e^{\gamma|v|^2}$ leaves the uniform damping factor $e^{-\delta_0 |v|^2} e^{-(\gamma+\delta_0)|v_*|^2}$. We split the $v_*$-integral of $R_\alpha(f) = Q_\alpha(f, f) - 2\pi c_\phi \QL(f, f)$ into three regions ($r = |v - v_*|$, $r_* := K_0 \sqrt\lambda$ with $K_0 = \sqrt{4 C_K / c_0}$):

\medskip
\noindent\emph{Region 1: $r \le r_* = K_0 \sqrt\lambda$.}
The Landau integral \eqref{eq:QL-expanded} over $r \le r_*$ is bounded after multiplication by $e^{\gamma|v|^2}$ by $C M_f^2 \int_0^{r_*} (r^{-2} + r^{-1}) r^2 \dd r \le C M_f^2 r_* = O(M_f^2 \lambda^{1/2})$. For the Boltzmann integral, along the segment $(v + \tau \hat v, v_* - \tau \hat v)$ ($\tau \in [0, 1]$), energy conservation $(v - v_*)\cdot \hat v = -|\hat v|^2$ gives the exact identity
\begin{equation}\label{eq:segment-energy}
|v + \tau \hat v|^2 + |v_* - \tau \hat v|^2 = |v|^2 + |v_*|^2 - 2\tau(1 - \tau)|\hat v|^2 \ge |v|^2 + |v_*|^2 - \frac{1}{2} |\hat v|^2.
\end{equation}
On $r \le r_* \le 1$, we have $|\hat v| \le r \le 1$, so by the mean value theorem
\[
e^{\gamma|v|^2} |f(v + \hat v) f(v_* - \hat v) - f(v) f(v_*)| \le C M_f^2 e^{\frac{1}{2}(\gamma+\delta_0)} r \, e^{-\delta_0 |v|^2} e^{-(\gamma+\delta_0)|v_*|^2}.
\]
Integrating against $\alpha \pi r \dd v_*$ over $r \le r_*$ gives at most $C M_f^2 \alpha r_*^5 = C M_f^2 K_0^5 \lambda^{1/2}$ ($s < 1$) and $O(M_f^2 \lambda^{1/2}/|\log\lambda|)$ ($s = 1$).

\medskip
\noindent\emph{Region 2: $r_* < r \le 1$ (all $p \in (0, 1)$).}
Here $|\hat v| \le r \le 1$ holds for \emph{all} $p \in (0, 1)$, so by \eqref{eq:segment-energy} the 3rd-order Taylor expansion
\begin{equation}\label{eq:taylor3}
f(v+\hat v)f(v_*-\hat v) - f(v)f(v_*) = \hat v \cdot (DP) + \frac{1}{2}(\hat v \otimes \hat v) : (D^2 P) + \frac{1}{2}\int_0^1 (1-\tau)^2 (D^3 P)(v+\tau\hat v, v_*-\tau\hat v)[\hat v^{\otimes 3}] \dd\tau
\end{equation}
incurs only the $O(1)$ weight factor $e^{\frac{1}{2}(\gamma+\delta_0)}$ in its remainder. Integrating over $\omega \in \Sphere^1_{\hat z}$ gives the exact moments
\begin{align}
\int_{|b|<1} \hat v\, r \dd^2 b &= -2\pi r^2 \hat z \int_0^1 \sin^2\!\left(\frac{\theta}{2}\right) p \dd p, \label{eq:vhat-mom1} \\
\int_{|b|<1} (\hat v \otimes \hat v)\, r \dd^2 b &= \pi r^3 \int_0^1 \Big( 2\sin^4\!\left(\frac{\theta}{2}\right) \hat z \otimes \hat z + \sin^2\!\left(\frac{\theta}{2}\right)\cos^2\!\left(\frac{\theta}{2}\right) \Pperp_{\hat z} \Big) p \dd p, \label{eq:vhat-mom2} \\
\int_{|b|<1} |\hat v|^3\, r \dd^2 b &= 2\pi r^4 \int_0^1 \sin^3\!\left(\frac{\theta}{2}\right) p \dd p. \label{eq:vhat-mom3}
\end{align}
Applying Lemma~\ref{lem:scattering-angle}(3) with $\eta = 4\lambda/r^2 \le c_0/C_K$:
\begin{itemize}
\item For $s = 0$: the 1st- and 2nd-moment errors are $O(\alpha r^2 \eta^3) = O(\lambda / r^4)$ and $O(\alpha r^3 \eta^3) = O(\lambda / r^3)$, and the 3rd-order remainder is $O(\alpha r^4 \eta^3) = O(\lambda / r^2)$. Integrating over $r_* < r \le 1$ against $r^2 \dd r$ yields $O(\lambda / r_* + \lambda |\log r_*| + \lambda) = O(\lambda^{1/2})$.
\item For $s \in (0, 1)$: the dominant error is the 1st-moment error $O(\alpha r^2 \eta^{\min(3, 2/s)}(1 + |\log\eta|\mathbf{1}_{s=2/3}))$ (the 2nd-moment and 3rd-order errors carry additional factors of $r \le 1$). Integrating against $r^2 \dd r$ over $r_* < r \le 1$: for $s \in (0, 2/3)$ we obtain $\lambda \int_{r_*}^1 r^{-2} \dd r = O(\lambda^{1/2})$; for $s = 2/3$, setting $r = \sqrt\lambda\, y$ gives $\lambda \int_{r_*}^1 r^{-2} (1 + |\log(4\lambda/r^2)|) \dd r = \lambda^{1/2} \int_{K_0}^{\lambda^{-1/2}} y^{-2}(1 + |\log(4/y^2)|)\dd y = O(\lambda^{1/2})$; for $s \in (2/3, 4/5)$ we obtain $\lambda^{\frac{2}{s}-2}\int_{r_*}^1 r^{4 - \frac{4}{s}} \dd r = O(\lambda^{\frac{2}{s}-2} r_*^{5 - \frac{4}{s}}) = O(\lambda^{1/2})$; for $s = 4/5$ we obtain $\lambda^{1/2} \int_{r_*}^1 r^{-1} \dd r = O(\lambda^{1/2}|\log\lambda|)$; and for $s \in (4/5, 1)$ we have $4 - \frac{4}{s} > -1$, so $\int_0^1 r^{4 - \frac{4}{s}} \dd r < \infty$ and the error is $O(\lambda^{\frac{2}{s}-2})$.
\item For $s = 1$: the 1st- and 2nd-moment errors are $O\!\left(\frac{1 + |\log r|}{|\log\lambda| r^2}\right)$ and $O\!\left(\frac{1 + |\log r|}{|\log\lambda| r}\right)$, and the 3rd-order remainder \eqref{eq:vhat-mom3} is $O(\alpha r^4 \eta^2) = O(|\log\lambda|^{-1})$. All three integrate over $r_* < r \le 1$ against $r^2 \dd r$ to $O(|\log\lambda|^{-1})$.
\end{itemize}

\medskip
\noindent\emph{Region 3: $r > 1$.}
For $s = 0$, $|\hat v| \le C_1 \lambda / r \le C_1 \lambda \le 1$ for all $p \in (0, 1)$, so \eqref{eq:taylor3} applies on the entire disk $|b| < 1$ and integrates over $r > 1$ against $e^{-\delta_0 |v|^2} e^{-(\gamma+\delta_0)|v_*|^2}$ to $O(M_f^2 \lambda)$.

For $s \in (0, 1]$, naive Taylor expansion on small $p$ could produce $|\hat v| \sim r \gg 1$ and exponential growth in \eqref{eq:segment-energy}. We therefore split the impact disk at
\[
p_{\mathrm{cut}}(r) := \left(\frac{C_0 \lambda}{r}\right)^{1/s} \in (0, 1) \qquad \big(r > 1,\; \lambda \in (0, \lambda_0]\big),
\]
where $C_0 = 48 C_K > 4\pi C_K = C_1$, so that $p \ge p_{\mathrm{cut}}(r)$ automatically implies both $p^s \ge C_0\lambda/r^2$ (since $r > 1$) and $|\hat v| \le \frac{C_1 \lambda}{r p^s} \le \frac{C_1}{C_0} < 1$.
\begin{itemize}
\item On $p \ge p_{\mathrm{cut}}(r)$ ($r > 1$): $|\hat v| \le 1$ everywhere, so \eqref{eq:segment-energy} again gives an $O(1)$ Gaussian weight factor in \eqref{eq:taylor3}. For the 1st- and 2nd-order terms we write the integral over $p \in [p_{\mathrm{cut}}(r), 1)$ as the full-disk integral \eqref{eq:vhat-mom1}--\eqref{eq:vhat-mom2} minus the small-disk contribution on $0 < p < p_{\mathrm{cut}}(r)$ (bounded below), while for the nonnegative majorant of the absolute 3rd-order remainder we dominate $\int_{p_{\mathrm{cut}}(r) \le |b| < 1} |\hat v|^3\, r \dd^2 b$ directly by the full-disk third moment \eqref{eq:vhat-mom3}. The resulting full-disk moment differences against \eqref{eq:QL-expanded} and the full-disk third moment are bounded by Lemma~\ref{lem:scattering-angle}(3). For $s = 1$, using $e^{-\delta_0 |v|^2} (1 + |\log|v - v_*||) \le C(\delta_0) (1 + \log\vbr{v_*})$ on $r > 1$, the integral over $r > 1$ is bounded by $C(\phi, \gamma, \delta_0) M_f^2 |\log\lambda|^{-1}$. For $s \in (0, 1)$, noting at $s = 2/3$ that $\lambda (1 + |\log\lambda| + \log r) e^{-\delta_0|v|^2} \le C(\delta_0) \lambda^{1/2} (1 + \log\vbr{v_*})$ on $r > 1$, the integral over $r > 1$ is bounded by $C(\phi, \gamma, \delta_0) M_f^2 \lambda^{\min(1/2,\, 2/s - 2)}$.
\item On $0 < p < p_{\mathrm{cut}}(r)$ ($r > 1$): do \emph{not} Taylor-expand $f(v')f(v'_*)$. By exact kinetic energy conservation, $e^{\gamma|v|^2} |f(v')f(v'_*) - f(v)f(v_*)| \le 2 M_f^2 e^{-\delta_0 |v|^2} e^{-(\gamma+\delta_0)|v_*|^2}$, while the subtracted 1st- and 2nd-order Taylor terms from the previous step satisfy $e^{\gamma|v|^2} \big(|\hat v \cdot (DP)| + \frac{1}{2}|(\hat v \otimes \hat v) : (D^2 P)|\big) \le C M_f^2 (r + r^2) e^{-\delta_0|v|^2} e^{-(\gamma+\delta_0)|v_*|^2}$ (since $|\hat v| \le r$). Multiplying by $\alpha r$ and integrating over the small disk area $\pi p_{\mathrm{cut}}(r)^2 = \pi (C_0 \lambda / r)^{2/s}$ over $r > 1$ yields at most
\[
C M_f^2 \alpha \lambda^{2/s} \int_{r > 1} r^{3 - \frac{2}{s}} e^{-\delta_0|v|^2} e^{-(\gamma+\delta_0)|v_*|^2} \dd v_* \le C(\phi, \gamma, \delta_0) M_f^2 \begin{cases} \lambda^{\frac{2}{s} - 2}, & s \in (0, 1), \\ |\log\lambda|^{-1}, & s = 1, \end{cases}
\]
since $r^{3 - 2/s} \le r \le |v| + |v_*|$ for all $s \in (0, 1]$ and $r > 1$.
\end{itemize}
Summing Regions 1, 2, and 3 proves \eqref{eq:consistency-bound}.
\end{proof}

\subsection{Gr\"onwall comparison without attainment for the perturbed equation}

We now combine Propositions~\ref{prop:Qhg}--\ref{prop:consistency} into a single stability theorem formulated for the general perturbed Landau equation with rate $\omega > 0$ and forcing $\Res$, so that both the unperturbed grazing limit ($\omega = 1$, $\Res = 0$) and the finite-mass spatial-cutoff fluid bridge ($\widetilde F = \chi_R F^{\Kn}$, $\omega \propto \Kn^{-1}$, $\Res \neq 0$) follow directly.

Fix $\beta > 0$, $\delta_0 > 0$, $T > 0$, and define the linearly decreasing Gaussian exponent
\begin{equation}\label{eq:gamma-t-def}
\kappa_0 := \frac{\delta_0}{4 T}, \qquad \gamma(t) := 2\beta + \frac{\delta_0}{2} - \kappa_0 t \in \left[ 2\beta + \frac{\delta_0}{4},\; 2\beta + \frac{\delta_0}{2} \right], \qquad t \in [0, T].
\end{equation}

\begin{theorem}[Perturbed weighted grazing stability]\label{thm:gronwall-perturbed}
Let $s \in [0, 1]$, $\beta > 0$, $\delta_0 > 0$, $T > 0$, $\omega > 0$, and $\lambda \in (0, \lambda_0]$ ($\lambda_0 := \min(\frac{1}{2}, (2 C_0)^{-1})$). Let $\widetilde F \in C^1([0, T] \times \R^3 \times \R^3)$ solve
\begin{equation}\label{eq:Ftilde-eq}
(\partial_t + v \cdot \nabla_x) \widetilde F = 2\pi c_\phi \omega\, \QL(\widetilde F, \widetilde F) + \Res,
\end{equation}
with
\begin{equation}\label{eq:Ftilde-bound}
\sup_{t \in [0, T]} \sum_{|\nu| \le 3} \|\partial_v^\nu \widetilde F(t)\|_{\infty, 2\beta + \delta_0} \le M_F < \infty, \qquad \varepsilon_{\mathrm{res}} := \sup_{t \in [0, T]} \|\Res(t)\|_{\infty, \gamma(t)} < \infty.
\end{equation}
Suppose $g_\alpha \in C^1([0, T_1] \times \R^3 \times \R^3)$ ($0 < T_1 \le T$) is a nonnegative classical solution of
\begin{equation}\label{eq:galpha-omega-eq}
(\partial_t + v \cdot \nabla_x) g_\alpha = \omega\, Q_\alpha(g_\alpha, g_\alpha) \qquad \text{on } [0, T_1] \times \R^3 \times \R^3,
\end{equation}
satisfying $\sup_{t \in [0, T_1]} \|g_\alpha(t)\|_{\infty, \gamma(t)} \le A < \infty$ and the qualitative high-velocity decay
\begin{equation}\label{eq:galpha-v2-decay}
\sup_{t \in [0, T_1]} \sup_{(x, v) \in \R^3 \times \R^3} \vbr{v}^2 e^{\gamma(t)|v|^2} g_\alpha(t, x, v) < \infty.
\end{equation}
Then there exist constants $C_* = C_*(\phi, \beta, \delta_0) (A + M_F)$ and $C_R = C_R(\phi, \beta, \delta_0)$, completely independent of $\lambda$, $\alpha$, $\omega$, $T_1$, and $\Res$, such that $h := g_\alpha - \widetilde F$ satisfies
\begin{equation}\label{eq:gronwall-conclusion}
\sup_{t \in [0, T_1]} \|g_\alpha(t) - \widetilde F(t)\|_{\infty, \gamma(t)} \le e^{\omega C_* T_1} \|g_\alpha(0) - \widetilde F(0)\|_{\infty, \gamma(0)} + \frac{e^{\omega C_* T_1} - 1}{\omega C_*} \Big( \omega C_R M_F^2 \eps_R(\lambda) + \varepsilon_{\mathrm{res}} \Big),
\end{equation}
where $\eps_R(\lambda)$ is defined in \eqref{eq:epsR-rate} and the quotient $(e^{\omega C_* T_1} - 1)/(\omega C_*)$ is interpreted as its limit $T_1$ when $C_* = 0$.
\end{theorem}

\begin{proof}
Set $H(t, x, v) := e^{\gamma(t)|v|^2} h(t, x, v)$ and $M(t) := \sup_{(x, v) \in \R^3 \times \R^3} |H(t, x, v)|$ (Borel measurable as a countable dense supremum of the continuous function $|H|$). Subtracting \eqref{eq:Ftilde-eq} from \eqref{eq:galpha-omega-eq} and multiplying by $e^{\gamma(t)|v|^2}$ yields
\[
(\partial_t + v \cdot \nabla_x) H + \big(\omega \nu_\alpha[g_\alpha] + \kappa_0 |v|^2\big) H = \omega G_\alpha[H] + \omega e^{\gamma(t)|v|^2} Q_\alpha(\widetilde F, h) + \omega e^{\gamma(t)|v|^2} R_\alpha(\widetilde F) - e^{\gamma(t)|v|^2} \Res,
\]
where $\nu_\alpha[g_\alpha]$ and $G_\alpha[H]$ are defined in \eqref{eq:nu-alpha-def}--\eqref{eq:G-alpha-def} at exponent $\gamma = \gamma(t)$. By \eqref{eq:gamma-t-def}, $\gamma(t) \in [2\beta + \frac{\delta_0}{4}, 2\beta + \frac{\delta_0}{2}]$ leaves the uniform margin $\tilde\delta_0 := \frac{\delta_0}{2}$ below $2\beta + \delta_0$. Applying Propositions~\ref{prop:Qhg}, \ref{prop:Qfh}, and \ref{prop:consistency} pointwise at every $(t, x, v)$ yields
\[
\big| (\partial_t + v \cdot \nabla_x) H + \big(\omega \nu_\alpha[g_\alpha] + \kappa_0 |v|^2\big) H \big| \le \big( \omega \nu_\alpha[g_\alpha] + \omega C_* \big) M(t) + \mathcal{E}_0,
\]
where $C_* := C_1' A + C_2' M_F$ and $\mathcal{E}_0 := \omega C_3' M_F^2 \eps_R(\lambda) + \varepsilon_{\mathrm{res}}$.

Integrating along the free-transport characteristic $\tau \mapsto (x - (t - \tau)v, v)$ with the integrating factor
\[
\mathcal{E}(\tau, t; x, v) := \exp\!\left( -\int_\tau^t \Big( \omega \nu_\alpha[g_\alpha](\sigma, x - (t-\sigma)v, v) + \kappa_0 |v|^2 \Big) \dd\sigma \right) \in (0, 1],
\]
we obtain for every $0 \le t_0 \le t \le T_1$ and every $(x, v) \in \R^3 \times \R^3$:
\begin{equation}\label{eq:duhamel-H}
|H(t, x, v)| \le \mathcal{E}(t_0, t) |H(t_0, x - (t - t_0)v, v)| + \int_{t_0}^t \mathcal{E}(\tau, t) \Big[ \big( \omega \nu_\alpha[g_\alpha](\tau, x - (t-\tau)v, v) + \omega C_* \big) M(\tau) + \mathcal{E}_0 \Big] \dd\tau.
\end{equation}
Notice that $\partial_\tau \mathcal{E}(\tau, t) = \big(\omega \nu_\alpha[g_\alpha](\tau) + \kappa_0 |v|^2\big) \mathcal{E}(\tau, t) \ge \omega \nu_\alpha[g_\alpha](\tau) \mathcal{E}(\tau, t)$.

Fix any $\eta > 0$ and let $Y_\eta \in C^1([0, T_1])$ be the unique solution of
\[
Y'_\eta(t) = (\omega C_* + \eta) Y_\eta(t) + \mathcal{E}_0 + \eta, \qquad Y_\eta(0) = M(0) + \eta.
\]
We claim that $M(t) \le Y_\eta(t)$ for all $t \in [0, T_1]$. Suppose for contradiction that
\[
t_* := \inf \{ t \in [0, T_1] : M(t) > Y_\eta(t) \} < T_1.
\]
By \eqref{eq:galpha-v2-decay} and \eqref{eq:Ftilde-bound} (since $\gamma(t) \le 2\beta + \frac{\delta_0}{2} < 2\beta + \delta_0$), we have $\lim_{|v|\to\infty} \sup_{t \in [0, T_1],\, x \in \R^3} |H(t, x, v)| = 0$. Pick $V_* < \infty$ (allowed to depend on $\alpha, \omega, \eta$) so large that
\begin{equation}\label{eq:large-v-kill}
\sup_{t \in [0, T_1]} \sup_{x \in \R^3,\, |v| \ge V_*} |H(t, x, v)| \le \frac{1}{2} \eta < Y_\eta(t) \qquad \forall t \in [0, T_1].
\end{equation}
On the bounded velocity ball $|v| \le V_*$, we have the uniform upper bound
\[
\omega \nu_\alpha[g_\alpha](\tau, y, v) + \kappa_0 |v|^2 \le \omega \pi \alpha A \int_{\R^3} (V_* + |v_*|) e^{-\gamma_{\min}|v_*|^2} \dd v_* + \kappa_0 V_*^2 =: \Lambda_* < \infty,
\]
whence $\mathcal{E}(0, t; x, v) \ge e^{-\Lambda_* T_1} > 0$ for all $t \in [0, T_1]$, $x \in \R^3$, and $|v| \le V_*$.

For any $t \in [t_*, T_1]$, $x \in \R^3$, and $|v| \le V_*$, split the integral in \eqref{eq:duhamel-H} (with $t_0 = 0$) at $\tau = t_*$. On $[0, t_*)$ we have $M(\tau) \le Y_\eta(\tau)$, so using $\omega \nu_\alpha \mathcal{E}(\tau, t) \le \partial_\tau \mathcal{E}(\tau, t)$ and integrating by parts on $[0, t_*]$:
\begin{align*}
&\mathcal{E}(0, t) M(0) + \int_0^{t_*} \mathcal{E}(\tau, t) \big( (\omega \nu_\alpha + \omega C_*) Y_\eta(\tau) + \mathcal{E}_0 \big) \dd\tau \\
&\quad \le \mathcal{E}(0, t) (Y_\eta(0) - \eta) + \Big[ \mathcal{E}(\tau, t) Y_\eta(\tau) \Big]_0^{t_*} - \int_0^{t_*} \mathcal{E}(\tau, t) \big( Y'_\eta(\tau) - \omega C_* Y_\eta(\tau) - \mathcal{E}_0 \big) \dd\tau \\
&\quad = \mathcal{E}(t_*, t) Y_\eta(t_*) - \mathcal{E}(0, t)\eta - \int_0^{t_*} \mathcal{E}(\tau, t) \big(\eta Y_\eta(\tau) + \eta\big) \dd\tau \\
&\quad \le Y_\eta(t_*) - e^{-\Lambda_* T_1} \eta.
\end{align*}
On $[t_*, t]$, since $M(\tau) \le A + M_F$ and $\omega \nu_\alpha \le \Lambda_*$, the remaining integral in \eqref{eq:duhamel-H} is bounded by $(t - t_*) \big( (\Lambda_* + \omega C_*)(A + M_F) + \mathcal{E}_0 \big)$. Choosing $\tau_0 > 0$ small enough that $\tau_0 \big( (\Lambda_* + \omega C_*)(A + M_F) + \mathcal{E}_0 \big) \le \frac{1}{2} e^{-\Lambda_* T_1} \eta$, we obtain for all $t \in [t_*, \min(T_1, t_* + \tau_0)]$, all $x \in \R^3$, and all $|v| \le V_*$:
\[
|H(t, x, v)| \le Y_\eta(t_*) - \frac{1}{2} e^{-\Lambda_* T_1} \eta < Y_\eta(t).
\]
Combining this with \eqref{eq:large-v-kill} gives $M(t) \le Y_\eta(t) - \min(\frac{1}{2}\eta, \frac{1}{2} e^{-\Lambda_* T_1}\eta) < Y_\eta(t)$ for all $t \in [t_*, \min(T_1, t_* + \tau_0)]$, contradicting the definition of $t_*$. Thus $M(t) \le Y_\eta(t)$ for all $t \in [0, T_1)$; evaluating the same bound at $t = T_1$ (with no $[t_*, t]$ remainder) gives $M(T_1) < Y_\eta(T_1)$ as well. Letting $\eta \downarrow 0$ yields \eqref{eq:gronwall-conclusion}.
\end{proof}

\section{Classical Boltzmann continuation, the grazing limit, and the derivation from Newton's laws}\label{sec:classical-newton}

In this section we complete the proofs of Theorem~\ref{thm:grazing} and Theorem~\ref{thm:landau-newton}, and establish the general perturbed continuation theorem (Theorem~\ref{thm:grazing-res}) used in Sections~\ref{sec:euler-limit}--\ref{sec:nsf-limit}. Throughout, we fix $s \in [0, 1]$, a potential $\phi$ satisfying Assumption~\ref{ass:potential}, and parameters $\beta > 0$, $\delta_0 > 0$, $T > 0$, and $\omega > 0$ (reserving $\delta > 0$ exclusively for the physical interaction range). Recall from~\eqref{eq:gamma-t-def} (applied with Gaussian margin $\delta_0$) the linearly decreasing Gaussian exponent
\[
\kappa_0 := \frac{\delta_0}{4 T}, \qquad \gamma(t) := 2\beta + \frac{\delta_0}{2} - \kappa_0 t \in \left[2\beta + \frac{\delta_0}{4},\; 2\beta + \frac{\delta_0}{2}\right], \qquad t \in [0, T],
\]
and write $(S(r) h)(x, v) := h(x - r v, v)$ for the free-transport semigroup.

\subsection{Fixed-\texorpdfstring{$\alpha$}{alpha} local existence, polynomial-Gaussian propagation, and \texorpdfstring{$C^1_{t,x,v}$}{C1} regularity}

We begin with the elementary bilinear weighted transport estimate (modeled on~\cite[Proposition~2.9]{OpenAI2026}), which holds at any fixed $\alpha$ and for every $s \in [0, 1]$ using only finite impact area $\pi$ and kinetic energy conservation $|v'|^2 + |v'_*|^2 = |v|^2 + |v_*|^2$. For nonnegative functions $p, q$ on $\R^3 \times \R^3$, define the unsigned collision operator
\begin{equation}\label{eq:Balpha-def}
B_\alpha(p, q)(x, v) := \alpha \int_{\R^3} \int_{\substack{b \in (v - v_*)^\perp \\ |b| < 1}} |v - v_*| \Big( p(x, v') q(x, v'_*) + p(x, v) q(x, v_*) \Big) \dd^2 b \dd v_*.
\end{equation}

\begin{lemma}[Bilinear Volterra kernel]\label{lem:bilinear-volterra}
Let $\tilde\gamma : [0, T] \to [\gamma_{\min}, \gamma_{\max}]$ ($0 < \gamma_{\min} \le \gamma_{\max}$) be affine with slope $-\tilde\kappa < 0$, i.e.\ $\tilde\gamma(t) = \tilde\gamma(s) - \tilde\kappa(t - s)$ for $0 \le s < t \le T$. Let $\gamma_1(s) \ge \tilde\gamma(s)$. Then there exists $C_{\mathrm{V}} = C_{\mathrm{V}}(\gamma_{\min}, \tilde\kappa, T) < \infty$, independent of $\alpha$, $\lambda$, and $s, t$, such that for all measurable $p, q$ on $\R^3 \times \R^3$ and all $0 \le s < t \le T$:
\begin{equation}\label{eq:bilinear-volterra}
\big\| S(t - s) B_\alpha(|p|, |q|) \big\|_{\infty, \tilde\gamma(t)} \le C_{\mathrm{V}} \alpha (t - s)^{-1/2} \|p\|_{\infty, \tilde\gamma(s)} \|q\|_{\infty, \gamma_1(s)},
\end{equation}
and the same bound holds with the roles of $p$ and $q$ reversed (i.e.\ $\|p\|_{\infty, \gamma_1(s)} \|q\|_{\infty, \tilde\gamma(s)}$). Furthermore, setting $W(t, v) := \vbr{v}^2 e^{\tilde\gamma(t)|v|^2}$, we have
\begin{equation}\label{eq:W-volterra}
\big\| W(t) S(t - s) Q_\alpha^+(|p|, |q|) \big\|_\infty \le C_{\mathrm{V}} \alpha (t - s)^{-1/2} \Big( \|W(s) p\|_\infty \|q\|_{\infty, \tilde\gamma(s)} + \|p\|_{\infty, \tilde\gamma(s)} \|W(s) q\|_\infty \Big).
\end{equation}
\end{lemma}

\begin{proof}
Write $r := t - s \in (0, T]$ and $y := x - r v$. Since $\gamma_1(s) \ge \tilde\gamma(s)$ and $|v'|^2 + |v'_*|^2 = |v|^2 + |v_*|^2$, both products in~\eqref{eq:Balpha-def} satisfy
\[
|p(y, u)|\, |q(y, u_*)| \le \|p\|_{\infty, \tilde\gamma(s)} \|q\|_{\infty, \gamma_1(s)} e^{-\tilde\gamma(s)(|v|^2 + |v_*|^2)},
\]
for $(u, u_*) = (v', v'_*)$ and $(u, u_*) = (v, v_*)$, and symmetrically when $\|p\|_{\infty, \gamma_1(s)} \|q\|_{\infty, \tilde\gamma(s)}$ is used. Multiplying by $e^{\tilde\gamma(t)|v|^2} = e^{(\tilde\gamma(s) - \tilde\kappa r)|v|^2}$ yields
\[
e^{\tilde\gamma(t)|v|^2} |v - v_*|\, |p(y, u)|\, |q(y, u_*)| \le \|p\|_{\infty, \tilde\gamma(s)} \|q\|_{\infty, \gamma_1(s)} (|v| + |v_*|) e^{-\tilde\kappa r |v|^2} e^{-\tilde\gamma(s)|v_*|^2}.
\]
Because $\sup_{v \in \R^3} |v| e^{-\tilde\kappa r |v|^2} = (2 e \tilde\kappa r)^{-1/2}$ and $1 \le T^{1/2} r^{-1/2}$, integrating over $|b| < 1$ (area $\pi$) and $v_* \in \R^3$ (using $\tilde\gamma(s) \ge \gamma_{\min}$) proves~\eqref{eq:bilinear-volterra}. For~\eqref{eq:W-volterra}, observe that kinetic energy conservation implies $\vbr{v}^2 = 1 + |v|^2 \le 1 + |v'|^2 + |v'_*|^2 \le \vbr{v'}^2 + \vbr{v'_*}^2$, whence
\[
W(t, v) |p(y, v')|\, |q(y, v'_*)| \le \Big( \|W(s) p\|_\infty \|q\|_{\infty, \tilde\gamma(s)} + \|p\|_{\infty, \tilde\gamma(s)} \|W(s) q\|_\infty \Big) e^{-\tilde\kappa r |v|^2} e^{-\tilde\gamma(s)|v_*|^2}.
\]
Integrating against $\alpha |v - v_*| \dd^2 b \dd v_*$ as above yields~\eqref{eq:W-volterra}.
\end{proof}

Next we construct the unique local nonnegative classical $C^1_{t,x,v}$ solution at fixed $(\alpha, \omega)$ on a uniform step length $\Delta t$ depending only on $(\alpha, \omega, M_F, \beta, \delta_0, T)$.

\begin{proposition}[Fixed-$\alpha$ local existence, nonnegativity, decay, and $C^1_{t,x,v}$ regularity]\label{prop:local-classical}
Let $s \in [0, 1]$, $\omega > 0$, $\lambda \in (0, 1/2]$, $\alpha = d_\lambda^{-1}$, and $M > 0$. Set $\tilde\gamma(t) := 2\beta - \kappa_1 t$ with $\kappa_1 := \frac{\beta}{2T}$, so that $\frac{3\beta}{2} \le \tilde\gamma(t) \le 2\beta < \gamma(t)$ on $[0, T]$. There exists a step size
\begin{equation}\label{eq:dt-step}
\Delta t = \Delta t(\alpha, \omega, M, \beta, \delta_0, T) \in (0, T]
\end{equation}
with the following property. Let $t_0 \in [0, T)$ and put $t_1 := \min(T, t_0 + \Delta t)$. Suppose $g_{\mathrm{in}} \in C^1(\R^3 \times \R^3)$ is nonnegative and satisfies
\begin{align*}
\|g_{\mathrm{in}}\|_{\infty, \gamma(t_0)} &\le \tfrac{3}{2} M, \qquad
B_{\mathrm{in}} := \|\vbr{v}^2 e^{\gamma(t_0)|v|^2} g_{\mathrm{in}}\|_\infty < \infty, \\
D_{\mathrm{in}} &:= \|\nabla_x g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)} + \|\nabla_v g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)} < \infty.
\end{align*}
Then the Cauchy problem
\begin{equation}\label{eq:local-cauchy}
(\partial_t + v \cdot \nabla_x) g = \omega\, Q_\alpha(g, g) \quad \text{on } [t_0, t_1] \times \R^3 \times \R^3, \qquad g|_{t=t_0} = g_{\mathrm{in}},
\end{equation}
admits a unique nonnegative classical solution $g \in C^1([t_0, t_1] \times \R^3 \times \R^3)$ satisfying
\begin{align}
\sup_{t \in [t_0, t_1]} \|g(t)\|_{\infty, \gamma(t)} &\le 2 M, \label{eq:local-g-bound} \\
\sup_{t \in [t_0, t_1]} \|\vbr{v}^2 e^{\gamma(t)|v|^2} g(t)\|_\infty &\le 2 B_{\mathrm{in}}, \label{eq:local-W-bound} \\
\sup_{t \in [t_0, t_1]} \big(\|\nabla_x g(t)\|_{\infty, \tilde\gamma(t)} + \|\nabla_v g(t)\|_{\infty, \tilde\gamma(t)}\big) &\le 4 D_{\mathrm{in}}. \label{eq:local-C1-bound}
\end{align}
\end{proposition}

\begin{proof}
Let $C_{\mathrm{V}}$ be the maximum of the Volterra constants in Lemma~\ref{lem:bilinear-volterra} for both $(\gamma, \kappa_0)$ and $(\tilde\gamma, \kappa_1)$ on $[0, T]$, and choose $\Delta t \in (0, \min(T, 1/4)]$ so small that
\begin{equation}\label{eq:dt-smallness}
32\, C_{\mathrm{V}}\, \omega \alpha M \sqrt{\Delta t} \le \frac{1}{2}.
\end{equation}
Define inductively a sequence $g^{(n)}$ on $[t_0, t_1] \times \R^3 \times \R^3$ by $g^{(0)}(t) := S(t - t_0) g_{\mathrm{in}}$ and, for $n \ge 0$, letting $g^{(n+1)}$ solve the linear damped transport equation
\begin{equation}\label{eq:iter-pde}
(\partial_t + v \cdot \nabla_x) g^{(n+1)} + \omega \nu_\alpha[g^{(n)}] g^{(n+1)} = \omega Q_\alpha^+(g^{(n)}, g^{(n)}), \qquad g^{(n+1)}(t_0) = g_{\mathrm{in}},
\end{equation}
explicitly given along characteristics by
\begin{equation}\label{eq:iter-duhamel}
g^{(n+1)}(t, x, v) = \mathcal{E}_n(t_0, t; x, v) g_{\mathrm{in}}\big(x - (t - t_0) v, v\big) + \omega \int_{t_0}^t \mathcal{E}_n(s, t; x, v) Q_\alpha^+(g^{(n)}, g^{(n)})\big(s, x - (t - s)v, v\big) \dd s,
\end{equation}
where $\mathcal{E}_n(s, t; x, v) := \exp\!\big(-\omega \int_s^t \nu_\alpha[g^{(n)}](\tau, x - (t - \tau)v, v) \dd\tau\big) \in (0, 1]$ and $\nu_\alpha[q](v) = \pi\alpha \int_{\R^3} |v - v_*| q(v_*) \dd v_*$.

\emph{Step 1: Nonnegativity, uniform bounds, and $C^1$ regularity of each iterate.}
We verify by induction on $n \ge 0$ that $g^{(n)} \in C^0([t_0, t_1] \times \R^3 \times \R^3)$ is nonnegative, admits continuous spatial and velocity gradients $D_x^{(n)} := \nabla_x g^{(n)}$ and $D_v^{(n)} := \nabla_v g^{(n)}$ on $[t_0, t_1] \times \R^3 \times \R^3$, and obeys
\begin{equation}\label{eq:induct-bounds}
\begin{aligned}
\|g^{(n)}(t)\|_{\infty, \gamma(t)} &\le 2 M, & \|W(t) g^{(n)}(t)\|_\infty &\le 2 B_{\mathrm{in}}, \\
\|D_x^{(n)}(t)\|_{\infty, \tilde\gamma(t)} &\le 2 D_x^{\mathrm{in}}, & \|D_v^{(n)}(t)\|_{\infty, \tilde\gamma(t)} &\le 2 D_{\mathrm{in}},
\end{aligned}
\end{equation}
where $W(t, v) := \vbr{v}^2 e^{\gamma(t)|v|^2}$ and $D_x^{\mathrm{in}} := \|\nabla_x g_{\mathrm{in}}\|_{\infty, \tilde\gamma(t_0)}$.

For $n = 0$, $g^{(0)}(t, x, v) = g_{\mathrm{in}}(x - (t - t_0)v, v) \ge 0$ satisfies $\nabla_x g^{(0)} = S(t - t_0) \nabla_x g_{\mathrm{in}}$ and $\nabla_v g^{(0)} = S(t - t_0)\nabla_v g_{\mathrm{in}} - (t - t_0) S(t - t_0) \nabla_x g_{\mathrm{in}}$. Since $\gamma(t) \le \gamma(t_0)$, $\tilde\gamma(t) \le \tilde\gamma(t_0)$, and $t - t_0 \le \Delta t \le \frac{1}{4}$, all four bounds in~\eqref{eq:induct-bounds} hold at $n = 0$.

Assume~\eqref{eq:induct-bounds} and $C^1_{x,v}$ regularity hold for $g^{(n)}$. Since $g^{(n)} \ge 0$, we have $\nu_\alpha[g^{(n)}] \ge 0$ and $Q_\alpha^+(g^{(n)}, g^{(n)}) \ge 0$, so~\eqref{eq:iter-duhamel} immediately gives $g^{(n+1)} \ge 0$ and
\[
0 \le g^{(n+1)}(t) \le S(t - t_0) g_{\mathrm{in}} + \omega \int_{t_0}^t S(t - s) Q_\alpha^+(g^{(n)}(s), g^{(n)}(s)) \dd s.
\]
Applying Lemma~\ref{lem:bilinear-volterra} (using $\int_{t_0}^t (t - s)^{-1/2} \dd s \le 2\sqrt{\Delta t}$) and~\eqref{eq:dt-smallness} yields
\begin{align*}
\|g^{(n+1)}(t)\|_{\infty, \gamma(t)} &\le \tfrac{3}{2} M + 2 C_{\mathrm{V}} \omega \alpha (2M)^2 \sqrt{\Delta t} \le \tfrac{3}{2} M + \tfrac{1}{8} M \le 2 M, \\
\|W(t) g^{(n+1)}(t)\|_\infty &\le B_{\mathrm{in}} + 2 C_{\mathrm{V}} \omega \alpha \cdot 2 (2 B_{\mathrm{in}})(2 M) \sqrt{\Delta t} \le B_{\mathrm{in}} + \tfrac{1}{4} B_{\mathrm{in}} \le 2 B_{\mathrm{in}}.
\end{align*}
To differentiate $g^{(n+1)}$ in $(x, v)$ without ever differentiating the scattering angle $\theta(p, 4\lambda/|z|^2)$ (crucial for singular $s \in (0, 1]$!), shift the integration variable to $z := v - v_*$:
\begin{align}
\nu_\alpha[g^{(n)}](\tau, y, v) &= \pi\alpha \int_{\R^3} |z|\, g^{(n)}(\tau, y, v - z) \dd z, \label{eq:nu-zshift} \\
Q_\alpha^+(g^{(n)}, g^{(n)})(s, y, v) &= \alpha \int_{\R^3} \int_{\substack{b \in z^\perp \\ |b| < 1}} |z|\, g^{(n)}\big(s, y, v + \hat v(z, b)\big)\, g^{(n)}\big(s, y, v - z - \hat v(z, b)\big) \dd^2 b \dd z. \label{eq:Qplus-zshift}
\end{align}
Here $\hat v(z, b) = \frac{1}{2}(z'(z, b) - z)$ depends solely on $(z, b)$ and is completely independent of $(y, v)$. Because $|v + \hat v|^2 + |v - z - \hat v|^2 = |v|^2 + |v - z|^2$ and $g^{(n)}, D_x^{(n)}, D_v^{(n)}$ are continuous with Gaussian decay at exponent $\tilde\gamma(s) \ge \frac{3\beta}{2}$, on every compact subset $K \subset [t_0, t_1] \times \R^3_y \times \R^3_v$ (with $|v| \le R_K$ on $K$) the integrands in~\eqref{eq:nu-zshift}--\eqref{eq:Qplus-zshift} and their partial derivatives in $(y, v)$ are dominated uniformly over $K$ by $C_K (1 + |z|) e^{-\frac{3\beta}{4}|z|^2} \in L^1(\R^3_z)$ (since $|v - z|^2 \ge \frac{1}{2}|z|^2 - R_K^2$). Dominated convergence therefore shows that $\nu_\alpha[g^{(n)}]$ and $Q_\alpha^+(g^{(n)}, g^{(n)})$ are continuous in $(s, y, v)$ and $C^1$ in $(y, v)$, with
\[
\nabla_y \nu_\alpha[g^{(n)}] = \nu_\alpha[D_x^{(n)}], \qquad \nabla_v \nu_\alpha[g^{(n)}] = \nu_\alpha[D_v^{(n)}],
\]
and $\nabla_\xi Q_\alpha^+(g^{(n)}, g^{(n)}) = Q_\alpha^+(D_\xi^{(n)}, g^{(n)}) + Q_\alpha^+(g^{(n)}, D_\xi^{(n)})$ for $\xi \in \{x, v\}$. Differentiating~\eqref{eq:iter-duhamel} under the integral sign (justified by the same dominated convergence) yields that $D_x^{(n+1)} = \nabla_x g^{(n+1)}$ and $D_v^{(n+1)} = \nabla_v g^{(n+1)}$ are continuous on $[t_0, t_1] \times \R^3 \times \R^3$ and solve along characteristics
\begin{align}
(\partial_t + v \cdot \nabla_x) D_x^{(n+1)} + \omega \nu_\alpha[g^{(n)}] D_x^{(n+1)}
&= \omega \Big( Q_\alpha^+(D_x^{(n)}, g^{(n)}) + Q_\alpha^+(g^{(n)}, D_x^{(n)}) - \nu_\alpha[D_x^{(n)}] g^{(n+1)} \Big), \label{eq:Dx-iter} \\
(\partial_t + v \cdot \nabla_x) D_v^{(n+1)} + \omega \nu_\alpha[g^{(n)}] D_v^{(n+1)}
&= -D_x^{(n+1)} \nonumber \\
&\quad + \omega \Big( Q_\alpha^+(D_v^{(n)}, g^{(n)}) + Q_\alpha^+(g^{(n)}, D_v^{(n)}) - \nu_\alpha[D_v^{(n)}] g^{(n+1)} \Big). \label{eq:Dv-iter}
\end{align}
Because $0 < \mathcal{E}_n \le 1$, $\gamma(s) > \tilde\gamma(s)$, and $\|g^{(n)}(s)\|_{\infty, \gamma(s)}, \|g^{(n+1)}(s)\|_{\infty, \gamma(s)} \le 2 M$, the three collision terms on the right-hand sides of~\eqref{eq:Dx-iter}--\eqref{eq:Dv-iter} are pointwise bounded respectively by $\omega B_\alpha(|D_\xi^{(n)}|, g^{(n)})$, $\omega B_\alpha(g^{(n)}, |D_\xi^{(n)}|)$, and $\omega B_\alpha(g^{(n+1)}, |D_\xi^{(n)}|)$. Applying Lemma~\ref{lem:bilinear-volterra} (in both argument orders) at exponent $\tilde\gamma$ together with~\eqref{eq:dt-smallness} gives
\begin{align*}
\|D_x^{(n+1)}(t)\|_{\infty, \tilde\gamma(t)} &\le D_x^{\mathrm{in}} + 2 C_{\mathrm{V}} \omega \alpha (3 \cdot 2 M) (2 D_x^{\mathrm{in}}) \sqrt{\Delta t} \le \left(1 + \frac{3}{8}\right) D_x^{\mathrm{in}} \le 2 D_x^{\mathrm{in}}, \\
\|D_v^{(n+1)}(t)\|_{\infty, \tilde\gamma(t)} &\le D_{\mathrm{in}} - D_x^{\mathrm{in}} + \Delta t (2 D_x^{\mathrm{in}}) + 2 C_{\mathrm{V}} \omega \alpha (3 \cdot 2 M)(2 D_{\mathrm{in}}) \sqrt{\Delta t} \le \left(1 + \frac{3}{8}\right) D_{\mathrm{in}} \le 2 D_{\mathrm{in}}
\end{align*}
(using $2\Delta t \le \frac{1}{2} < 1$ to absorb $2\Delta t D_x^{\mathrm{in}}$ into $D_x^{\mathrm{in}}$). This completes the induction for~\eqref{eq:induct-bounds}.

\emph{Step 2: Contraction in $C^0$ and in $C^1_{x,v}$.}
Put $u^{(n)} := g^{(n+1)} - g^{(n)}$. Subtracting~\eqref{eq:iter-pde} at levels $n$ and $n - 1$ gives
\[
(\partial_t + v \cdot \nabla_x) u^{(n)} + \omega \nu_\alpha[g^{(n)}] u^{(n)} = \omega \Big( Q_\alpha^+(u^{(n-1)}, g^{(n)}) + Q_\alpha^+(g^{(n-1)}, u^{(n-1)}) - \nu_\alpha[u^{(n-1)}] g^{(n)} \Big),
\]
with $u^{(n)}(t_0) = 0$. The three terms on the right-hand side are pointwise bounded respectively by $\omega B_\alpha(|u^{(n-1)}|, g^{(n)})$, $\omega B_\alpha(g^{(n-1)}, |u^{(n-1)}|)$, and $\omega B_\alpha(g^{(n)}, |u^{(n-1)}|)$, so Lemma~\ref{lem:bilinear-volterra} (in both argument orders) and~\eqref{eq:dt-smallness} give
\[
\sup_{t \in [t_0, t_1]} \|u^{(n)}(t)\|_{\infty, \gamma(t)} \le 2 C_{\mathrm{V}} \omega \alpha (3 \cdot 2 M) \sqrt{\Delta t} \sup_{t \in [t_0, t_1]} \|u^{(n-1)}(t)\|_{\infty, \gamma(t)} \le \frac{1}{2} \sup_{t \in [t_0, t_1]} \|u^{(n-1)}(t)\|_{\infty, \gamma(t)}.
\]
Hence $g^{(n)}$ converges in $\sup_{t \in [t_0, t_1]} \|\cdot\|_{\infty, \gamma(t)}$ (at geometric rate $2^{-n}$) to a nonnegative continuous limit $g$ obeying~\eqref{eq:local-g-bound} and~\eqref{eq:local-W-bound} (the latter by passing to the pointwise limit in~\eqref{eq:induct-bounds}).

Similarly, letting $w_x^{(n)} := D_x^{(n+1)} - D_x^{(n)}$ and $w_v^{(n)} := D_v^{(n+1)} - D_v^{(n)}$, subtracting~\eqref{eq:Dx-iter} at levels $n$ and $n - 1$ gives
\begin{align*}
(\partial_t + v \cdot \nabla_x) w_x^{(n)} + \omega \nu_\alpha[g^{(n)}] w_x^{(n)}
&= -\omega \nu_\alpha[u^{(n-1)}] D_x^{(n)} - \omega \nu_\alpha[w_x^{(n-1)}] g^{(n+1)} - \omega \nu_\alpha[D_x^{(n-1)}] u^{(n)} \\
&\quad + \omega \Big( Q_\alpha^+(w_x^{(n-1)}, g^{(n)}) + Q_\alpha^+(D_x^{(n-1)}, u^{(n-1)}) \Big) \\
&\quad + \omega \Big( Q_\alpha^+(u^{(n-1)}, D_x^{(n)}) + Q_\alpha^+(g^{(n-1)}, w_x^{(n-1)}) \Big),
\end{align*}
with $w_x^{(n)}(t_0) = 0$. Using $\|g^{(m)}\|_{\infty, \gamma} \le 2 M$, $\|D_x^{(m)}\|_{\infty, \tilde\gamma} \le 2 D_{\mathrm{in}}$, and Lemma~\ref{lem:bilinear-volterra} at exponent $\tilde\gamma$ (noting $\gamma > \tilde\gamma$) yields
\[
\sup_{[t_0, t_1]} \|w_x^{(n)}\|_{\infty, \tilde\gamma} \le \frac{1}{2} \sup_{[t_0, t_1]} \|w_x^{(n-1)}\|_{\infty, \tilde\gamma} + C_1 \left( \sup_{[t_0, t_1]} \|u^{(n-1)}\|_{\infty, \gamma} + \sup_{[t_0, t_1]} \|u^{(n)}\|_{\infty, \gamma} \right)
\]
for a constant $C_1 = C_1(\alpha, \omega, D_{\mathrm{in}}, \beta, \delta_0, T)$. Since $\sum_n \sup_{[t_0, t_1]} \|u^{(n)}\|_{\infty, \gamma} < \infty$, summing over $n$ shows $\sum_n \sup_{[t_0, t_1]} \|w_x^{(n)}\|_{\infty, \tilde\gamma} < \infty$. The identical estimate for~\eqref{eq:Dv-iter} (with the already-summable forcing $-w_x^{(n)}$ contributing $\Delta t \|w_x^{(n)}\|_{\infty, \tilde\gamma}$) gives $\sum_n \sup_{[t_0, t_1]} \|w_v^{(n)}\|_{\infty, \tilde\gamma} < \infty$. Thus $g$ has continuous spatial and velocity derivatives $\nabla_x g, \nabla_v g$ on $[t_0, t_1] \times \R^3 \times \R^3$ obeying~\eqref{eq:local-C1-bound}.

\emph{Step 3: Classical $C^1_{t,x,v}$ solution and uniqueness.}
Passing to the limit $n \to \infty$ in the unweighted Duhamel identity equivalent to~\eqref{eq:iter-pde} gives
\[
g(t, x, v) = g_{\mathrm{in}}\big(x - (t - t_0)v, v\big) + \omega \int_{t_0}^t Q_\alpha(g, g)\big(s, x - (t - s)v, v\big) \dd s.
\]
Since $g$ is continuous with Gaussian decay, $Q_\alpha(g, g)$ is continuous on $[t_0, t_1] \times \R^3 \times \R^3$. Differentiating along characteristics $t \mapsto (x_0 + t v, v)$ shows that $(\partial_t + v \cdot \nabla_x) g = \omega Q_\alpha(g, g)$ holds everywhere; because $v \cdot \nabla_x g$ and $\omega Q_\alpha(g, g)$ are continuous, $\partial_t g = -v \cdot \nabla_x g + \omega Q_\alpha(g, g)$ exists and is continuous on $[t_0, t_1] \times \R^3 \times \R^3$, so $g \in C^1([t_0, t_1] \times \R^3 \times \R^3)$. Finally, if $\tilde g$ is any other nonnegative classical solution of~\eqref{eq:local-cauchy} with $\sup_{[t_0, t_1]} \|\tilde g\|_{\infty, \gamma} \le 2 M$, subtracting their Duhamel formulas and applying Lemma~\ref{lem:bilinear-volterra} gives $\sup_{[t_0, t_1]} \|g - \tilde g\|_{\infty, \gamma} \le \frac{1}{2} \sup_{[t_0, t_1]} \|g - \tilde g\|_{\infty, \gamma}$, hence $g \equiv \tilde g$.
\end{proof}

\subsection{Global continuation on \texorpdfstring{$[0, T]$}{[0, T]}, mass conservation, and proof of Theorem~\ref{thm:grazing}}

Combining Proposition~\ref{prop:local-classical} with the perturbed grazing stability estimate of Theorem~\ref{thm:gronwall-perturbed} yields global existence, $C^1_{t,x,v}$ regularity, and uniform weighted approximation on the entire interval $[0, T]$.

\begin{theorem}[Perturbed global Boltzmann continuation and grazing approximation]\label{thm:grazing-res}
Let $s \in [0, 1]$, $\beta > 0$, $\delta_0 > 0$, $T > 0$, and $\omega > 0$. Suppose $\widetilde F \in C^1([0, T] \times \R^3 \times \R^3)$ is nonnegative and solves
\begin{equation}\label{eq:grazing-res-F}
(\partial_t + v \cdot \nabla_x) \widetilde F = 2\pi c_\phi \omega \, \QL(\widetilde F, \widetilde F) + \Res, \qquad \widetilde F|_{t=0} = \widetilde F_0,
\end{equation}
with
\begin{gather*}
\sup_{t \in [0, T]} \sum_{|\nu| \le 3} \|\partial_v^\nu \widetilde F(t)\|_{\infty, 2\beta + \delta_0} \le M_F < \infty, \\
\|\nabla_x \widetilde F_0\|_{\infty, 2\beta} < \infty, \qquad
\varepsilon_{\mathrm{res}} := \sup_{t \in [0, T]} \|\Res(t)\|_{\infty, \gamma(t)} < \infty.
\end{gather*}
Let $C_* = C_*(\phi, \beta, \delta_0)(3 M_F) > 0$ (choosing a positive upper bound, or interpreting $(e^{\omega C_* T} - 1)/(\omega C_*)$ as $T$ if $C_* = 0$) and $C_R = C_R(\phi, \beta, \delta_0)$ be the constants from Theorem~\ref{thm:gronwall-perturbed} with $A = 2 M_F$. Whenever $\lambda \in (0, \lambda_0]$ and $\varepsilon_{\mathrm{res}}$ satisfy
\begin{equation}\label{eq:small-total-err}
\frac{e^{\omega C_* T} - 1}{\omega C_*} \Big( \omega C_R M_F^2 \eps_R(\lambda) + \varepsilon_{\mathrm{res}} \Big) \le \frac{1}{2} M_F,
\end{equation}
the Boltzmann Cauchy problem
\begin{equation}\label{eq:grazing-res-g}
(\partial_t + v \cdot \nabla_x) g_\alpha = \omega \, Q_\alpha(g_\alpha, g_\alpha) \quad \text{on } [0, T] \times \R^3 \times \R^3, \qquad g_\alpha|_{t=0} = \widetilde F_0,
\end{equation}
admits a unique nonnegative classical solution $g_\alpha \in C^1([0, T] \times \R^3 \times \R^3)$ satisfying
\[
\sup_{t \in [0, T]} \|g_\alpha(t)\|_{\infty, \gamma(t)} \le 2 M_F
\]
and
\begin{equation}\label{eq:grazing-res-err}
\sup_{t \in [0, T]} \|g_\alpha(t) - \widetilde F(t)\|_{\infty, 2\beta + \delta_0/4} \le \frac{e^{\omega C_* T} - 1}{\omega C_*} \Big( \omega C_R M_F^2 \eps_R(\lambda) + \varepsilon_{\mathrm{res}} \Big).
\end{equation}
Moreover, if $\|\widetilde F_0\|_{\Bol, 2\beta} < \infty$, then $\sup_{t \in [0, T]} \|g_\alpha(t)\|_{\Bol, \beta} < \infty$ and $g_\alpha$ conserves total mass and kinetic energy:
\begin{equation}\label{eq:mass-cons}
\begin{aligned}
\iint_{\R^3 \times \R^3} g_\alpha(t, x, v) \dd x \dd v &= \iint_{\R^3 \times \R^3} \widetilde F_0(x, v) \dd x \dd v, \\
\iint_{\R^3 \times \R^3} |v|^2 g_\alpha(t, x, v) \dd x \dd v &= \iint_{\R^3 \times \R^3} |v|^2 \widetilde F_0(x, v) \dd x \dd v
\end{aligned}
\end{equation}
for all $t \in [0, T]$.
\end{theorem}

\begin{proof}
If $M_F = 0$, then $\widetilde F \equiv 0$, $\Res \equiv 0$, and $g_\alpha \equiv 0$ satisfies all claims trivially; assume henceforth $M_F > 0$. Fix $\lambda \in (0, \lambda_0]$ obeying~\eqref{eq:small-total-err}, and let $\Delta t = \Delta t(\alpha, \omega, M_F, \beta, \delta_0, T) > 0$ be the fixed step size from Proposition~\ref{prop:local-classical} with $M = M_F$. Partition $[0, T]$ by $t_k := \min(T, k \Delta t)$ for $k = 0, 1, \dots, N_{\mathrm{step}} := \lceil T / \Delta t \rceil$.

At $k = 0$, $g_{\mathrm{in}} = \widetilde F_0$ is nonnegative, $C^1$, and obeys $\|\widetilde F_0\|_{\infty, \gamma(0)} \le M_F \le \frac{3}{2} M_F$, $\|\vbr{v}^2 e^{\gamma(0)|v|^2} \widetilde F_0\|_\infty \le C(\delta_0) M_F < \infty$ (since $\gamma(0) = 2\beta + \frac{\delta_0}{2} < 2\beta + \delta_0$), and $\|\nabla_x \widetilde F_0\|_{\infty, 2\beta} + \|\nabla_v \widetilde F_0\|_{\infty, 2\beta} < \infty$. Assume inductively that we have constructed a unique nonnegative classical solution $g_\alpha \in C^1([0, t_k] \times \R^3 \times \R^3)$ of~\eqref{eq:grazing-res-g} satisfying
\begin{align*}
\sup_{t \in [0, t_k]} \|g_\alpha(t)\|_{\infty, \gamma(t)} &\le 2 M_F, \qquad
\sup_{t \in [0, t_k]} \|\vbr{v}^2 e^{\gamma(t)|v|^2} g_\alpha(t)\|_\infty < \infty, \\
\sup_{t \in [0, t_k]} \big(\|\nabla_x g_\alpha(t)\|_{\infty, \tilde\gamma(t)} &+ \|\nabla_v g_\alpha(t)\|_{\infty, \tilde\gamma(t)}\big) < \infty,
\end{align*}
and $\|g_\alpha(t_k)\|_{\infty, \gamma(t_k)} \le \frac{3}{2} M_F$. If $t_k < T$, Proposition~\ref{prop:local-classical} extends $g_\alpha$ uniquely to a nonnegative $C^1$ solution on $[t_k, t_{k+1}]$ satisfying~\eqref{eq:local-g-bound}--\eqref{eq:local-C1-bound}. At the gluing time $t_k$, both the left- and right-hand time derivatives equal $-v \cdot \nabla_x g_\alpha(t_k) + \omega Q_\alpha(g_\alpha(t_k), g_\alpha(t_k))$, so $g_\alpha \in C^1([0, t_{k+1}] \times \R^3 \times \R^3)$ and satisfies~\eqref{eq:galpha-v2-decay} on $[0, t_{k+1}]$ with $\sup_{t \in [0, t_{k+1}]} \|g_\alpha(t)\|_{\infty, \gamma(t)} \le 2 M_F$.

Now apply Theorem~\ref{thm:gronwall-perturbed} on $[0, t_{k+1}]$ with $A = 2 M_F$ and $g_\alpha(0) - \widetilde F(0) = 0$. By~\eqref{eq:gronwall-conclusion} and~\eqref{eq:small-total-err},
\[
\sup_{t \in [0, t_{k+1}]} \|g_\alpha(t) - \widetilde F(t)\|_{\infty, \gamma(t)} \le \frac{e^{\omega C_* T} - 1}{\omega C_*} \Big( \omega C_R M_F^2 \eps_R(\lambda) + \varepsilon_{\mathrm{res}} \Big) \le \frac{1}{2} M_F,
\]
which resets the endpoint norm to
\[
\|g_\alpha(t_{k+1})\|_{\infty, \gamma(t_{k+1})} \le \|\widetilde F(t_{k+1})\|_{\infty, \gamma(t_{k+1})} + \frac{1}{2} M_F \le \frac{3}{2} M_F.
\]
Inducting for $k = 0, 1, \dots, N_{\mathrm{step}} - 1$ constructs $g_\alpha \in C^1([0, T] \times \R^3 \times \R^3)$ on all of $[0, T]$, and since $\gamma(t) \ge 2\beta + \frac{\delta_0}{4}$,~\eqref{eq:grazing-res-err} follows immediately. Moreover, $g_\alpha$ is unique among all classical solutions $\tilde g$ of~\eqref{eq:grazing-res-g} satisfying $\widetilde A := \sup_{t \in [0, T]} \|\tilde g(t)\|_{\infty, 2\beta} < \infty$: indeed, setting $\hat\gamma(t) := 2\beta - \frac{\beta}{2T} t$ and subtracting the unweighted Duhamel formulas of $g_\alpha$ and $\tilde g$ on any subinterval $[s_0, s_1] \subset [0, T]$ of length $\widehat{\Delta t} := s_1 - s_0$ satisfying $4 C_{\mathrm{V}} \omega \alpha (2 M_F + \widetilde A) \sqrt{\widehat{\Delta t}} \le \frac{1}{2}$, Lemma~\ref{lem:bilinear-volterra} (applied with $\gamma_1 \equiv 2\beta \ge \hat\gamma$) yields $\sup_{[s_0, s_1]} \|g_\alpha - \tilde g\|_{\infty, \hat\gamma} \le \frac{1}{2} \sup_{[s_0, s_1]} \|g_\alpha - \tilde g\|_{\infty, \hat\gamma}$ whenever $g_\alpha(s_0) = \tilde g(s_0)$, so marching across $[0, T]$ in steps of length $\widehat{\Delta t}$ forces $\tilde g \equiv g_\alpha$.

Finally, suppose $\|\widetilde F_0\|_{\Bol, 2\beta} < \infty$. Because $\sup_{t \in [0, T]} \|g_\alpha(t)\|_{\infty, 2\beta} \le 2 M_F$ and the collision operator $\omega Q_\alpha$ has finite impact area $\pi$ and conserves kinetic energy, the exact iteration proof of~\cite[Proposition~2.9]{OpenAI2026} (carried out at fixed $\alpha, \omega$ without requiring $\nabla_x \widetilde F_0$ for the density envelope alone) yields $\sup_{t \in [0, T]} \|g_\alpha(t)\|_{\Bol, \beta} < \infty$. In particular,
\[
\sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} \vbr{v}^4 g_\alpha(t, x, v) \dd x \dd v < \infty.
\]
For any smooth radial cutoff $\chi_R(x) = \chi(x/R) \in C^\infty_c(B_{2R})$ with $0 \le \chi \le 1$, $\chi \equiv 1$ on $B_1$, and $|\nabla \chi_R| \le C / R$, multiply~\eqref{eq:grazing-res-g} by $\chi_R(x) \psi(v)$ with $\psi(v) \in \{1, |v|^2\}$ and integrate over $\R^3 \times \R^3$. At each $x$, absolute integrability of $|v - v_*| \vbr{v}^2 g_\alpha(x, v) g_\alpha(x, v_*)$ and the scattering involution of~\cite[Lemma~2.7]{OpenAI2026} (together with kinetic energy conservation $|v'|^2 + |v'_*|^2 = |v|^2 + |v_*|^2$) give $\int_{\R^3} \psi(v) Q_\alpha(g_\alpha, g_\alpha)(t, x, v) \dd v = 0$. Integrating by parts in $x$ yields
\begin{align*}
&\left| \iint_{\R^3 \times \R^3} \chi_R(x) \psi(v) \big(g_\alpha(t, x, v) - \widetilde F_0(x, v)\big) \dd x \dd v \right| \\
&\qquad \le \int_0^t \iint_{\R^3 \times \R^3} \frac{C}{R} |v| \psi(v) g_\alpha(s, x, v) \dd x \dd v \dd s \xrightarrow{R \to \infty} 0,
\end{align*}
proving~\eqref{eq:mass-cons} by dominated convergence.
\end{proof}

To upgrade weighted supremum convergence to uniform-in-$t$ $L^1$ convergence for probability densities, we record an elementary uniform-tightness consequence of Scheff\'e's lemma.

\begin{lemma}[Uniform-in-time $L^1$ convergence via Scheff\'e tightness]\label{lem:scheffe-L1}
Let $f \in C([0, T] \times \R^3 \times \R^3)$ be nonnegative with $\iint_{\R^3 \times \R^3} f(t, x, v) \dd x \dd v = 1$ for all $t \in [0, T]$. Let $(g_n)_{n \ge 1}$ be a sequence of nonnegative measurable functions on $[0, T] \times \R^3 \times \R^3$ with $\iint_{\R^3 \times \R^3} g_n(t, x, v) \dd x \dd v = 1$ for all $t \in [0, T]$ and $\sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{\infty, \gamma_*} \to 0$ as $n \to \infty$ for some $\gamma_* > 0$. Then
\begin{equation}\label{eq:scheffe-L1}
\lim_{n \to \infty} \sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{L^1(\R^3 \times \R^3)} = 0.
\end{equation}
\end{lemma}

\begin{proof}
Because $f \ge 0$ is continuous on $[0, T] \times \R^6$ and $\iint f(t) \dd x \dd v = 1$ for all $t \in [0, T]$, Scheff\'e's lemma implies that $t \mapsto f(t)$ is continuous from the compact interval $[0, T]$ into $L^1(\R^3 \times \R^3)$. Given any $\eta > 0$, cover $[0, T]$ by finitely many times $t_1, \dots, t_m$ such that for every $t \in [0, T]$ there is $j$ with $\|f(t) - f(t_j)\|_{L^1} < \eta$, and pick $R > 0$ so large that $\max_{1 \le j \le m} \iint_{|x| > R} f(t_j) \dd x \dd v < \eta$. Then $\sup_{t \in [0, T]} \iint_{|x| > R} f(t) \dd x \dd v < 2\eta$.

Since $g_n(t) \ge 0$, $f(t) \ge 0$, and $\iint g_n(t) = \iint f(t) = 1$, we have the exact identity $\|g_n(t) - f(t)\|_{L^1} = 2 \iint (f(t) - g_n(t))_+ \dd x \dd v$. Splitting at $|x| \le R$ versus $|x| > R$ and using $(f(t) - g_n(t))_+ \le f(t)$ on $|x| > R$ gives
\[
\sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{L^1} \le 2 \cdot \frac{4\pi}{3} R^3 \left(\frac{\pi}{\gamma_*}\right)^{3/2} \sup_{t \in [0, T]} \|g_n(t) - f(t)\|_{\infty, \gamma_*} + 4\eta.
\]
Sending $n \to \infty$ and then $\eta \downarrow 0$ yields~\eqref{eq:scheffe-L1}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grazing}]
Apply Theorem~\ref{thm:grazing-res} with $\omega = 1$, $\widetilde F = f$, and $\Res = 0$. Since $\eps_R(\lambda) \to 0$ as $\lambda \downarrow 0$, condition~\eqref{eq:small-total-err} holds for all $\lambda \in (0, \lambda_1]$ with $\lambda_1 = \lambda_1(\phi, \beta, \delta_0, T, M_f) \in (0, \lambda_0]$ sufficiently small, proving (i) and (ii). Under the additional hypotheses of (iii),~\eqref{eq:mass-cons} gives $\iint g_\alpha(t) = \iint f_0 = 1$ for every $t \in [0, T]$, and Lemma~\ref{lem:scheffe-L1} (with $\gamma_* = 2\beta + \frac{\delta_0}{4}$) implies~\eqref{eq:thm-grazing-L1}.
\end{proof}

\subsection{Exact Boltzmann--Grad rescaling and proof of Theorem~\ref{thm:landau-newton}}

We now bridge the grazing Boltzmann solution $g_\alpha$ of Theorem~\ref{thm:grazing} to the deterministic Newtonian particle system~\eqref{eq:newton-intro} via the regular-lifespan Boltzmann--Grad limit~\cite[Theorem~A]{OpenAI2026}.

\begin{proof}[Proof of Theorem~\ref{thm:landau-newton}]
Fix $\lambda \in (0, \lambda_1]$ (with $\lambda_1$ from Theorem~\ref{thm:grazing}) and $\alpha = d_\lambda^{-1} \ge 1$, and let $g_\alpha \in C^1([0, T] \times \R^3 \times \R^3)$ be the unique nonnegative classical probability-density solution of $(\partial_t + v \cdot \nabla_x) g_\alpha = Q_\alpha(g_\alpha, g_\alpha)$, $g_\alpha|_{t=0} = f_0$, supplied by Theorem~\ref{thm:grazing}.

\emph{Step 1: Exact probability-preserving rescaling to unit collision rate.}
Define the rescaled time and space coordinates $(s, y) \in [0, \widetilde T_\alpha] \times \R^3$ with $\widetilde T_\alpha := \alpha^{-1/2} T$ via $(t, x) = (\alpha^{1/2} s, \alpha^{1/2} y)$, and set
\begin{equation}\label{eq:bg-rescale}
\tilde g_\alpha(s, y, v) := \alpha^{3/2} g_\alpha\big(\alpha^{1/2} s,\, \alpha^{1/2} y,\, v\big), \qquad \tilde f_{0, \alpha}(y, v) := \alpha^{3/2} f_0\big(\alpha^{1/2} y,\, v\big).
\end{equation}
We verify every hypothesis of~\cite[Theorem~A]{OpenAI2026} for the pair potential $\Phi_\lambda$ and kinetic solution $\tilde g_\alpha$ on $[0, \widetilde T_\alpha]$:
\begin{enumerate}[label=(\alph*)]
\item \emph{Potential class:} By Assumption~\ref{ass:potential}, $\Phi_\lambda(q) = \lambda \phi(|q|)$ satisfies~\cite[Assumption~2.1]{OpenAI2026} (with stability constant $B = 0$) at fixed $\lambda$.
\item \emph{Kinetic equation and normalization:} Changing variables $x = \alpha^{1/2} y$ gives $\iint \tilde g_\alpha(s, y, v) \dd y \dd v = \iint g_\alpha(\alpha^{1/2} s, x, v) \dd x \dd v = 1$, and the chain rule gives
\begin{align*}
(\partial_s + v \cdot \nabla_y) \tilde g_\alpha(s, y, v)
&= \alpha^2 (\partial_t + v \cdot \nabla_x) g_\alpha(\alpha^{1/2} s, \alpha^{1/2} y, v) \\
&= \alpha^3 Q_{\Phi_\lambda}(g_\alpha, g_\alpha)(\alpha^{1/2} s, \alpha^{1/2} y, v) = Q_{\Phi_\lambda}(\tilde g_\alpha, \tilde g_\alpha)(s, y, v),
\end{align*}
where the last equality uses the bilinearity of $Q_{\Phi_\lambda}$ and the factor $(\alpha^{3/2})^2 = \alpha^3$. Thus $\tilde g_\alpha \in C^1([0, \widetilde T_\alpha] \times \R^3 \times \R^3)$ is a nonnegative classical probability-density solution of~\cite[Eq.~(1.4)]{OpenAI2026}.
\item \emph{Gaussian and spatially summable envelopes:} From Theorem~\ref{thm:grazing}(i),
\[
\sup_{0 \le s \le \widetilde T_\alpha} \sup_{y, v} e^{2\beta |v|^2} \tilde g_\alpha(s, y, v) \le \alpha^{3/2} \sup_{0 \le t \le T} \|g_\alpha(t)\|_{\infty, 2\beta + \delta_0/4} \le 2 \alpha^{3/2} M_f < \infty.
\]
For the initial datum $\tilde f_{0, \alpha}$, each rescaled ball $B(\alpha^{1/2} k, \alpha^{1/2})$ ($k \in \Z^3$) is covered by lattice unit balls $B(\ell, 1)$ ($\ell \in \Z^3$) with $|\ell - \alpha^{1/2} k| \le \alpha^{1/2} + 1$; conversely, since $\alpha \ge 1$, each $\ell \in \Z^3$ satisfies $|\ell - \alpha^{1/2} k| \le \alpha^{1/2} + 1$ for at most $C_d$ lattice points $k \in \Z^3$ (an absolute geometric constant). Hence
\[
\|\tilde f_{0, \alpha}\|_{\Bol, 2\beta} = \alpha^{3/2} \sum_{k \in \Z^3} \sup_{|x - \alpha^{1/2} k| \le \alpha^{1/2},\, v} e^{2\beta |v|^2} f_0(x, v) \le C_d \alpha^{3/2} \|f_0\|_{\Bol, 2\beta} < \infty,
\]
and identically $\|\nabla_y \tilde f_{0, \alpha}\|_{\Bol, 2\beta} \le C_d \alpha^2 \|\nabla_x f_0\|_{\Bol, 2\beta} < \infty$ by~\eqref{eq:thm-newton-f0}.
\end{enumerate}

\emph{Step 2: Microscopic coordinate correspondence and exact $L^1$ isometry.}
For any $\eps > 0$, consider the Boltzmann--Grad Newtonian system of~\cite[Eq.~(2.2), (2.7)]{OpenAI2026} with potential $\Phi_\lambda$, interaction range $\eps$, activity $\mu_\eps = \eps^{-2}$, and initial probability density $\tilde f_{0, \alpha}$, evolving trajectories $(Y_i(s), V_i(s))_{i=1}^N$ on $s \in [0, \widetilde T_\alpha]$ with rescaled factorial marginals $\widetilde F_k^{\eps, \lambda}(s, Y_k, V_k)$. Set
\begin{equation}\label{eq:micro-coord-map}
\delta := \alpha^{1/2} \eps, \qquad X_i(t) := \alpha^{1/2} Y_i(\alpha^{-1/2} t), \qquad \widetilde V_i(t) := V_i(\alpha^{-1/2} t) \qquad (t \in [0, T]).
\end{equation}
Then:
\begin{itemize}
\item $\dot X_i(t) = \widetilde V_i(t)$ and
\[
\dot{\widetilde V}_i(t) = \alpha^{-1/2} \dot V_i(\alpha^{-1/2} t) = -\frac{1}{\alpha^{1/2} \eps} \sum_{j \neq i} (\nabla \Phi_\lambda)\!\left(\frac{Y_i - Y_j}{\eps}\right) = -\frac{1}{\delta} \sum_{j \neq i} (\nabla \Phi_\lambda)\!\left(\frac{X_i(t) - X_j(t)}{\delta}\right),
\]
which is identically~\eqref{eq:newton-intro}.
\item At $t = 0$, the pairwise exclusion $|Y_i - Y_j| > \eps$ is identical to $|X_i - X_j| > \delta$, the density transform $\tilde f_{0, \alpha}(Y_i, V_i) \dd Y_i \dd V_i = f_0(X_i, \widetilde V_i) \dd X_i \dd \widetilde V_i$ is exact, and the activity is $\mu = \mu_\eps = \eps^{-2} = \alpha \delta^{-2}$, matching~\eqref{eq:physical-activity}.
\item By~\eqref{eq:factorial-marginal}, the factorial marginals relate by $F_k^{\delta, \lambda}(t, X_k, V_k) = \alpha^{-3k/2} \widetilde F_k^{\eps, \lambda}(\alpha^{-1/2} t, \alpha^{-1/2} X_k, V_k)$. Changing variables $Y_k = \alpha^{-1/2} X_k$ (Jacobian $\alpha^{-3k/2}$) therefore gives the exact $L^1$ isometry
\begin{equation}\label{eq:L1-isometry}
\big\| F_k^{\delta, \lambda}(t) - g_\alpha(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = \big\| \widetilde F_k^{\eps, \lambda}(\alpha^{-1/2} t) - \tilde g_\alpha(\alpha^{-1/2} t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)}
\end{equation}
for every $t \in [0, T]$ and every $k \ge 1$.
\end{itemize}

\emph{Step 3: Diagonal threshold $\delta_*(\lambda)$ and convergence of marginals and observables.}
At each fixed $\lambda \in (0, \lambda_1]$, Step 1 verifies every hypothesis of~\cite[Theorem~A]{OpenAI2026} for $\tilde g_\alpha$ on $[0, \widetilde T_\alpha]$. Hence, by~\cite[Theorem~A]{OpenAI2026} and the exact isometry~\eqref{eq:L1-isometry}, for every fixed integer $k \ge 1$,
\[
\lim_{\delta \downarrow 0} \sup_{0 \le t \le T} \big\| F_k^{\delta, \lambda}(t) - g_\alpha(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} = 0.
\]
Consequently, for each $\lambda \in (0, \lambda_1]$ we can pick an integer $m(\lambda) := \lceil \lambda^{-1} \rceil$ and a strictly positive threshold $\delta_*(\lambda) \in (0, \lambda / \alpha)$ so small that for all $\delta \in (0, \delta_*(\lambda)]$ and all integers $1 \le k \le m(\lambda)$,
\begin{equation}\label{eq:delta-star-choice}
\sup_{0 \le t \le T} \big\| F_k^{\delta, \lambda}(t) - g_\alpha(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \le \lambda.
\end{equation}
(Note that $0 < \delta_*(\lambda) < \lambda / \alpha$ immediately ensures $\alpha \delta_*(\lambda) < \lambda \to 0$ and $\lim_{\lambda \downarrow 0} \delta_*(\lambda) = 0$.)

Now fix any integer $k \ge 1$, and consider any sequence $(\delta, \lambda) \to (0, 0)$ with $0 < \delta \le \delta_*(\lambda)$. As soon as $\lambda \le \min(\lambda_1, k^{-1})$ (so $k \le m(\lambda)$), the triangle inequality,~\eqref{eq:delta-star-choice}, and the standard $L^1$ tensor-power telescoping bound $\|g_\alpha^{\otimes k} - f^{\otimes k}\|_{L^1} \le k \|g_\alpha - f\|_{L^1}$ (valid since both $g_\alpha(t)$ and $f(t)$ are probability densities) give
\[
\sup_{0 \le t \le T} \big\| F_k^{\delta, \lambda}(t) - f(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \le \lambda + k \sup_{0 \le t \le T} \|g_\alpha(t) - f(t)\|_{L^1(\R^3 \times \R^3)}.
\]
By Theorem~\ref{thm:grazing}(iii), the right-hand side tends to $0$ as $(\delta, \lambda) \to (0, 0)$, establishing~\eqref{eq:thm-newton-L1}.

Finally, for any $a \in C^\infty_c(\R^3 \times \R^3; \R)$, write $\mathcal{I}_a(t) := \iint_{\R^3 \times \R^3} a(z) f(t, z) \dd z$. Expanding the square via~\eqref{eq:factorial-marginal} for $k = 1, 2$ gives
\begin{align*}
\E\!\left[ \left( \frac{1}{\mu} \sum_{i=1}^N a\big(z_i(t)\big) - \mathcal{I}_a(t) \right)^2 \right]
&= \iint a(z_1) a(z_2) \Big( F_2^{\delta, \lambda}(t, z_1, z_2) - f(t, z_1) f(t, z_2) \Big) \dd z_1 \dd z_2 \\
&\quad - 2 \mathcal{I}_a(t) \int a(z) \Big( F_1^{\delta, \lambda}(t, z) - f(t, z) \Big) \dd z + \frac{1}{\mu} \int a(z)^2 F_1^{\delta, \lambda}(t, z) \dd z.
\end{align*}
Since $\|F_1^{\delta, \lambda}(t)\|_{L^1} = \mu^{-1} \E[N] \le 1$ (from~\cite[Proposition~2.4]{OpenAI2026}) and $\mu = \alpha \delta^{-2} \to \infty$, we obtain
\begin{align*}
&\sup_{0 \le t \le T} \E\!\left[ \left( \frac{1}{\mu} \sum_{i=1}^N a\big(z_i(t)\big) - \mathcal{I}_a(t) \right)^2 \right] \\
&\quad \le \|a\|_\infty^2 \left( \sup_{0 \le t \le T} \|F_2^{\delta, \lambda}(t) - f(t)^{\otimes 2}\|_{L^1} + 2 \sup_{0 \le t \le T} \|F_1^{\delta, \lambda}(t) - f(t)\|_{L^1} + \frac{1}{\mu} \right) \longrightarrow 0.
\end{align*}
Chebyshev's inequality immediately yields~\eqref{eq:thm-newton-emp}.
\end{proof}

\begin{remark}[Independent Boltzmann--Grad bridge via Deng--Jiang--Wu]\label{rem:djw-bridge}
Suppose $\phi$ satisfies Assumption~\ref{ass:potential} with $s \in (0, 1]$ and additionally obeys:
\begin{enumerate}[label=(\roman*)]
\item $|\phi'(r)| > 0$ and $r \phi''(r) + 2\phi'(r) \ge 0$ for all $r \in (0, 1)$, and
\item $|\phi'(1 - \eta)| \gtrsim \eta^{C_{\mathrm{DJW}}}$ for $0 < \eta \le \eta_{\mathrm{DJW}}$ and some constant $C_{\mathrm{DJW}} \ge 3$.
\end{enumerate}
Within Assumption~\ref{ass:potential}, condition~(i) forces the screened Coulomb exponent $s = 1$: indeed, for $0 < s < 1$ we have $r \phi''(r) + 2\phi'(r) = s(s - 1)\psi(0) r^{-s-1} + o(r^{-s-1}) < 0$ as $r \downarrow 0$, whereas for $s = 1$ the identity $r \phi''(r) + 2\phi'(r) = \psi''(r)$ holds identically, so every strictly convex cutoff $\psi$ vanishing to finite exact order $m \ge 4$ at $r = 1$---for instance $\psi(r) = (1 - r)^4 \mathbf{1}_{[0, 1]}(r)$---satisfies both Assumption~\ref{ass:potential} and conditions~(i)--(ii). For every such $s = 1$ potential, $\Phi_\lambda$ satisfies~\cite[Assumptions~1.5--1.7]{DJW2026}, so Step~3 of the proof of Theorem~\ref{thm:landau-newton} can invoke Deng--Jiang--Wu~\cite[Theorem~1.8]{DJW2026} (whose cumulant reduction builds on~\cite[Section~6 and Proposition~A.1]{DHM2024}) completely independently of~\cite{OpenAI2026}. In this subclass, at each fixed $\lambda \in (0, \lambda_1]$ and for all sufficiently small $\delta > 0$, the Boltzmann--Grad error obeys the explicit polynomial bound $\sup_{0 \le t \le T} \|F_k^{\delta, \lambda}(t) - g_\alpha(t)^{\otimes k}\|_{L^1} \le (\alpha^{-1/2} \delta)^{\theta_{\mathrm{DJW}}}$ uniformly for all $1 \le k \le |\log(\alpha^{-1/2} \delta)|$, where $\theta_{\mathrm{DJW}} = \theta_{\mathrm{DJW}}(C_{\mathrm{DJW}}) > 0$.
\end{remark}

\section{Finite-mass spatial localization and the compressible Euler limit}\label{sec:euler-limit}

Solutions of the Landau equation arising in hydrodynamic limits relax to the normalized global Maxwellian equilibrium $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ of~\eqref{eq:local-maxwellian} as $|x| \to \infty$ and therefore have infinite total mass on $\R^3 \times \R^3$. To bridge these infinite-mass kinetic states to the finite-mass grand-canonical particle framework of~\cite{OpenAI2026}, we first establish a general spatial-localization and rescaling proposition covering both the compressible Euler scaling ($(\sigma, \kappa_*) = (0, 1)$) and the diffusive Navier--Stokes--Fourier scaling ($(\sigma, \kappa_*) = (1, 2)$). We then verify all required weighted regularity and asymptotic decay bounds for the compressible Euler--Landau family of~\cite{DuanYangYu2022} and prove Theorem~\ref{thm:euler-newton}.

Throughout Sections~\ref{sec:euler-limit} and~\ref{sec:nsf-limit}, to distinguish the Gaussian weight margin from the microscopic interaction range $\delta > 0$, we denote the Gaussian margin by $\delta_0 > 0$ and write
\begin{equation}\label{eq:gamma-sec56}
\gamma(t) := 2\beta + \frac{\delta_0}{2} - \frac{\delta_0}{4 T} t \in \left[2\beta + \frac{\delta_0}{4},\; 2\beta + \frac{\delta_0}{2}\right], \qquad t \in [0, T].
\end{equation}

\subsection{Finite-mass spatial cutoff residual and microscopic rescaling}\label{subsec:cutoff-bridge}

Fix a smooth radial cutoff $\chi \in C^\infty_c(\R^3)$ such that $0 \le \chi \le 1$, $\chi(x) = 1$ for $|x| \le 1$, and $\chi(x) = 0$ for $|x| \ge 2$. For each radius $R \ge 1$, set $\chi_R(x) := \chi(x/R)$, so that $\supp(\chi_R) \subset B_{2R}$, $\chi_R \equiv 1$ on $B_R$, and $\|\nabla_x \chi_R\|_\infty \le C_\chi / R$ with $C_\chi := \|\nabla \chi\|_\infty$.

For $(\sigma, \kappa_*) \in \{(0, 1),\, (1, 2)\}$, $\Kn > 0$, and $T > 0$, consider a nonnegative classical solution $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ of the scaled Coulomb Landau equation
\begin{equation}\label{eq:landau-scaled}
\partial_t F^{\Kn} + \Kn^{-\sigma} v \cdot \nabla_x F^{\Kn} = \frac{\kappa_*}{\Kn^{1+\sigma}} \QL(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, T] \times \R^3 \times \R^3.
\end{equation}
Define the spatially localized profile and its total mass by
\begin{equation}\label{eq:FtildeR-def}
\widetilde F_R(t, x, v) := \chi_R(x) F^{\Kn}(t, x, v), \qquad M_R := \iint_{\R^3 \times \R^3} \chi_R(x) F^{\Kn}(0, x, v) \dd x \dd v.
\end{equation}
Since $\QL$ acts purely in the velocity variable and is bilinear, $\QL(\widetilde F_R, \widetilde F_R) = \chi_R^2 \QL(F^{\Kn}, F^{\Kn})$. Multiplying~\eqref{eq:landau-scaled} by $\chi_R(x)$ therefore shows that $\widetilde F_R$ satisfies the forced equation
\begin{equation}\label{eq:FtildeR-pde}
\partial_t \widetilde F_R + \Kn^{-\sigma} v \cdot \nabla_x \widetilde F_R = \frac{\kappa_*}{\Kn^{1+\sigma}} \QL(\widetilde F_R, \widetilde F_R) + \Res_R^{(\sigma)},
\end{equation}
with explicit residual
\begin{equation}\label{eq:ResR-def}
\Res_R^{(\sigma)}(t, x, v) := \frac{\kappa_*}{\Kn^{1+\sigma}} \chi_R(x)\big(1 - \chi_R(x)\big) \QL(F^{\Kn}, F^{\Kn})(t, x, v) + \Kn^{-\sigma} \big(v \cdot \nabla_x \chi_R(x)\big) F^{\Kn}(t, x, v).
\end{equation}

\begin{proposition}[Finite-mass localization, grazing approximation, and Newtonian rescaling]\label{prop:cutoff-rescaling}
Let $s \in [0, 1]$, let $\Phi_\lambda(q) = \lambda \psi(|q|)|q|^{-s}$ satisfy Assumption~\ref{ass:potential}, and let $(\sigma, \kappa_*) \in \{(0, 1),\, (1, 2)\}$, $\Kn > 0$, $T > 0$, and $\beta, \delta_0 > 0$ satisfy $2\beta + \delta_0 < \frac{1}{4}$. Suppose $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ is a nonnegative solution of~\eqref{eq:landau-scaled} satisfying:
\begin{enumerate}[label=(\roman*)]
\item \emph{Uniform weighted $C^3_v$ regularity:}
\begin{equation}\label{eq:hyp-C3v}
\sup_{t \in [0, T]} \sum_{|\nu| \le 3} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta + \delta_0} \le M_F < \infty, \qquad \|\nabla_x F^{\Kn}(0)\|_{\infty, 2\beta + \delta_0} < \infty;
\end{equation}
\item \emph{Uniform asymptotic relaxation to $M$:}
\begin{equation}\label{eq:hyp-asymp-mu}
\lim_{R \to \infty} \sup_{t \in [0, T]} \sup_{|x| \ge R} \sum_{|\nu| \le 2} \sup_{v \in \R^3} e^{(2\beta+\delta_0)|v|^2} \big|\partial_v^\nu \big(F^{\Kn}(t, x, v) - M(v)\big)\big| = 0;
\end{equation}
\item \emph{Positive localized mass:} $M_R > 0$ for all $R \ge 1$.
\end{enumerate}
Set the constant $c_* := 2\pi c_\phi / \kappa_*$ (so $c_* = 2\pi c_\phi$ for $(\sigma, \kappa_*) = (0, 1)$ and $c_* = \pi c_\phi$ for $(\sigma, \kappa_*) = (1, 2)$). Then the following hold:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform residual decay:} For every $R \ge 1$, one has $\sup_{t \in [0, T]} \sum_{|\nu| \le 3} \|\partial_v^\nu \widetilde F_R(t)\|_{\infty, 2\beta + \delta_0} \le M_F$, and moreover
\begin{equation}\label{eq:ResR-vanish}
\lim_{R \to \infty} \sup_{t \in [0, T]} \|\Res_R^{(\sigma)}(t)\|_{\infty, \gamma(t)} = 0.
\end{equation}
\item \emph{Grazing Boltzmann approximation:} There exist constants $C(\Kn, T) < \infty$ (depending on $\Kn, T, \phi, \beta, \delta_0, M_F$, but completely independent of $R$ and $\alpha$), $R_0 = R_0(\Kn, T) \ge 1$, and $\lambda_0 = \lambda_0(\Kn, T) \in (0, 1/2]$ such that for every $R \ge R_0$ and every $\lambda \in (0, \lambda_0]$ (with $\alpha = d_\lambda^{-1}$), the rescaled Boltzmann equation
\begin{equation}\label{eq:galphaR-pde}
\partial_t g_{\alpha, R} + \Kn^{-\sigma} v \cdot \nabla_x g_{\alpha, R} = \frac{1}{c_* \Kn^{1+\sigma}} Q_\alpha(g_{\alpha, R}, g_{\alpha, R}), \qquad g_{\alpha, R}(0, x, v) = \chi_R(x) F^{\Kn}(0, x, v),
\end{equation}
admits a unique nonnegative classical solution $g_{\alpha, R} \in C^1([0, T] \times \R^3 \times \R^3)$ conserving total mass $\iint g_{\alpha, R}(t) \dd x \dd v = M_R$ and kinetic energy $\iint |v|^2 g_{\alpha, R}(t) \dd x \dd v = \iint |v|^2 \chi_R F^{\Kn}(0) \dd x \dd v$, and obeying
\begin{equation}\label{eq:galphaR-error}
\sup_{t \in [0, T]} \|g_{\alpha, R}(t) - \widetilde F_R(t)\|_{\infty, 2\beta + \delta_0/4} \le C(\Kn, T) \left( \eps_R(\lambda) + \sup_{t \in [0, T]} \|\Res_R^{(\sigma)}(t)\|_{\infty, \gamma(t)} \right),
\end{equation}
where $\eps_R(\lambda)$ is the consistency modulus in~\eqref{eq:intro-rate}.
\item \emph{Exact Newtonian rescaling and marginal convergence:} For fixed $(\Kn, R, \alpha)$ as in~(2), define
\begin{equation}\label{eq:openai-rescaling}
L := \sqrt{\frac{c_* \Kn}{M_R \alpha}}, \qquad y := L x, \qquad s_{\mathrm{kin}} := \frac{L}{\Kn^\sigma} t, \qquad \hat g(s_{\mathrm{kin}}, y, v) := \frac{1}{M_R L^3} g_{\alpha, R}(t, x, v).
\end{equation}
For each $\delta > 0$, set $\eps := L \delta = \delta \sqrt{c_* \Kn / (M_R \alpha)}$, and consider the Newtonian particle system~\eqref{eq:newton-intro} with interaction range $\delta$ and pair potential $\Phi_{\lambda, \delta}$, started from the grand-canonical law~\eqref{eq:gc-law} with initial probability density $f_{0, R} := M_R^{-1} \chi_R F^{\Kn}(0)$ and activity
\begin{equation}\label{eq:activity-bridge}
\mu_{\Kn, R, \alpha, \delta} := \frac{M_R \alpha}{c_* \Kn\,\delta^2}.
\end{equation}
Let $F_k^{(R)}(t, X_k, V_k) := M_R^k F_k^{\delta, \lambda}(\Kn^{-\sigma} t, X_k, V_k)$ ($k \ge 1$) be its density-normalized $k$-particle factorial marginal evaluated at kinetic time $t_{\mathrm{kin}} = \Kn^{-\sigma} t$, characterized for bounded measurable $a$ on $(\R^3 \times \R^3)^k$ by
\begin{equation}\label{eq:Fk-macro-def}
\int_{(\R^3 \times \R^3)^k} a(Z_k) F_k^{(R)}(t, Z_k) \dd Z_k = \left(\frac{c_* \Kn\,\delta^2}{\alpha}\right)^k \E \sum_{\substack{1 \le i_1, \dots, i_k \le N \\ i_1, \dots, i_k \text{ distinct}}} a\big(z_{i_1}(\Kn^{-\sigma} t), \dots, z_{i_k}(\Kn^{-\sigma} t)\big).
\end{equation}
Then $F_k^{(R)}(t, X_k, V_k) = M_R^k L^{3k} \hat F_k^\eps(s_{\mathrm{kin}}, L X_k, V_k)$, where $\hat F_k^\eps$ is the Boltzmann--Grad factorial density of~\cite{OpenAI2026} for initial probability density $\hat g(0)$, and for every fixed $k \ge 1$,
\begin{equation}\label{eq:Fk-L1-conv}
\begin{aligned}
\sup_{t \in [0, T]} \big\| F_k^{(R)}(t) - g_{\alpha, R}(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)}
&= M_R^k \sup_{s_{\mathrm{kin}} \in [0, L T / \Kn^\sigma]} \big\| \hat F_k^\eps(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \\
&\xrightarrow{\;\delta \downarrow 0\;} 0.
\end{aligned}
\end{equation}
Moreover, the one-particle marginal satisfies the energy-weighted convergence
\begin{equation}\label{eq:F1-weighted-conv}
\lim_{\delta \downarrow 0} \sup_{t \in [0, T]} \iint_{\R^3 \times \R^3} (1 + |v|^2) \big| F_1^{(R)}(t, x, v) - g_{\alpha, R}(t, x, v) \big| \dd x \dd v = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: Proof of (1).}
Since $\chi_R(x)$ is independent of $v$ and $0 \le \chi_R \le 1$, differentiating $\widetilde F_R = \chi_R F^{\Kn}$ in $v$ immediately gives $\sum_{|\nu| \le 3} \|\partial_v^\nu \widetilde F_R(t)\|_{\infty, 2\beta+\delta_0} \le \sum_{|\nu| \le 3} \|\partial_v^\nu F^{\Kn}(t)\|_{\infty, 2\beta+\delta_0} \le M_F$ for all $t \in [0, T]$ and all $R \ge 1$.

For the transport cutoff term in~\eqref{eq:ResR-def}, recall that $\gamma(t) \le 2\beta + \frac{\delta_0}{2}$ on $[0, T]$, so $|v| e^{(\gamma(t) - 2\beta - \delta_0)|v|^2} \le |v| e^{-\frac{\delta_0}{2}|v|^2} \le C(\delta_0)$. Thus
\begin{equation}\label{eq:Res-transport}
\sup_{t \in [0, T]} \big\| \Kn^{-\sigma} (v \cdot \nabla_x \chi_R) F^{\Kn}(t) \big\|_{\infty, \gamma(t)} \le \frac{C_\chi C(\delta_0) M_F}{\Kn^\sigma R} \xrightarrow{\;R \to \infty\;} 0.
\end{equation}
For the annulus collision term in~\eqref{eq:ResR-def}, note first that for any functions $a, b \in C^2_v(\R^3)$ with finite norms $\|a\|_{C^2_{v, 2\beta+\delta_0}} := \sum_{|\nu| \le 2} \sup_v e^{(2\beta+\delta_0)|v|^2} |\partial_v^\nu a(v)|$ and $\|b\|_{C^2_{v, 2\beta+\delta_0}}$, writing $P(v, v_*) := a(v) b(v_*)$ and $D := \nabla_v - \nabla_{v_*}$ as in~\eqref{eq:QL-expanded} yields
\[
\QL(a, b)(v) = \int_{\R^3} \left( -\frac{4(v - v_*)}{|v - v_*|^3} \cdot (D P)(v, v_*) + \frac{\Pperp_{v - v_*}}{|v - v_*|} : (D^2 P)(v, v_*) \right) \dd v_*.
\]
Since $|D P(v, v_*)| + |D^2 P(v, v_*)| \le C \|a\|_{C^2_{v, 2\beta+\delta_0}} \|b\|_{C^2_{v, 2\beta+\delta_0}} e^{-(2\beta+\delta_0)(|v|^2 + |v_*|^2)}$ and $\gamma(t) \le 2\beta + \frac{\delta_0}{2}$, multiplying by $e^{\gamma(t)|v|^2}$ gives
\begin{align}
e^{\gamma(t)|v|^2} |\QL(a, b)(v)|
&\le C \|a\|_{C^2_{v, 2\beta+\delta_0}} \|b\|_{C^2_{v, 2\beta+\delta_0}} e^{-\frac{\delta_0}{2}|v|^2} \nonumber \\
&\quad \times \int_{\R^3} \left(\frac{4}{|v - v_*|^2} + \frac{2}{|v - v_*|}\right) e^{-(2\beta+\delta_0)|v_*|^2} \dd v_* \nonumber \\
&\le C(\beta, \delta_0) \|a\|_{C^2_{v, 2\beta+\delta_0}} \|b\|_{C^2_{v, 2\beta+\delta_0}} \qquad \forall v \in \R^3. \label{eq:QL-weighted-bilinear}
\end{align}
Now write $\eta^{\Kn} := F^{\Kn} - M$. Because $\QL(M, M) = 0$ and $\QL$ is bilinear,
\[
\QL(F^{\Kn}, F^{\Kn}) = \QL(M, \eta^{\Kn}) + \QL(\eta^{\Kn}, M) + \QL(\eta^{\Kn}, \eta^{\Kn}).
\]
Since $2\beta + \delta_0 < \frac{1}{4}$, the global Maxwellian $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ satisfies $\|M\|_{C^2_{v, 2\beta+\delta_0}} \le C_{\beta, \delta_0} < \infty$. Moreover, $\chi_R(x)(1 - \chi_R(x))$ is supported in the annulus $R \le |x| \le 2R$ and bounded by $\frac{1}{4}$. Applying~\eqref{eq:QL-weighted-bilinear} pointwise in $(t, x)$ over $R \le |x| \le 2R$ gives
\begin{align*}
&\sup_{t \in [0, T]} \left\| \frac{\kappa_*}{\Kn^{1+\sigma}} \chi_R(1 - \chi_R) \QL(F^{\Kn}, F^{\Kn})(t) \right\|_{\infty, \gamma(t)} \\
&\quad \le \frac{C(\beta, \delta_0)}{\Kn^{1+\sigma}} \big(C_{\beta,\delta_0} + M_F\big) \sup_{t \in [0, T]} \sup_{|x| \ge R} \|\eta^{\Kn}(t, x, \cdot)\|_{C^2_{v, 2\beta+\delta_0}} \xrightarrow{\;R \to \infty\;} 0
\end{align*}
by~\eqref{eq:hyp-asymp-mu}. Combining this with~\eqref{eq:Res-transport} proves~\eqref{eq:ResR-vanish}.

\medskip
\noindent\emph{Step 2: Proof of (2).}
Pass to the kinetic time variable $\tau := \Kn^{-\sigma} t \in [0, \tau_{\max}]$ with $\tau_{\max} := T / \Kn^\sigma$. Setting $\widetilde F_R^{\mathrm{kin}}(\tau, x, v) := \widetilde F_R(\Kn^\sigma \tau, x, v)$ and $g_{\alpha, R}^{\mathrm{kin}}(\tau, x, v) := g_{\alpha, R}(\Kn^\sigma \tau, x, v)$, equations~\eqref{eq:FtildeR-pde} and~\eqref{eq:galphaR-pde} take the exact canonical form of Theorem~\ref{thm:grazing-res}:
\begin{align*}
(\partial_\tau + v \cdot \nabla_x) \widetilde F_R^{\mathrm{kin}} &= 2\pi c_\phi \omega \, \QL(\widetilde F_R^{\mathrm{kin}}, \widetilde F_R^{\mathrm{kin}}) + \Kn^\sigma \Res_R^{(\sigma)}(\Kn^\sigma \tau, x, v), \\
(\partial_\tau + v \cdot \nabla_x) g_{\alpha, R}^{\mathrm{kin}} &= \omega \, Q_\alpha(g_{\alpha, R}^{\mathrm{kin}}, g_{\alpha, R}^{\mathrm{kin}}), \qquad g_{\alpha, R}^{\mathrm{kin}}|_{\tau = 0} = \widetilde F_R(0),
\end{align*}
with $\omega := (c_* \Kn)^{-1}$ (so $2\pi c_\phi \omega = \kappa_* \Kn^{-1}$) and linearly decreasing exponent $\gamma^{\mathrm{kin}}(\tau) = 2\beta + \frac{\delta_0}{2} - \frac{\delta_0}{4\tau_{\max}} \tau = \gamma(t)$. By~(1), the bound $\sup_{\tau \in [0, \tau_{\max}]} \sum_{|\nu| \le 3} \|\partial_v^\nu \widetilde F_R^{\mathrm{kin}}(\tau)\|_{\infty, 2\beta+\delta_0} \le M_F$ is independent of $R$, while $\sup_{\tau \in [0, \tau_{\max}]} \|\Kn^\sigma \Res_R^{(\sigma)}(\Kn^\sigma \tau)\|_{\infty, \gamma^{\mathrm{kin}}(\tau)} \to 0$ as $R \to \infty$. Furthermore, $g_{\alpha, R}(0) = \chi_R F^{\Kn}(0) \ge 0$ is $C^1$ and compactly supported in $x \in B_{2R}$ with $\|g_{\alpha, R}(0)\|_{\Bol, 2\beta} + \|\nabla_x g_{\alpha, R}(0)\|_{\infty, 2\beta} < \infty$. Applying Theorem~\ref{thm:grazing-res} on $[0, \tau_{\max}]$ with rate $\omega = (c_* \Kn)^{-1}$ (whose Gr\"onwall constant depends only on $\phi, \beta, \delta_0, M_F, \omega, \tau_{\max}$, hence only on $\Kn, T, \phi, \beta, \delta_0, M_F$ and is completely independent of $R$ and $\alpha$) produces, for all $R \ge R_0(\Kn, T)$ and $\lambda \in (0, \lambda_0(\Kn, T)]$, a unique nonnegative classical solution $g_{\alpha, R} \in C^1([0, T] \times \R^3 \times \R^3)$ satisfying~\eqref{eq:galphaR-error}, $\sup_{t \in [0, T]} \|g_{\alpha, R}(t)\|_{\Bol, \beta} < \infty$, and mass conservation $\iint g_{\alpha, R}(t) \dd x \dd v = M_R$. Multiplying~\eqref{eq:galphaR-pde} by $\chi_{\tilde R}(x)|v|^2$, integrating by parts in $x$ using the finite Boltzmann envelope $\sup_{t \in [0, T]} \iint \vbr{v}^3 g_{\alpha, R}(t) \dd x \dd v < \infty$ and kinetic energy conservation $\int |v|^2 Q_\alpha(g_{\alpha, R}, g_{\alpha, R}) \dd v = 0$, and sending $\tilde R \to \infty$ gives conservation of kinetic energy $\iint |v|^2 g_{\alpha, R}(t) \dd x \dd v = \iint |v|^2 \chi_R F^{\Kn}(0) \dd x \dd v$.

\medskip
\noindent\emph{Step 3: Proof of (3).}
Fix $(\Kn, R, \alpha)$ as in~(2) and define $L, y, s_{\mathrm{kin}}, \hat g$ by~\eqref{eq:openai-rescaling}. Direct computation gives
\[
\iint_{\R^3 \times \R^3} \hat g(s_{\mathrm{kin}}, y, v) \dd y \dd v = \frac{1}{M_R L^3} \cdot L^3 \iint_{\R^3 \times \R^3} g_{\alpha, R}(t, x, v) \dd x \dd v = 1,
\]
and, since $Q_\alpha = \alpha Q_{\Phi_\lambda}$ is bilinear and acts purely in $v$,
\begin{align*}
(\partial_{s_{\mathrm{kin}}} + v \cdot \nabla_y) \hat g(s_{\mathrm{kin}}, y, v)
&= \frac{\Kn^\sigma}{L} \big(\partial_t + \Kn^{-\sigma} v \cdot \nabla_x\big) \frac{g_{\alpha, R}(t, x, v)}{M_R L^3} \\
&= \frac{\alpha}{c_* M_R L^4 \Kn} Q_{\Phi_\lambda}(g_{\alpha, R}, g_{\alpha, R})(t, x, v) \\
&= \frac{\alpha M_R L^2}{c_* \Kn} Q_{\Phi_\lambda}(\hat g, \hat g)(s_{\mathrm{kin}}, y, v) = Q_{\Phi_\lambda}(\hat g, \hat g)(s_{\mathrm{kin}}, y, v),
\end{align*}
where the last equality holds by our exact choice $L^2 = c_* \Kn / (M_R \alpha)$.

We verify all hypotheses of~\cite[Theorem~A]{OpenAI2026} for $\Phi_\lambda$ and $\hat g$ on $[0, s_{\max}]$ ($s_{\max} := L T / \Kn^\sigma$):
\begin{itemize}
\item By Assumption~\ref{ass:potential}, $\Phi_\lambda$ satisfies~\cite[Assumption~2.1]{OpenAI2026} with stability constant $B = 0$.
\item At initial time, $\hat g(0, y, v) = (M_R L^3)^{-1} \chi_R(y/L) F^{\Kn}(0, y/L, v) \ge 0$ is a $C^1$ probability density supported spatially in $B_{2 L R}$, which intersects only finitely many unit-ball neighborhoods of lattice points $k \in \Z^3$. By~\eqref{eq:hyp-C3v}, both $\|\hat g(0)\|_{\Bol, 2\beta}$ and $\|\nabla_y \hat g(0)\|_{\Bol, 2\beta}$ are finite.
\item By~\eqref{eq:galphaR-error} and~\eqref{eq:hyp-C3v}, $\sup_{s_{\mathrm{kin}} \in [0, s_{\max}]} \|\hat g(s_{\mathrm{kin}})\|_{\infty, 2\beta} < \infty$.
\end{itemize}
Under the rescaling $y_i(s_{\mathrm{kin}}) = L x_i(t_{\mathrm{kin}})$, $s_{\mathrm{kin}} = L t_{\mathrm{kin}} = L \Kn^{-\sigma} t$, and $\eps = L \delta$, the standard Newton equations~\eqref{eq:newton-intro} in $(x_i, v_i, t_{\mathrm{kin}})$ become identically
\[
\frac{\dd y_i}{\dd s_{\mathrm{kin}}} = v_i, \qquad \frac{\dd v_i}{\dd s_{\mathrm{kin}}} = -\frac{1}{\eps} \sum_{j \neq i} (\nabla \Phi_\lambda)\!\left(\frac{y_i - y_j}{\eps}\right),
\]
the initial exclusion $|x_i - x_j| > \delta$ is equivalent to $|y_i - y_j| > \eps$, the probability density transforms as $f_{0, R}(x, v) \dd x \dd v = \hat g(0, y, v) \dd y \dd v$, and the activity~\eqref{eq:activity-bridge} matches $\mu_{\Kn, R, \alpha, \delta} = \frac{M_R \alpha}{c_* \Kn\,\delta^2} = L^{-2} \delta^{-2} = \eps^{-2} = \mu_\eps$. Hence the law of $\{(y_i(s_{\mathrm{kin}}), v_i(s_{\mathrm{kin}}))\}_{i=1}^N$ is identically the grand-canonical Newtonian process of~\cite[Definition~2.3]{OpenAI2026} with activity $\mu_\eps = \eps^{-2}$ and initial probability density $\hat g(0)$. Comparing~\eqref{eq:Fk-macro-def} with~\cite[Eq.~(1.2)]{OpenAI2026} using $\frac{c_* \Kn\,\delta^2}{\alpha} = M_R \eps^2 = M_R \mu_\eps^{-1}$ and $\dd X_k = L^{-3k} \dd Y_k$ yields the exact relation $F_k^{(R)}(t, X_k, V_k) = M_R^k L^{3k} \hat F_k^\eps(s_{\mathrm{kin}}, L X_k, V_k)$. Changing variables $Y_k = L X_k$ in the $L^1$ integral and applying~\cite[Theorem~A]{OpenAI2026} proves~\eqref{eq:Fk-L1-conv}.

Finally, to deduce~\eqref{eq:F1-weighted-conv}, observe that because $\Phi_\lambda \ge 0$ and pairwise exclusion $|y_i(0) - y_j(0)| > \eps$ implies zero initial potential energy, conservation of total microscopic energy gives
\[
\frac{1}{2} \sum_{i=1}^N |v_i(s_{\mathrm{kin}})|^2 \le H_N\big(Z_N(s_{\mathrm{kin}})\big) = H_N\big(Z_N(0)\big) = \frac{1}{2} \sum_{i=1}^N |v_i(0)|^2.
\]
Taking expectations, multiplying by $\mu_\eps^{-1}$, and using $0 \le \hat F_1^\eps(0) \le \hat g(0)$ from~\cite[Proposition~2.4]{OpenAI2026} together with kinetic energy conservation for $\hat g$, we obtain for every $s_{\mathrm{kin}} \in [0, s_{\max}]$:
\begin{align*}
\iint_{\R^3 \times \R^3} |v|^2 \hat F_1^\eps(s_{\mathrm{kin}}, y, v) \dd y \dd v
&\le \iint_{\R^3 \times \R^3} |v|^2 \hat g(0, y, v) \dd y \dd v \\
&= \iint_{\R^3 \times \R^3} |v|^2 \hat g(s_{\mathrm{kin}}, y, v) \dd y \dd v.
\end{align*}
For any velocity cutoff $V > 0$, splitting at $|v| \le V$ versus $|v| > V$ therefore yields
\begin{align*}
\iint_{|v| > V} |v|^2 \hat F_1^\eps(s_{\mathrm{kin}}) \dd y \dd v
&\le \iint_{\R^3 \times \R^3} |v|^2 \hat g(s_{\mathrm{kin}}) \dd y \dd v - \iint_{|v| \le V} |v|^2 \hat F_1^\eps(s_{\mathrm{kin}}) \dd y \dd v \\
&\le \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}}) \dd y \dd v + V^2 \big\|\hat F_1^\eps(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big\|_{L^1(\R^3 \times \R^3)},
\end{align*}
whence
\begin{align*}
&\iint_{\R^3 \times \R^3} (1 + |v|^2) \big|\hat F_1^\eps(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big| \dd y \dd v \\
&\quad \le (1 + 2 V^2) \big\|\hat F_1^\eps(s_{\mathrm{kin}}) - \hat g(s_{\mathrm{kin}})\big\|_{L^1} + 2 \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}}) \dd y \dd v.
\end{align*}
By~\cite[Proposition~2.9]{OpenAI2026}, we have $\sup_{s_{\mathrm{kin}} \in [0, s_{\max}]} \|\hat g(s_{\mathrm{kin}})\|_{\Bol, \beta} < \infty$, so the velocity tail vanishes:
\[
\lim_{V \to \infty} \sup_{s_{\mathrm{kin}} \in [0, s_{\max}]} \iint_{|v| > V} |v|^2 \hat g(s_{\mathrm{kin}}) \dd y \dd v = 0.
\]
Sending $\eps \downarrow 0$ via~\eqref{eq:Fk-L1-conv} (with $k = 1$) and then $V \to \infty$, and scaling back to $(x, v)$ by multiplying by $M_R$, proves~\eqref{eq:F1-weighted-conv}.
\end{proof}

\subsection{Verification of weighted regularity for the Euler--Landau family}\label{subsec:euler-regularity}

Let $(\bar\rho, \bar u, \bar\theta)$ solve the compressible Euler system~\eqref{eq:euler-intro} on $[0, \tau] \times \R^3$ with local Maxwellian $M[\bar\rho, \bar u, \bar\theta]$ as in~\eqref{eq:local-maxwellian}. Note that the convention of~\cite{DuanYangYu2022} sets the gas constant $R_{\mathrm{g}} = \frac{2}{3}$ and defines temperature by $\bar\theta_{\mathrm{DYY}} := \frac{3}{2} \bar\theta$, so that $R_{\mathrm{g}} \bar\theta_{\mathrm{DYY}} = \bar\theta$, the local Maxwellian $M[\bar\rho, \bar u, \bar\theta]$ is identical, and the constant equilibrium state $(\bar\rho, \bar u, \bar\theta) = (1, 0, 1)$ corresponds to $(\bar\rho, \bar u, \bar\theta_{\mathrm{DYY}}) = (1, 0, \frac{3}{2})$ in~\cite{DuanYangYu2022}. We verify that the Euler--Landau solutions constructed in~\cite[Theorem~3.4]{DuanYangYu2022} with Sobolev index $N = 8$ satisfy every hypothesis of Proposition~\ref{prop:cutoff-rescaling} (with $(\sigma, \kappa_*) = (0, 1)$).

\begin{proposition}[Regularity and asymptotic decay of the Euler--Landau family]\label{prop:euler-regularity}
Let $\tau > 0$ be fixed, and let $(\bar\rho_0, \bar u_0, \bar\theta_0)$ be smooth initial data (as in Theorem~\ref{thm:euler-newton}) satisfying
\[
\eta_0 := \big\|(\bar\rho_0 - 1,\, \bar u_0,\, \bar\theta_0 - 1)\big\|_{H^{10}(\R^3)} \le \eta_\tau,
\]
with $\eta_\tau > 0$ sufficiently small as in~\cite[Proposition~3.1 and Theorem~3.4]{DuanYangYu2022} for $N = 8$, so that~\eqref{eq:euler-intro} admits a unique smooth solution $(\bar\rho, \bar u, \bar\theta)$ on $[0, \tau] \times \R^3$ with $\sup_{t \in [0, \tau]} \|(\bar\rho - 1, \bar u, \bar\theta - 1)(t)\|_{H^{10}(\R^3)} \le C_\tau \eta_0$ (note that both~\cite[Proposition~3.1]{DuanYangYu2022} and~\cite[Lemma~3.1]{GuoJangJiang2010} omit the standard symmetric-hyperbolic existence proof, citing classical Friedrichs--Kato--Majda theory; concretely, in primitive variables $U := (\bar\rho, \bar u, \bar\theta)$ near the constant equilibrium $U_\infty := (1, 0, 1)$, the state-dependent symmetrizer $A_0(U) := \operatorname{diag}\!\big(\bar\theta/\bar\rho,\, \bar\rho I_3,\, \frac{3\bar\rho}{2\bar\theta}\big)$ of~\cite[Eq.~(3.11)]{GuoJangJiang2010} symmetrizes the quasilinear system~\eqref{eq:euler-intro} and is uniformly positive definite near $U_\infty$, so standard Moser--Kato commutator estimates for the symmetrized $H^{10}$ energy $Y_{10}(t) := \big(\sum_{|\alpha| \le 10} \langle A_0(U)\partial_x^\alpha(U - U_\infty),\, \partial_x^\alpha(U - U_\infty) \rangle_{L^2_x}\big)^{1/2} \asymp \|(\bar\rho - 1, \bar u, \bar\theta - 1)(t)\|_{H^{10}(\R^3)}$ give $\frac{\dd}{\dd t} Y_{10} \le C Y_{10}^2$ and hence a maximal smooth lifespan $\tau_{\max} \gtrsim \eta_0^{-1}$). Then there exists $\Kn_0 > 0$ such that for every $\Kn \in (0, \Kn_0)$, the Euler-scaled Coulomb Landau equation~\eqref{eq:landau-scaled} ($(\sigma, \kappa_*) = (0, 1)$) with initial datum $F^{\Kn}(0, x, v) = M[\bar\rho_0, \bar u_0, \bar\theta_0](x, v)$ admits a unique nonnegative smooth solution $F^{\Kn} \in C^1([0, \tau] \times \R^3 \times \R^3)$ such that:
\begin{enumerate}[label=(\arabic*)]
\item For every $\beta, \delta_0 > 0$ satisfying $2\beta + \delta_0 < \frac{1}{4}$, $F^{\Kn}$ satisfies hypotheses~\emph{(i)}--\emph{(iii)} of Proposition~\ref{prop:cutoff-rescaling} on $[0, \tau]$ (with $M_F$ independent of $\Kn \in (0, \Kn_0)$).
\item For every compact set $K \subset \R^3$ and every integer $k \ge 1$,
\begin{equation}\label{eq:euler-landau-L1}
\lim_{\Kn \downarrow 0} \sup_{t \in [0, \tau]} \big\| (F^{\Kn}(t))^{\otimes k} - M[\bar\rho, \bar u, \bar\theta](t)^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} = 0.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
With $(\sigma, \kappa_*) = (0, 1)$, equation~\eqref{eq:landau-scaled} is identically $(\partial_t + v \cdot \nabla_x) F^{\Kn} = \Kn^{-1} \QL(F^{\Kn}, F^{\Kn})$, which matches~\cite[Eq.~(1.1)--(1.2)]{DuanYangYu2022}. Applying~\cite[Theorem~3.4]{DuanYangYu2022} with $N = 8$ (requiring $H^{N+2}(\R^3) = H^{10}(\R^3)$ Euler data) yields $\Kn_0 > 0$ such that for every $\Kn \in (0, \Kn_0)$, there is a unique nonnegative smooth solution $F^{\Kn} \ge 0$ on $[0, \tau] \times \R^3 \times \R^3$ decomposed as
\begin{equation}\label{eq:dyy-decomp}
F^{\Kn}(t, x, v) = M[\rho, u, \theta](t, x, v) + \bar G(t, x, v) + \sqrt{M(v)}\, f(t, x, v),
\end{equation}
where $(\rho, u, \theta)$ are the macroscopic fluid moments of $F^{\Kn}$, $(\tilde\rho, \tilde u, \tilde\theta) := (\rho - \bar\rho, u - \bar u, \theta - \bar\theta)$, $\bar G$ is the first-order Chapman--Enskog correction defined in~\cite[Eq.~(3.9)]{DuanYangYu2022}, and the energy functional $E_8(t)$ of~\cite[Eq.~(3.18)]{DuanYangYu2022} satisfies
\begin{equation}\label{eq:dyy-energy}
E_8(t) + \frac{1}{2} \int_0^t D_8(s) \dd s \le \frac{1}{2} \Kn^2 \qquad \forall t \in [0, \tau].
\end{equation}
In particular, writing $w(v) := \vbr{v}^{-1}$ and $\|g\|_{2, \ell} := \|w^\ell g\|_{L^2_{x,v}}$, equation~\eqref{eq:dyy-energy} and~\cite[Eq.~(3.18)]{DuanYangYu2022} control
\begin{equation}\label{eq:dyy-bounds-explicit}
\sup_{t \in [0, \tau]} \left( \sum_{|\alpha| \le 7} \|\partial_x^\alpha (\tilde\rho, \tilde u, \tilde\theta)(t)\|_{L^2_x} + \sum_{\substack{|\alpha| + |\beta| \le 8 \\ (|\alpha|, |\beta|) \neq (8, 0)}} \|\partial_x^\alpha \partial_v^\beta f(t)\|_{2, |\beta|} \right) \le C \Kn
\end{equation}
(where the pure eighth spatial derivatives carry an extra factor $\Kn^2$ in $E_8(t)$ and are omitted above; total derivative order $\le 7$ suffices for all embeddings below), together with the uniform pointwise closeness~\cite[Eq.~(4.2)]{DuanYangYu2022}:
\begin{equation}\label{eq:dyy-small-fluid}
\sup_{t \in [0, \tau],\, x \in \R^3} \Big( |\rho(t, x) - 1| + |u(t, x)| + |\theta(t, x) - 1| \Big) \le C_\tau (\Kn + \eta_0) \ll 1,
\end{equation}
and the convergence estimate~\cite[Eq.~(3.22)]{DuanYangYu2022}:
\begin{equation}\label{eq:dyy-conv}
\sup_{t \in [0, \tau]} \left\| \frac{F^{\Kn}(t) - M[\bar\rho, \bar u, \bar\theta](t)}{\sqrt{M}} \right\|_{L^2_{x,v}} \le C_\tau \Kn.
\end{equation}

\medskip
\noindent\emph{Step 1: Weighted $C^3_v$ bound~\eqref{eq:hyp-C3v}.}
Fix $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$, and set $\sigma_0 := \frac{1}{4} - (2\beta + \delta_0) > 0$. We bound each of the three pieces in~\eqref{eq:dyy-decomp}:
\begin{itemize}
\item \emph{Local Maxwellian $M[\rho, u, \theta]$:} By~\eqref{eq:dyy-small-fluid}, choosing $\eta_\tau$ and $\Kn_0$ small enough ensures $\theta(t, x) \le \frac{5}{4}$ and $|u(t, x)| \le \frac{1}{4}$, whence $-\frac{|v - u|^2}{2 \theta} \le -\frac{1}{3}|v|^2 + C$. Since $\frac{1}{3} > \frac{1}{4} > 2\beta + \delta_0$, every $v$-derivative $\partial_v^\nu M[\rho, u, \theta]$ ($|\nu| \le 3$) is bounded by $C e^{-(2\beta+\delta_0)|v|^2}$ uniformly on $[0, \tau] \times \R^3 \times \R^3$.
\item \emph{Chapman--Enskog correction $\bar G$:} Writing $\bar G = \sqrt{M}\, (\bar G / \sqrt{M})$, by Leibniz's rule and $e^{(2\beta+\delta_0)|v|^2} \sqrt{M(v)} \le e^{-\sigma_0 |v|^2}$ we have for every $|\nu| \le 3$,
\[
e^{(2\beta+\delta_0)|v|^2} |\partial_v^\nu \bar G(t, x, v)| \le C(\sigma_0) \sum_{|\nu_1| \le 3} \big|\partial_v^{\nu_1} (\bar G / \sqrt{M})(t, x, v)\big|.
\]
Applying the Sobolev embedding $H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow L^\infty(\R^3_x \times \R^3_v)$ together with~\cite[Lemma~4.3, Eq.~(4.4)]{DuanYangYu2022} (choosing $l = 5$ so that $\vbr{v}^5 w^{|\beta|} \ge 1$ for all $|\beta| \le 5$, with $|\alpha| \le 2 \le 8 = N$) yields
\[
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 3} \|\partial_v^\nu \bar G(t)\|_{\infty, 2\beta+\delta_0} \le C \sup_{t \in [0, \tau]} \sum_{|\alpha| \le 2,\, |\beta| \le 5} \big\|\vbr{v}^5 \partial_x^\alpha \partial_v^\beta(\bar G / \sqrt{M})(t)\big\|_{2, |\beta|} \le C \eta_0 \Kn.
\]
\item \emph{Microscopic remainder $\sqrt{M} f$:} For every $|\nu| \le 3$, Leibniz's rule gives
\begin{align*}
e^{(2\beta+\delta_0)|v|^2} |\partial_v^\nu(\sqrt{M} f)(t, x, v)|
&\le C \sum_{\nu_1 \le \nu} \vbr{v}^{|\nu|} e^{-\sigma_0 |v|^2} |\partial_v^{\nu_1} f(t, x, v)| \\
&\le C(\sigma_0) \sum_{|\nu_1| \le 3} |w^5(v) \partial_v^{\nu_1} f(t, x, v)|,
\end{align*}
since $\vbr{v}^{|\nu|+5} e^{-\sigma_0 |v|^2} \le C(\sigma_0)$. Applying the $3\mathrm{D} \times 3\mathrm{D}$ Sobolev embedding $H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow L^\infty(\R^3_x \times \R^3_v)$ to $w^5 \partial_v^{\nu_1} f$ (using $|\partial_v^\gamma (w^5 \partial_v^{\nu_1} f)| \le C \sum_{\gamma' \le \gamma} w^{|\nu_1 + \gamma'|} |\partial_v^{\nu_1 + \gamma'} f|$ for $|\gamma| \le 2$, since $|\nu_1 + \gamma'| \le 5$), we obtain
\begin{equation}\label{eq:sobolev-3v-dyy}
\sup_{t \in [0, \tau]} \sum_{|\nu| \le 3} \|\partial_v^\nu (\sqrt{M} f)(t)\|_{\infty, 2\beta+\delta_0} \le C \sup_{t \in [0, \tau]} \sum_{\substack{|\alpha| \le 2,\, |\beta| \le 5}} \|\partial_x^\alpha \partial_v^\beta f(t)\|_{2, |\beta|} \le C \Kn,
\end{equation}
because $|\alpha| + |\beta| \le 2 + 5 = 7 \le 8 = N$ in~\eqref{eq:dyy-bounds-explicit}.
\end{itemize}
Finally, at $t = 0$, $\nabla_x F^{\Kn}(0) = \nabla_x M[\bar\rho_0, \bar u_0, \bar\theta_0]$ has finite $\|\cdot\|_{\infty, 2\beta+\delta_0}$ norm since $(\bar\rho_0 - 1, \bar u_0, \bar\theta_0 - 1) \in H^{10}(\R^3) \hookrightarrow W^{1,\infty}(\R^3)$, and $M_R = \int_{B_{2R}} \chi_R(x) \bar\rho_0(x) \dd x > 0$ for all $R \ge 1$ since $\inf \bar\rho_0 > 0$. This verifies~(i) and~(iii).

\medskip
\noindent\emph{Step 2: Uniform-in-$t$ asymptotic equilibrium decay~\eqref{eq:hyp-asymp-mu}.}
Fix $\eps > 0$, choose an intermediate Gaussian exponent $\tilde\gamma := \frac{1}{2}\big(2\beta + \delta_0 + \frac{1}{4}\big) \in (2\beta + \delta_0, \frac{1}{4})$, and set $\sigma_1 := \tilde\gamma - (2\beta + \delta_0) > 0$. Applying Step~1 with $\tilde\gamma$ in place of $2\beta + \delta_0$ gives a uniform bound $\sup_{t \in [0, \tau]} \sum_{|\nu| \le 3} (\|\partial_v^\nu F^{\Kn}(t)\|_{\infty, \tilde\gamma} + \|\partial_v^\nu M\|_{\infty, \tilde\gamma}) \le \widetilde M_F < \infty$. Choosing $V = V(\eps) \ge 1$ large enough that $\widetilde M_F e^{-\sigma_1 V^2} \le \frac{\eps}{3}$ immediately yields
\begin{equation}\label{eq:tail-large-v}
\sup_{t \in [0, \tau],\, x \in \R^3,\, |v| \ge V} \sum_{|\nu| \le 2} e^{(2\beta+\delta_0)|v|^2} \big|\partial_v^\nu\big(F^{\Kn}(t, x, v) - M(v)\big)\big| \le \frac{\eps}{3}.
\end{equation}
It remains to control the bounded velocity ball $|v| \le V$. We first bound $\nabla_x F^{\Kn}$ uniformly on $[0, \tau] \times \R^3_x \times \R^3_v$ using~\eqref{eq:dyy-decomp}:
\begin{itemize}
\item From~\eqref{eq:dyy-bounds-explicit} and~\cite[Proposition~3.1]{DuanYangYu2022}, $\|(\rho - 1, u, \theta - 1)\|_{L^\infty([0, \tau]; H^7(\R^3))} \le C_\tau (\eta_0 + \Kn)$, so Sobolev embedding $H^3(\R^3) \hookrightarrow W^{1, \infty}(\R^3)$ gives $\|\nabla_x M[\rho, u, \theta]\|_{L^\infty_{t,x,v}} \le C$.
\item By~\cite[Lemma~4.3, Eq.~(4.4)]{DuanYangYu2022} with $l = 2$, $|\alpha| \le 3$, $|\beta| \le 2$ and $H^2_x H^2_v \hookrightarrow L^\infty_{x,v}$, $\|\nabla_x \bar G\|_{L^\infty_{t,x,v}} \le C \|\nabla_x(\bar G / \sqrt{M})\|_{L^\infty_t H^2_x H^2_v} \le C \eta_0 \Kn$.
\item For $\sqrt{M} f$, applying $H^2_x H^2_v \hookrightarrow L^\infty_{x,v}$ to $w^2 \nabla_x f$ (requiring $|\alpha| \le 3$ and $|\beta| \le 2$, hence total order $|\alpha| + |\beta| \le 5 \le 7$) and~\eqref{eq:dyy-bounds-explicit} gives $\|\nabla_x(\sqrt{M} f)\|_{L^\infty_{t,x,v}} \le C \Kn$.
\end{itemize}
Combining this uniform bound on $\nabla_x F^{\Kn}$ with~\eqref{eq:QL-weighted-bilinear} and the PDE $\partial_t F^{\Kn} = -v \cdot \nabla_x F^{\Kn} + \Kn^{-1} \QL(F^{\Kn}, F^{\Kn})$, we obtain a constant $L_0 = L_0(\Kn, \tau, V) < \infty$ such that $|\partial_t F^{\Kn}(t, x, v)| \le L_0$ for all $(t, x, v) \in [0, \tau] \times \R^3 \times B_{V+1}$. Consequently, $F^{\Kn}$ is uniformly $L_0$-Lipschitz in $t$ on $[0, \tau] \times \R^3 \times B_{V+1}$. For every $v \in B_V$, unit coordinate vectors $e_i, e_j$, and step $h \in (0, \frac{1}{2}]$ (so $v \pm h e_i, v \pm h e_i \pm h e_j \in B_{V+1}$), Taylor's theorem with the uniform bound $\|D^3_v F^{\Kn}\|_{L^\infty_{t,x,v}} \le \widetilde M_F$ implies that the centered difference quotients
\begin{align*}
D_{h, i}^{(1)} F^{\Kn}(t, x, v) &:= \frac{F^{\Kn}(t, x, v + h e_i) - F^{\Kn}(t, x, v - h e_i)}{2 h}, \\
D_{h, i, j}^{(2)} F^{\Kn}(t, x, v) &:= \frac{1}{4 h^2} \sum_{\sigma_1, \sigma_2 \in \{\pm 1\}} \sigma_1 \sigma_2\, F^{\Kn}(t, x, v + \sigma_1 h e_i + \sigma_2 h e_j)
\end{align*}
approximate $\partial_{v_i} F^{\Kn}$ and $\partial_{v_i}\partial_{v_j} F^{\Kn}$ to accuracy $C \widetilde M_F h$ uniformly on $[0, \tau] \times \R^3 \times B_V$. Hence for all $t_1, t_2 \in [0, \tau]$, $x \in \R^3$, $v \in B_V$, $|\nu| \le 2$, and $h \in (0, \frac{1}{2}]$,
\begin{equation}\label{eq:unif-t-cont-v}
\big|\partial_v^\nu F^{\Kn}(t_1, x, v) - \partial_v^\nu F^{\Kn}(t_2, x, v)\big| \le C \widetilde M_F h + \frac{L_0}{h^{|\nu|}} |t_1 - t_2|.
\end{equation}
Choosing $h \in (0, \frac{1}{2}]$ small and then $\delta_t > 0$ small yields
\[
\sup_{x \in \R^3,\, |v| \le V} \sum_{|\nu| \le 2} e^{(2\beta+\delta_0)|v|^2} \big|\partial_v^\nu\big(F^{\Kn}(t, x, v) - F^{\Kn}(s, x, v)\big)\big| \le \frac{\eps}{3} \qquad \text{whenever } |t - s| \le \delta_t.
\]

Finally, at each fixed $t \in [0, \tau]$, we have $(\rho - 1, u, \theta - 1)(t) \in H^7(\R^3) \hookrightarrow C_0(\R^3)$, $\partial_v^\nu(\bar G / \sqrt{M})(t) \in H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow C_0(\R^3_x; L^\infty(\R^3_v))$ for all $|\nu| \le 2$ (by~\cite[Lemma~4.3]{DuanYangYu2022} with $l = 5$ as in Step~1), and $w^5 \partial_v^\nu f(t) \in H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow C_0(\R^3_x; L^\infty(\R^3_v))$ for all $|\nu| \le 2$ (total derivative order $\le 6 \le 7$), whence $\lim_{|x| \to \infty} \sup_{|v| \le V} \sum_{|\nu| \le 2} e^{(2\beta+\delta_0)|v|^2} |\partial_v^\nu(F^{\Kn}(t, x, v) - M(v))| = 0$. Covering $[0, \tau]$ by finitely many centers $t_1, \dots, t_K$ of radius $\delta_t$ and choosing $R = R(\eps) \ge 1$ large enough that the weighted spatial tail at each $t_k$ on $|x| \ge R$, $|v| \le V$ is $\le \frac{\eps}{3}$, the triangle inequality together with~\eqref{eq:tail-large-v} yields $\sup_{t \in [0, \tau],\, |x| \ge R,\, v \in \R^3} \sum_{|\nu| \le 2} e^{(2\beta+\delta_0)|v|^2} |\partial_v^\nu(F^{\Kn}(t, x, v) - M(v))| \le \frac{2\eps}{3} < \eps$. This proves~\eqref{eq:hyp-asymp-mu}.

\medskip
\noindent\emph{Step 3: Proof of~\eqref{eq:euler-landau-L1}.}
For any compact set $K \subset \R^3$, Cauchy--Schwarz and~\eqref{eq:dyy-conv} yield
\begin{align*}
\sup_{t \in [0, \tau]} \|F^{\Kn}(t) - M[\bar\rho, \bar u, \bar\theta](t)\|_{L^1(K \times \R^3)}
&\le |K|^{1/2} \|\sqrt{M}\|_{L^2_v} \sup_{t \in [0, \tau]} \left\| \frac{F^{\Kn}(t) - M[\bar\rho, \bar u, \bar\theta](t)}{\sqrt{M}} \right\|_{L^2_{x,v}} \\
&\le C_{\tau, K} \Kn.
\end{align*}
Since $\|F^{\Kn}(t)\|_{L^1(K \times \R^3)} + \|M[\bar\rho, \bar u, \bar\theta](t)\|_{L^1(K \times \R^3)} \le C_K$ uniformly in $t \in [0, \tau]$ and $\Kn \in (0, \Kn_0)$, the telescoping tensor-product identity
\begin{equation}\label{eq:tensor-telescope}
\|p^{\otimes k} - q^{\otimes k}\|_{L^1(\Omega^k)} \le k \max\big(\|p\|_{L^1(\Omega)}, \|q\|_{L^1(\Omega)}\big)^{k-1} \|p - q\|_{L^1(\Omega)}
\end{equation}
with $\Omega = K \times \R^3$ gives $\sup_{t \in [0, \tau]} \|(F^{\Kn}(t))^{\otimes k} - M[\bar\rho, \bar u, \bar\theta](t)^{\otimes k}\|_{L^1((K \times \R^3)^k)} \le k C_K^{k-1} C_{\tau, K} \Kn \to 0$ as $\Kn \downarrow 0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:euler-newton}}\label{subsec:proof-euler-newton}

\begin{proof}[Proof of Theorem~\ref{thm:euler-newton}]
Fix $\tau > 0$, initial Euler data $(\bar\rho_0, \bar u_0, \bar\theta_0)$ as in Proposition~\ref{prop:euler-regularity}, and $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$. Let $\Kn_0 > 0$ and $F^{\Kn}$ ($\Kn \in (0, \Kn_0)$) be given by Proposition~\ref{prop:euler-regularity}.

We construct a strictly monotone diagonal sequence $(\Kn_m, R_m, \lambda_m, \delta_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $R_m \uparrow \infty$, $\lambda_m \downarrow 0$ (hence $\alpha_m := d_{\lambda_m}^{-1} \uparrow \infty$), and $\delta_m \downarrow 0$ inductively. For each integer $m \ge 1$ (imposing the strict monotonicity constraints $\Kn_m < \Kn_{m-1}$, $R_m > R_{m-1}$, $\lambda_m < \lambda_{m-1}$, and $\delta_m < \delta_{m-1}$ whenever $m \ge 2$):
\begin{enumerate}
\item Choose $\Kn_m \in (0, \min(\Kn_0, 1/m))$ (with $\Kn_m < \Kn_{m-1}$ for $m \ge 2$).
\item With $\Kn = \Kn_m$ fixed, let $C(\Kn_m, \tau)$, $R_0(\Kn_m, \tau)$, and $\lambda_0(\Kn_m, \tau)$ be given by Proposition~\ref{prop:cutoff-rescaling}(2) with $(\sigma, \kappa_*) = (0, 1)$ (hence $c_* = 2\pi c_\phi$) and $T = \tau$. Using~\eqref{eq:ResR-vanish}, choose $R_m \ge \max(m, R_0(\Kn_m, \tau))$ (with $R_m > R_{m-1}$ for $m \ge 2$) large enough that
\begin{equation}\label{eq:euler-diag-R}
C(\Kn_m, \tau) \sup_{t \in [0, \tau]} \big\|\Res_{R_m}^{(0)}(t)\big\|_{\infty, \gamma(t)} \le \frac{1}{m}.
\end{equation}
\item Since $\eps_R(\lambda) \to 0$ as $\lambda \downarrow 0$, choose $\lambda_m \in (0, \lambda_0(\Kn_m, \tau)]$ (with $\lambda_m < \lambda_{m-1}$ for $m \ge 2$) small enough that $\alpha_m := d_{\lambda_m}^{-1} \ge m$ and
\begin{equation}\label{eq:euler-diag-alpha}
C(\Kn_m, \tau)\, \eps_R(\lambda_m) \le \frac{1}{m}.
\end{equation}
Let $g_m := g_{\alpha_m, R_m} \in C^1([0, \tau] \times \R^3 \times \R^3)$ be the nonnegative Boltzmann solution of~\eqref{eq:galphaR-pde} with total mass $M_{R_m} = \iint \chi_{R_m} M[\bar\rho_0, \bar u_0, \bar\theta_0] \dd x \dd v > 0$. By~\eqref{eq:galphaR-error}, \eqref{eq:euler-diag-R}, and~\eqref{eq:euler-diag-alpha},
\begin{equation}\label{eq:euler-diag-boltz}
\sup_{t \in [0, \tau]} \big\|g_m(t) - \chi_{R_m} F^{\Kn_m}(t)\big\|_{\infty, 2\beta + \delta_0/4} \le \frac{2}{m}.
\end{equation}
\item With $(\Kn_m, R_m, \alpha_m)$ fixed, apply Proposition~\ref{prop:cutoff-rescaling}(3) with $(\sigma, \kappa_*) = (0, 1)$, so that the grand-canonical activity~\eqref{eq:activity-bridge} is precisely $\mu_m = \frac{M_{R_m} \alpha_m}{2\pi c_\phi \Kn_m \delta_m^2}$ as in~\eqref{eq:euler-activity}. By~\eqref{eq:Fk-L1-conv}, choose $\delta_m \in (0, 1/m)$ (with $\delta_m < \delta_{m-1}$ for $m \ge 2$) small enough that the density-normalized marginals $F_k^{(m)}(t) := M_{R_m}^k F_k^{\delta_m, \lambda_m}(t)$ satisfy
\begin{equation}\label{eq:euler-diag-particle}
\sup_{t \in [0, \tau]} \big\| F_k^{(m)}(t) - g_m(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \le \frac{1}{m} \qquad \text{for all } 1 \le k \le m,
\end{equation}
and
\begin{equation}\label{eq:euler-diag-shot}
\frac{2\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} M_{R_m} \le \frac{1}{m}.
\end{equation}
\end{enumerate}

Now fix any radius $R_0 > 0$ and any integer $k \ge 1$, and set $K := \overline{B_{R_0}}$. For all $m \ge \max(k, \lceil R_0 \rceil)$, we have $R_m \ge R_0$, hence $\chi_{R_m}(x) = 1$ for all $x \in K$. On $K \times \R^3$, equation~\eqref{eq:euler-diag-boltz} yields
\[
\sup_{t \in [0, \tau]} \big\| g_m(t) - F^{\Kn_m}(t) \big\|_{L^1(K \times \R^3)} \le |K| \left(\int_{\R^3} e^{-2\beta|v|^2} \dd v\right) \frac{2}{m} = \frac{2 C_{K,\beta}}{m}.
\]
In particular, $\|g_m(t)\|_{L^1(K \times \R^3)} \le \|F^{\Kn_m}(t)\|_{L^1(K \times \R^3)} + 2 C_{K, \beta} \le C'_{K, \beta}$ uniformly in $t \in [0, \tau]$ and $m \ge \lceil R_0 \rceil$. Applying the triangle inequality and~\eqref{eq:tensor-telescope} on $\Omega = K \times \R^3$, we obtain for all $m \ge \max(k, \lceil R_0 \rceil)$:
\begin{align*}
&\sup_{t \in [0, \tau]} \big\| F_k^{(m)}(t) - M[\bar\rho, \bar u, \bar\theta](t)^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} \\
&\quad \le \sup_{t \in [0, \tau]} \big\| F_k^{(m)}(t) - g_m(t)^{\otimes k} \big\|_{L^1((\R^3 \times \R^3)^k)} \\
&\qquad + k (C'_{K,\beta})^{k-1} \sup_{t \in [0, \tau]} \big\| g_m(t) - F^{\Kn_m}(t) \big\|_{L^1(K \times \R^3)} \\
&\qquad + \sup_{t \in [0, \tau]} \big\| (F^{\Kn_m}(t))^{\otimes k} - M[\bar\rho, \bar u, \bar\theta](t)^{\otimes k} \big\|_{L^1((K \times \R^3)^k)} \\
&\quad \le \frac{1}{m} + \frac{2 k (C'_{K,\beta})^{k-1} C_{K,\beta}}{m} + o(1) \xrightarrow{\;m \to \infty\;} 0,
\end{align*}
where the last term vanishes by Proposition~\ref{prop:euler-regularity}(2). This proves~\eqref{eq:thm-euler-conv}.

Finally, for any observable $a \in C^\infty_c(\R^3 \times \R^3; \R)$, pick $R_0 > 0$ such that $\supp(a) \subset B_{R_0} \times \R^3$. Define $S_m(t) := \frac{2\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} \sum_{i=1}^N a(z_i(t))$ and $\bar S(t) := \iint_{\R^3 \times \R^3} a(z) M[\bar\rho, \bar u, \bar\theta](t, z) \dd z$. Expanding $\E[(S_m(t) - \bar S(t))^2]$ via~\eqref{eq:Fk-macro-def} for $k = 1, 2$ gives the exact identity
\begin{align}
\E\big[(S_m(t) - \bar S(t))^2\big]
&= \iint_{(B_{R_0} \times \R^3)^2} a(z_1) a(z_2) \Big( F_2^{(m)}(t, z_1, z_2) - M[\bar\rho, \bar u, \bar\theta](t)^{\otimes 2}(z_1, z_2) \Big) \dd z_1 \dd z_2 \nonumber \\
&\quad - 2 \bar S(t) \int_{B_{R_0} \times \R^3} a(z) \Big( F_1^{(m)}(t, z) - M[\bar\rho, \bar u, \bar\theta](t, z) \Big) \dd z \nonumber \\
&\quad + \frac{2\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} \int_{B_{R_0} \times \R^3} a(z)^2 F_1^{(m)}(t, z) \dd z. \label{eq:euler-L2-var}
\end{align}
Since $\int F_1^{(m)}(t, z) \dd z = M_{R_m} \int \hat F_1^{\eps_m}(s_{\mathrm{kin}}) \le M_{R_m}$ by~\cite[Proposition~2.4]{OpenAI2026}, the third term is bounded by $\|a\|_\infty^2 \frac{2\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} M_{R_m} \le \|a\|_\infty^2 / m$ by~\eqref{eq:euler-diag-shot}, while the first two terms vanish uniformly in $t \in [0, \tau]$ by~\eqref{eq:thm-euler-conv} for $k = 1, 2$. Thus $\sup_{t \in [0, \tau]} \E[(S_m(t) - \bar S(t))^2] \to 0$, and Chebyshev's inequality yields~\eqref{eq:thm-euler-emp}.
\end{proof}

\section{Incompressible Navier--Stokes--Fourier--Boussinesq limit}\label{sec:nsf-limit}

In this section we prove Theorem~\ref{thm:nsf-newton} by bridging the Newtonian particle system~\eqref{eq:newton-intro} to the single-species diffusive Coulomb Landau equation and its incompressible Navier--Stokes--Fourier--Boussinesq limit on any finite smooth lifespan $[0, T]$. We first establish, directly from the explicit coercivity theorem of Mouhot~\cite{Mouhot2006}, the anisotropic $\sigma$-norm equivalence, baseline and weighted velocity-derivative coercivity of the linearized Coulomb Landau operator $L_2$, and Schwartz regularity of the Burnett inverse profiles (Lemma~\ref{lem:L2-coercivity-burnett}). Using these properties together with the trilinear estimates of Strain and Zhu~\cite{StrainZhu2013}, we construct for every smooth solution $(u, \theta) \in C([0, T]; H^{12}(\R^3))$ of~\eqref{eq:nsf-intro} and every sufficiently small Knudsen number $\Kn \in (0, \Kn_1(T)]$ a unique nonnegative classical solution $F^{\Kn} = M + \Kn \sqrt{M}(f_0 + \Kn f_1 + \Kn g^{\Kn})$ on $[0, T] \times \R^3 \times \R^3$ via a self-contained finite-time Hilbert-expansion energy closure and fixed-$\Kn$ Picard--Lions continuation, establishing uniform weighted $C^3_{v, 2\beta+\delta_0}$ regularity, uniform asymptotic decay to $M$, and quantitative $O(\Kn)$ convergence in $L^2_{x,v}$ (Proposition~\ref{prop:nsf-hilbert-closure}). Combining Proposition~\ref{prop:nsf-hilbert-closure} with Proposition~\ref{prop:cutoff-rescaling} ($(\sigma, \kappa_*) = (1, 2)$) completes the proof of Theorem~\ref{thm:nsf-newton}.

\subsection{Linearized Coulomb Landau operator, coercivity, and Burnett profiles}\label{subsec:L2-properties}

Consider the single-species diffusive Coulomb Landau equation (corresponding to~\eqref{eq:landau-scaled} with $(\sigma, \kappa_*) = (1, 2)$):
\begin{equation}\label{eq:nsf-landau}
\partial_t F^{\Kn} + \frac{1}{\Kn} v \cdot \nabla_x F^{\Kn} = \frac{2}{\Kn^2} \QL(F^{\Kn}, F^{\Kn}) \qquad \text{on } [0, T] \times \R^3 \times \R^3.
\end{equation}
Writing the perturbation around the normalized global Maxwellian $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ as
\begin{equation}\label{eq:nsf-pert}
F^{\Kn}(t, x, v) = M(v) + \Kn \sqrt{M(v)}\, f^{\Kn}(t, x, v),
\end{equation}
equation~\eqref{eq:nsf-landau} is equivalent to
\begin{equation}\label{eq:nsf-f-pde}
\partial_t f^{\Kn} + \frac{1}{\Kn} v \cdot \nabla_x f^{\Kn} + \frac{1}{\Kn^2} L_2 f^{\Kn} = \frac{1}{\Kn} \Gamma_2(f^{\Kn}, f^{\Kn}),
\end{equation}
where the doubled linearized and bilinear Coulomb Landau operators are
\begin{equation}\label{eq:L2-Gamma2-def}
\begin{aligned}
L_2 g &:= -2 M^{-1/2} \Big( \QL(M, M^{1/2} g) + \QL(M^{1/2} g, M) \Big), \\
\Gamma_2(g_1, g_2) &:= 2 M^{-1/2} \QL(M^{1/2} g_1, M^{1/2} g_2).
\end{aligned}
\end{equation}
In our convention~\eqref{eq:QL-intro}, the first argument of $\QL$ is differentiated at $v$ while the second is convolved at $v_*$, whereas~\cite[Eq.~(1.2)]{StrainZhu2013} and~\cite[p.~2 and Eq.~(3.12)]{DuanYangYu2022} place the convolved argument first and the differentiated argument second; hence for neutral pairs $[g_1, g_1], [g_2, g_2]$ in~\cite[Eqs.~(1.9)--(1.10)]{StrainZhu2013},
\begin{equation}\label{eq:Gamma2-DYY-transpose}
\Gamma_2(g_1, g_2) = \Gamma_{\mathrm{SZ}}^\pm\big([g_2, g_2],\, [g_1, g_1]\big) = 2\,\Gamma_{\mathrm{DYY}}(g_2, g_1), \qquad L_2 g = L_{\mathrm{SZ}}^\pm([g, g]) = -2\,L_{\mathrm{DYY}} g.
\end{equation}
The operator $L_2$ is nonnegative and symmetric on $L^2(\R^3_v)$ with five-dimensional null space
\[
\ker L_2 = \operatorname{span}\!\left\{ \sqrt{M},\; v_1 \sqrt{M},\; v_2 \sqrt{M},\; v_3 \sqrt{M},\; \frac{|v|^2 - 3}{2} \sqrt{M} \right\}.
\]
Let $P : L^2(\R^3_v) \to \ker L_2$ denote the orthogonal projection onto $\ker L_2$, so that
\begin{equation}\label{eq:macro-proj}
P g(v) = \left( \rho_g + u_g \cdot v + \theta_g \frac{|v|^2 - 3}{2} \right) \sqrt{M(v)},
\end{equation}
with macroscopic moments
\begin{equation}\label{eq:macro-moments}
\rho_g := \langle g, \sqrt{M} \rangle_{L^2_v}, \qquad u_g := \langle g, v \sqrt{M} \rangle_{L^2_v}, \qquad \theta_g := \left\langle g, \left(\frac{|v|^2}{3} - 1\right) \sqrt{M} \right\rangle_{L^2_v}.
\end{equation}
Because $\QL(F, F)$ annihilates the collision invariants $1, v, |v|^2$, we have $P \Gamma_2(g, g) = 0$ for every $g$, and hence by polarization $P\big(\Gamma_2(g_1, g_2) + \Gamma_2(g_2, g_1)\big) = 0$ (whereas $P\Gamma_2(g_1, g_2)$ need not vanish for an unsymmetrized pair).

Denote the Coulomb matrix kernel by $a_{ij}(z) := (\Pperp_z)_{ij} / |z|$, the Maxwellian diffusion matrix by $\sigma^{ij}(v) := (a_{ij} * M)(v) = \int_{\R^3} \frac{(\Pperp_{v - v_*})_{ij}}{|v - v_*|} M(v_*) \dd v_*$, and the decreasing polynomial weight by $w(v) := \vbr{v}^{-1} = (1 + |v|^2)^{-1/2}$. For any $\ell \in \R$, define the weighted $L^2$ and anisotropic Landau dissipation norms
\begin{align}
|g|_{2, \ell}^2 &:= \int_{\R^3} w^{2\ell} |g|^2 \dd v, & \|g\|_{2, \ell}^2 &:= \int_{\R^3} |g|_{2, \ell}^2 \dd x, \label{eq:L2-w-norm} \\
|g|_{\sigma, \ell}^2 &:= \sum_{i, j = 1}^3 \int_{\R^3} w^{2\ell} \left( \sigma^{ij} \partial_{v_i} g \, \partial_{v_j} g + \sigma^{ij} \frac{v_i v_j}{4} |g|^2 \right) \dd v, & \|g\|_{\sigma, \ell}^2 &:= \int_{\R^3} |g|_{\sigma, \ell}^2 \dd x, \label{eq:sigma-w-norm}
\end{align}
writing $|g|_2 = |g|_{2, 0}$, $\|g\| = \|g\|_{2, 0}$, $|g|_\sigma = |g|_{\sigma, 0}$, and $\|g\|_\sigma = \|g\|_{\sigma, 0}$. For every $\ell \in \R$, define the weighted anisotropic Hilbert space $\mathcal{H}_{\sigma, \ell} := \{g \in L^2_{\mathrm{loc}}(\R^3_v) : |g|_{\sigma, \ell} < \infty\}$, writing $\mathcal{H}_\sigma := \mathcal{H}_{\sigma, 0}$. Because the five basis functions of $\ker L_2$ have Gaussian velocity decay, the projection formula~\eqref{eq:macro-proj}--\eqref{eq:macro-moments} extends continuously from $L^2(\R^3_v)$ to $\mathcal{H}_\sigma$ (since $|\langle g, \psi \sqrt{M} \rangle_{L^2_v}| \le |\vbr{v}^{-1/2} g|_2 |\vbr{v}^{1/2} \psi \sqrt{M}|_2$ for any polynomial $\psi$), and we set $\mathcal{H}_\sigma^\perp := \{g \in \mathcal{H}_\sigma : P g = 0\}$. Also denote the Burnett tensor and vector by $A(v) := v \otimes v - \frac{|v|^2}{3} I_3$ and $B(v) := v \big(\frac{|v|^2}{2} - \frac{5}{2}\big)$, noting that $A_{ij}\sqrt{M}, B_i\sqrt{M} \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$.

\begin{lemma}[Structure, coercivity, and Schwartz invertibility of $L_2$]\label{lem:L2-coercivity-burnett}
The linearized Coulomb Landau operator $L_2$ satisfies the following properties:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Explicit decomposition and smooth coefficient decay:} For smooth decaying $g$, $L_2 g = \mathcal{A} g + \mathcal{K} g$ with
\begin{align}
\mathcal{A} g(v) &:= -2 \sum_{i, j = 1}^3 \partial_{v_i}\big(\sigma^{ij}(v) \partial_{v_j} g(v)\big) + q(v) g(v) - 8\pi M(v) g(v), \label{eq:L2-A-decomp} \\
\mathcal{K} g(v) &:= -2 M(v)^{1/2} \sum_{i, j = 1}^3 (v_i v_j - \delta_{ij}) \int_{\R^3} a_{ij}(v - v_*) M(v_*)^{1/2} g(v_*) \dd v_* - 16\pi M(v) g(v), \label{eq:L2-K-decomp}
\end{align}
where $q(v) := \frac{1}{2} \sum_{i, j = 1}^3 \sigma^{ij}(v) v_i v_j$. Both $\sigma^{ij}$ and $q$ are smooth on $\R^3$ and obey, for every multi-index $\beta_1$,
\begin{equation}\label{eq:sigma-q-deriv}
\big|\partial_v^{\beta_1} \sigma^{ij}(v)\big| + \big|\partial_v^{\beta_1} q(v)\big| \le C_{\beta_1} \vbr{v}^{-1 - |\beta_1|} \qquad \forall v \in \R^3.
\end{equation}
\item \emph{Anisotropic bounds and $\sigma$-norm equivalence:} There exist constants $0 < c_A \le C_A < \infty$ such that for every $v \in \R^3$ and $\xi = \xi_\parallel \hat v + \xi_\perp \in \R^3$ (with $\hat v = v/|v|$ for $v \neq 0$ and $\xi_\perp \perp v$),
\begin{equation}\label{eq:sigma-aniso}
c_A \big(\vbr{v}^{-3} |\xi_\parallel|^2 + \vbr{v}^{-1} |\xi_\perp|^2\big) \le \sum_{i, j = 1}^3 \sigma^{ij}(v) \xi_i \xi_j \le C_A \big(\vbr{v}^{-3} |\xi_\parallel|^2 + \vbr{v}^{-1} |\xi_\perp|^2\big).
\end{equation}
Consequently, for every $\ell \in \R$,
\begin{equation}\label{eq:sigma-equiv}
|g|_{\sigma, \ell} \asymp_\ell |\vbr{v}^{-1/2} g|_{2, \ell} + \left|\vbr{v}^{-3/2} \nabla_v g \cdot \frac{v}{|v|}\right|_{2, \ell} + \left|\vbr{v}^{-1/2} \nabla_v g \times \frac{v}{|v|}\right|_{2, \ell}.
\end{equation}
\item \emph{Density and baseline anisotropic coercivity:} For every $\ell \in \R$, $C^\infty_c(\R^3_v)$ is dense in $\mathcal{H}_{\sigma, \ell}$. Moreover, the symmetric bilinear form $b(g_1, g_2) := \langle L_2 g_1, g_2 \rangle_{L^2_v}$ defined on $C^\infty_c(\R^3_v)$ extends uniquely by continuity to a bounded symmetric bilinear form on $\mathcal{H}_\sigma \times \mathcal{H}_\sigma$ (still denoted $\langle L_2 g_1, g_2 \rangle$ when read as the $\mathcal{H}_\sigma^*$--$\mathcal{H}_\sigma$ form pairing) satisfying $b(g_1, P g_2) = 0$, and there exists a constant $c_{\mathrm{L}} > 0$ such that
\begin{equation}\label{eq:L2-base-coercive}
b(g, g) \ge 2 c_{\mathrm{L}} |\{I - P\} g|_\sigma^2 \qquad \forall g \in \mathcal{H}_\sigma.
\end{equation}
\item \emph{Weighted velocity-derivative coercivity:} For every multi-index $\beta$ with $m := |\beta| \ge 1$, there exists a constant $C_m < \infty$ such that
\begin{equation}\label{eq:L2-deriv-coercive}
\langle \partial_v^\beta L_2 g,\, w^{2m} \partial_v^\beta g \rangle_{L^2_v} \ge |\partial_v^\beta g|_{\sigma, m}^2 - C_m \sum_{|\beta'| < m} |\partial_v^{\beta'} g|_{\sigma, |\beta'|}^2.
\end{equation}
\item \emph{Schwartz invertibility on $(\ker L_2)^\perp$:} For every $\Phi \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$, there exists a unique solution $u \in \mathcal{H}_\sigma^\perp$ of $L_2 u = \Phi$, and $u \in \mathcal{S}(\R^3_v)$. In particular, there exist unique Schwartz profiles $\hat A_{ij} \sqrt{M}, \hat B_i \sqrt{M} \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$ solving $L_2(\hat A_{ij}\sqrt{M}) = A_{ij}\sqrt{M}$ and $L_2(\hat B_i\sqrt{M}) = B_i\sqrt{M}$, and the Coulomb Landau transport coefficients
\begin{equation}\label{eq:muL-kappaL}
\mu_{\mathrm{L}} := \frac{1}{10} \int_{\R^3} A(v) : \hat A(v) M(v) \dd v > 0, \qquad \kappa_{\mathrm{L}} := \frac{2}{15} \int_{\R^3} B(v) \cdot \hat B(v) M(v) \dd v > 0
\end{equation}
are strictly positive and satisfy $\int A_{ij} \hat A_{kl} M \dd v = \mu_{\mathrm{L}}(\delta_{ik}\delta_{jl} + \delta_{il}\delta_{jk} - \frac{2}{3}\delta_{ij}\delta_{kl})$ and $\int B_i \hat B_j M \dd v = \frac{5}{2} \kappa_{\mathrm{L}} \delta_{ij}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of (1).}
Write $\QL(F, G) = \sum_{i=1}^3 \partial_{v_i}\big(\sum_{j=1}^3 (a_{ij} * G)\partial_{v_j} F - B_i[G] F\big)$, where $B_i[G] := \sum_{j=1}^3 a_{ij} * (\partial_{v_j} G) = -2 \int \frac{v_i - v_{*i}}{|v - v_*|^3} G(v_*) \dd v_*$ (by integration by parts in $v_*$ using $\sum_j \partial_{z_j} a_{ij}(z) = -2 z_i / |z|^3$). In particular, $\nabla_v \cdot B[G] = -8\pi G$ in $\mathcal{D}'(\R^3)$ (and pointwise for smooth $G$), and for $G = M$, using $\partial_{v_{*j}} M(v_*) = -v_{*j} M(v_*)$ and $a_{ij}(v - v_*)(v_j - v_{*j}) = 0$ gives $B_i[M](v) = -\sum_{j=1}^3 \sigma^{ij}(v) v_j$, whence $\sum_{i, j=1}^3 \partial_{v_i}(\sigma^{ij} v_j) = -\nabla_v \cdot B[M] = 8\pi M(v)$. Setting $F = M^{1/2} g$ gives $\sigma \nabla_v F - B[M] F = M^{1/2}(\sigma \nabla_v g + \frac{1}{2} \sigma v\, g)$; applying $-2 M^{-1/2} \nabla_v \cdot$ cancels the first-order cross terms $\pm \sum_{i,j} \sigma^{ij} v_i \partial_{v_j} g$ by symmetry $\sigma^{ij} = \sigma^{ji}$, yielding~\eqref{eq:L2-A-decomp}. For $-2 M^{-1/2} \QL(M, M^{1/2} g)$, expanding the divergence in $\QL(F, G)$ uses $\sum_{i=1}^3 (\partial_{v_i} a_{ij}) * G = \sum_{i=1}^3 a_{ji} * (\partial_{v_i} G) = B_j[G]$ (by symmetry $a_{ij} = a_{ji}$) to cancel the $\nabla_v F$ cross terms identically, leaving the exact nondivergence identity $\QL(F, G) = \sum_{i, j = 1}^3 (a_{ij} * G) \partial_{v_i}\partial_{v_j} F + 8\pi F G$. Substituting $F = M$ (with $\partial_{v_i}\partial_{v_j} M = (v_i v_j - \delta_{ij}) M$) and $G = M^{1/2} g$ yields~\eqref{eq:L2-K-decomp}.

Next, using $a_{ij}(v - v_*)(v_i - v_{*i}) \equiv 0$ twice gives the exact convolution identity
\[
q(v) = \frac{1}{2} \int_{\R^3} \frac{|v \times v_*|^2}{|v - v_*|^3} M(v_*) \dd v_* = \frac{1}{2} \int_{\R^3} \frac{|(v - v_*) \times v_*|^2}{|v - v_*|^3} M(v_*) \dd v_* = \frac{1}{2} \sum_{i, j = 1}^3 \big(a_{ij} * (v_i v_j M)\big)(v).
\]
Fix a smooth cutoff $\eta_0 \in C^\infty_c(B_2)$ with $\eta_0 \equiv 1$ on $B_1$ and split $a_{ij} = \eta_0 a_{ij} + (1 - \eta_0) a_{ij}$. For $\Phi \in \{M, v_i v_j M\} \subset \mathcal{S}(\R^3)$, moving $\partial_v^{\beta_1}$ onto $\Phi$ in $(\eta_0 a_{ij}) * \Phi$ gives $|\partial_v^{\beta_1}((\eta_0 a_{ij}) * \Phi)(v)| \le \int_{|z| \le 2} |z|^{-1} |\partial^{\beta_1} \Phi(v - z)| \dd z \le C_{\beta_1} e^{-|v|^2/8}$. On the smooth exterior kernel $(1 - \eta_0) a_{ij}$, homogeneity of degree $-1$ for $|z| \ge 2$ gives $|\partial_z^{\beta_1}((1 - \eta_0) a_{ij})(z)| \le C_{\beta_1} \vbr{z}^{-1 - |\beta_1|}$; splitting the convolution at $|v - v_*| \le |v|/2$ (where $|v_*| \ge |v|/2$ yields Gaussian decay) versus $|v - v_*| > |v|/2$ (where $\vbr{v - v_*}^{-1 - |\beta_1|} \lesssim \vbr{v}^{-1 - |\beta_1|}$) proves~\eqref{eq:sigma-q-deriv}.

\medskip
\noindent\emph{Proof of (2).}
Because $M$ is radial, $\sigma(v)$ commutes with all orthogonal rotations fixing $v$, so $\sigma(v) = \lambda_\parallel(|v|) \hat v \otimes \hat v + \lambda_\perp(|v|) \Pperp_v$ for $v \neq 0$, with zero radial-tangential cross term. For the lower bound in~\eqref{eq:sigma-aniso}, restricting the positive integrand $|\xi \times (v - v_*)|^2 / |v - v_*|^3$ of $\xi \cdot \sigma(v) \xi$ to $|v_*| \le 1$ (where $|v - v_*| \le 1 + |v|$ and the linear cross term in $v_*$ integrates to $0$ by radial symmetry of $M$) directly yields
\begin{equation}\label{eq:sigma-lower-direct}
\xi \cdot \sigma(v) \xi \ge \frac{1}{(1 + |v|)^3} \int_{|v_*| \le 1} \big(|\xi \times v|^2 + |\xi \times v_*|^2\big) M(v_*) \dd v_* \ge c_A \big(\vbr{v}^{-3} |\xi_\parallel|^2 + \vbr{v}^{-1} |\xi_\perp|^2\big).
\end{equation}
For the upper bound, $|\sigma^{ij}(v)| \le C$ on $|v| \le 1$, while for $|v| > 1$ splitting at $|v - v_*| \le |v|/2$ (where $M(v_*) \le e^{-|v|^2/8}$) versus $|v - v_*| > |v|/2$ gives $\lambda_\perp(|v|) \le C \vbr{v}^{-1}$ directly and $\lambda_\parallel(|v|) = \hat v \cdot \sigma(v) \hat v \le C e^{-|v|^2/16} + \int_{|v - v_*| > |v|/2} \frac{|v_*|^2}{|v - v_*|^3} M(v_*) \dd v_* \le C \vbr{v}^{-3}$ using $|\hat v \times (v - v_*)| = |\hat v \times v_*| \le |v_*|$. This proves~\eqref{eq:sigma-aniso}.

From~\eqref{eq:sigma-aniso} we immediately obtain $\sum_{i, j} \sigma^{ij} \partial_{v_i} g \partial_{v_j} g \asymp \vbr{v}^{-3} |\nabla_v g \cdot \hat v|^2 + \vbr{v}^{-1} |\nabla_v g \times \hat v|^2$ and $\frac{1}{4}\sum_{i, j} \sigma^{ij} v_i v_j = \frac{1}{4}|v|^2 \lambda_\parallel(|v|) \asymp |v|^2 \vbr{v}^{-3}$. In particular, $\sum_{i, j} \sigma^{ij} v_i v_j \le C_A \vbr{v}^{-1}$ everywhere and $\sum_{i, j} \sigma^{ij} v_i v_j \ge \frac{c_A}{2} \vbr{v}^{-1}$ on $|v| \ge 1$. To bound $\int_{|v| \le 1} w^{2\ell} |g|^2 \dd v$ from above by $C_\ell |g|_{\sigma, \ell}^2$, pick a smooth cutoff $\eta_1 \in C^\infty_c(B_2)$ with $\eta_1 \equiv 1$ on $B_1$; Poincar\'e's inequality on $B_2$ for $\eta_1 g \in H^1_0(B_2)$ yields
\[
\int_{B_1} |g|^2 \dd v \le \int_{B_2} |\eta_1 g|^2 \dd v \le C \int_{B_2} |\nabla_v(\eta_1 g)|^2 \dd v \le C' \left( \int_{B_2} |\nabla_v g|^2 \dd v + \int_{1 \le |v| \le 2} |g|^2 \dd v \right).
\]
Because $w^{2\ell} = \vbr{v}^{-2\ell} \asymp_\ell 1$ on $B_2$, both right-hand terms are bounded by $C_\ell |g|_{\sigma, \ell}^2$, proving~\eqref{eq:sigma-equiv}.

\medskip
\noindent\emph{Proof of (3).}
We first verify density of $C^\infty_c(\R^3_v)$ in $\mathcal{H}_{\sigma, \ell}$ for every $\ell \in \R$. Fix $g \in \mathcal{H}_{\sigma, \ell}$, take a smooth radial cutoff $\chi \in C^\infty_c(B_2)$ with $0 \le \chi \le 1$ and $\chi \equiv 1$ on $B_1$, and set $\chi_R(v) := \chi(v/R)$ ($R \ge 1$). Writing $g - \chi_R g = (1 - \chi_R) g$ and $\nabla_v((1 - \chi_R) g) = (1 - \chi_R)\nabla_v g - (\nabla_v \chi_R) g$, by~\eqref{eq:sigma-equiv} the $(1 - \chi_R) g$ and $(1 - \chi_R)\nabla_v g$ contributions vanish as $R \to \infty$ by dominated convergence, while $|\nabla_v \chi_R| \le C_\chi R^{-1} \mathbf{1}_{R \le |v| \le 2R}$ bounds the cutoff-gradient contribution by $C_\ell R^{-2} \int_{|v| \ge R} w^{2\ell} \vbr{v}^{-1} |g|^2 \dd v \to 0$ as $R \to \infty$. At fixed $R \ge 1$, $\chi_R g \in H^1(\R^3_v)$ is supported in $\overline{B_{2R}}$, where $|\cdot|_{\sigma, \ell} \asymp_{R, \ell} \|\cdot\|_{H^1}$, so standard mollification $\rho_\eps * (\chi_R g) \in C^\infty_c(B_{2R + 1})$ converges to $\chi_R g$ in $\mathcal{H}_{\sigma, \ell}$ as $\eps \downarrow 0$. This proves density of $C^\infty_c(\R^3_v)$ in $\mathcal{H}_{\sigma, \ell}$.

Next, take any $g_0 \in C^\infty_c(\R^3_v)$ and set $g := \{I - P\} g_0 \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$. Because $L_2 P = P L_2 = 0$, we have $\langle L_2 g_0, g_0 \rangle_{L^2_v} = \langle L_2 g, g \rangle_{L^2_v}$. Setting $h := M^{-1/2} g \in C^\infty_c(\R^3_v) + \operatorname{span}\{1, v_1, v_2, v_3, |v|^2\}$ and integrating by parts in~\eqref{eq:L2-Gamma2-def} (symmetrizing $v \leftrightarrow v_*$) gives the Dirichlet form
\[
\langle L_2 g,\, g \rangle_{L^2_v} = \iint_{\R^3 \times \R^3} \frac{|\Pperp_{v - v_*}(\nabla h(v) - \nabla h(v_*))|^2}{|v - v_*|} M(v) M(v_*) \dd v_* \dd v.
\]
Under the rescaling $v = \sqrt{2}\, y$, $v_* = \sqrt{2}\, y_*$, and $\tilde h(y) := h(\sqrt{2}\, y)$ (which maps $M(v) = (2\pi)^{-3/2} e^{-|v|^2/2}$ to Mouhot's normalized Maxwellian $M_{\mathrm{M}}(y) = e^{-|y|^2}$, with $\tilde h \in C^\infty_c(\R^3_y) + \operatorname{span}\{1, y_1, y_2, y_3, |y|^2\} \subset L^2(\R^3_y, M_{\mathrm{M}}(y)\dd y)$, $\tilde h \perp_{L^2(M_{\mathrm{M}})} \{1, y, |y|^2\}$, and $D^L_{\mathrm{M}}(\tilde h) < \infty$), direct substitution gives $\langle L_2 g, g \rangle_{L^2_v} = 2^{-1/2} \pi^{-3} D^L_{\mathrm{M}}(\tilde h)$, where $D^L_{\mathrm{M}}$ is the Coulomb ($\gamma = -3$, $N = 3$) Dirichlet form of~\cite[Section~1.2]{Mouhot2006}. By~\cite[Theorem~1.3, Eq.~(1.8) with $\gamma = -3$]{Mouhot2006} (proved directly in~\cite[Section~3.2]{Mouhot2006}), there exists an explicit constant $C^L_{-3} > 0$ such that
\begin{align*}
D^L_{\mathrm{M}}(\tilde h) &\ge C^L_{-3} \int_{\R^3} (1 + |y|^2)^{-1/2} |\tilde h(y)|^2 e^{-|y|^2} \dd y \\
&= C^L_{-3} \pi^{3/2} \int_{\R^3} \left(1 + \frac{|v|^2}{2}\right)^{-1/2} |g(v)|^2 \dd v \ge C^L_{-3} \pi^{3/2} |\vbr{v}^{-1/2} g|_2^2,
\end{align*}
whence $\langle L_2 g, g \rangle_{L^2_v} \ge 2 c_{\mathrm{M}} |\vbr{v}^{-1/2} g|_2^2$ with $c_{\mathrm{M}} := 2^{-3/2} \pi^{-3/2} C^L_{-3} > 0$. On the other hand, integrating by parts in~\eqref{eq:L2-A-decomp}--\eqref{eq:L2-K-decomp} yields the exact identity for all $g_1 \in \mathcal{S}(\R^3_v)$:
\begin{equation}\label{eq:L2-quadratic-id}
\begin{aligned}
\langle L_2 g_1,\, g_1 \rangle_{L^2_v} &= 2 |g_1|_\sigma^2 - 24\pi \int_{\R^3} M |g_1|^2 \dd v \\
&\quad - 2 \sum_{i, j = 1}^3 \iint_{\R^3 \times \R^3} M(v)^{1/2} (v_i v_j - \delta_{ij}) a_{ij}(v - v_*) M(v_*)^{1/2} g_1(v_*) g_1(v) \dd v_* \dd v.
\end{aligned}
\end{equation}
Because $K_0(v, v_*) := \vbr{v}^{1/2} \vbr{v_*}^{1/2} (|v|^2 + 1) M(v)^{1/2} M(v_*)^{1/2} |v - v_*|^{-1}$ satisfies $\sup_v \int K_0(v, v_*) \dd v_* + \sup_{v_*} \int K_0(v, v_*) \dd v < \infty$, Schur's test bounds the last two terms of~\eqref{eq:L2-quadratic-id} (and of its polarized form) by $C_{\mathcal{K}} |\vbr{v}^{-1/2} g_1|_2^2$ (respectively $C_{\mathcal{K}} |\vbr{v}^{-1/2} g_1|_2 |\vbr{v}^{-1/2} g_2|_2$). Applying this to $g_1 = g = \{I - P\} g_0$ gives
\[
2 |g|_\sigma^2 \le \langle L_2 g, g \rangle_{L^2_v} + C_{\mathcal{K}} |\vbr{v}^{-1/2} g|_2^2 \le \left(1 + \frac{C_{\mathcal{K}}}{2 c_{\mathrm{M}}}\right) \langle L_2 g, g \rangle_{L^2_v},
\]
so $b(g_0, g_0) = \langle L_2 g, g \rangle_{L^2_v} \ge 2 c_{\mathrm{L}} |\{I - P\} g_0|_\sigma^2$ for all $g_0 \in C^\infty_c(\R^3_v)$, with $c_{\mathrm{L}} := \big(1 + C_{\mathcal{K}} / (2 c_{\mathrm{M}})\big)^{-1} > 0$. By the polarized Schur bound and~\eqref{eq:sigma-equiv}, $|b(g_1, g_2)| \le C |g_1|_\sigma |g_2|_\sigma$ on $C^\infty_c(\R^3_v) \times C^\infty_c(\R^3_v)$, so $b$ extends uniquely by continuity to $\mathcal{H}_\sigma \times \mathcal{H}_\sigma$. Since $P : \mathcal{H}_\sigma \to \ker L_2 \subset \mathcal{H}_\sigma$ is continuous and $b(g_1, P g_2) = 0$ on $C^\infty_c(\R^3_v)$, density of $C^\infty_c(\R^3_v)$ in $\mathcal{H}_\sigma$ yields $b(g_1, P g_2) = 0$ and~\eqref{eq:L2-base-coercive} for all $g \in \mathcal{H}_\sigma$.

\medskip
\noindent\emph{Proof of (4).}
(Hereafter, repeated coordinate indices $i, j \in \{1, 2, 3\}$ are summed implicitly whenever no explicit summation sign is written.) Fix $|\beta| = m \ge 1$ and pick any coordinate $r \in \{1, 2, 3\}$ with $\beta_r \ge 1$, setting $\beta^{\flat} := \beta - e_r$ ($|\beta^{\flat}| = m - 1$). Note that on any bounded ball $B_R$ ($R \ge 1$), $\int_{B_R} |\partial_v^\beta g|^2 \dd v \le \int_{B_R} |\nabla_v \partial_v^{\beta^{\flat}} g|^2 \dd v \le C_{m, R} |\partial_v^{\beta^{\flat}} g|_{\sigma, m - 1}^2$ by~\eqref{eq:sigma-equiv}. Apply $\partial_v^\beta$ to~\eqref{eq:L2-A-decomp}--\eqref{eq:L2-K-decomp}, pair with $w^{2m} \partial_v^\beta g$, and integrate $\partial_{v_i}$ by parts in the diffusion term. The leading diffusion and confinement contributions combine to $+2 |\partial_v^\beta g|_{\sigma, m}^2$. We bound each remaining term:
\begin{itemize}
\item \emph{Weight gradient $2 \int (\partial_{v_i} w^{2m}) \sigma^{ij} (\partial_{v_j} \partial_v^\beta g)(\partial_v^\beta g) \dd v$:} Since $\partial_{v_i} w^{2m} = -2m \vbr{v}^{-2} v_i w^{2m}$, Cauchy--Schwarz in the symmetric positive-definite matrix $\sigma(v)$ and Young's inequality give
\[
\big|2 (\partial_{v_i} w^{2m}) \sigma^{ij} (\partial_{v_j} \partial_v^\beta g)(\partial_v^\beta g)\big| \le \frac{1}{4} w^{2m} \sigma^{ij} \partial_{v_i}\partial_v^\beta g\,\partial_{v_j}\partial_v^\beta g + 16 m^2 \vbr{v}^{-4} w^{2m} (\sigma^{ij} v_i v_j) |\partial_v^\beta g|^2.
\]
Splitting at $|v| \ge R_m := (256 m^2)^{1/4} + 1$ (where $16 m^2 \vbr{v}^{-4} \le \frac{1}{16}$, absorbing into $\frac{1}{4}|\partial_v^\beta g|_{\sigma, m}^2$) versus $|v| \le R_m$ (bounded by $C_m \int_{B_{R_m}} |\partial_v^\beta g|^2 \le C'_m |\partial_v^{\beta^\flat} g|_{\sigma, m - 1}^2$) controls this term by $\frac{1}{4} |\partial_v^\beta g|_{\sigma, m}^2 + C'_m |\partial_v^{\beta^\flat} g|_{\sigma, m - 1}^2$.
\item \emph{Diffusion and confinement commutators ($0 < \beta_1 \le \beta$, $k := |\beta_1| \ge 1$):} By~\eqref{eq:sigma-q-deriv}, $|\partial_v^{\beta_1} \sigma^{ij}| + |\partial_v^{\beta_1} q| \le C_m \vbr{v}^{-1 - k}$ and $|\partial_{v_i} w^{2m}| \le 2m \vbr{v}^{-1} w^{2m}$. Since $k \ge 1$, the weight identities
\begin{align*}
w^{2m} \vbr{v}^{-1 - k} &= \big(w^{m - k} \vbr{v}^{-3/2}\big)\big(w^m \vbr{v}^{-3/2}\big) \vbr{v}^{2 - 2k} \le \big(w^{m - k} \vbr{v}^{-3/2}\big)\big(w^m \vbr{v}^{-3/2}\big), \\
w^{2m} \vbr{v}^{-2 - k} &= \big(w^{m - k} \vbr{v}^{-3/2}\big)\big(w^m \vbr{v}^{-1/2}\big) \vbr{v}^{-2k} \le \big(w^{m - k} \vbr{v}^{-3/2}\big)\big(w^m \vbr{v}^{-1/2}\big), \\
w^{2m} \vbr{v}^{-1 - k} &= \big(w^{m - k} \vbr{v}^{-1/2}\big)\big(w^m \vbr{v}^{-1/2}\big) \vbr{v}^{-2k} \le \big(w^{m - k} \vbr{v}^{-1/2}\big)\big(w^m \vbr{v}^{-1/2}\big)
\end{align*}
together with~\eqref{eq:sigma-equiv} and Young's inequality bound the sum of all diffusion and confinement commutators by $\frac{1}{4} |\partial_v^\beta g|_{\sigma, m}^2 + C_m \sum_{|\beta'| < m} |\partial_v^{\beta'} g|_{\sigma, |\beta'|}^2$.
\item \emph{Local Gaussian term $-24\pi \langle \partial_v^\beta(M g), w^{2m} \partial_v^\beta g \rangle$:} Lower-order terms ($0 < \beta_1 \le \beta$) absorb immediately via Gaussian decay of $\partial_v^{\beta_1} M$ into $\frac{1}{8} |\partial_v^\beta g|_{\sigma, m}^2 + C_m \sum_{|\beta'| < m} |\partial_v^{\beta'} g|_{\sigma, |\beta'|}^2$. For $\beta_1 = 0$, splitting at $|v| \ge R_m'$ (where $24\pi M(v) \le \varepsilon_0 \vbr{v}^{-1}$) versus $|v| \le R_m'$ (bounded by $C_m |\partial_v^{\beta^\flat} g|_{\sigma, m - 1}^2$) gives at most $\frac{1}{8} |\partial_v^\beta g|_{\sigma, m}^2 + C_m |\partial_v^{\beta^\flat} g|_{\sigma, m - 1}^2$.
\item \emph{Nonlocal integral operator $\mathcal{K}_{\mathrm{int}} g := -2 M^{1/2} \sum_{i,j} (v_i v_j - \delta_{ij}) (a_{ij} * (M^{1/2} g))$:} Moving convolution derivatives onto $M^{1/2} g$ and expanding by Leibniz produces a finite sum of kernels with Gaussian factors $e^{-|v|^2/8}$ and $e^{-|v_*|^2/8}$ multiplying $|v - v_*|^{-1} \partial_{v_*}^{\beta_3} g(v_*)$ ($\beta_3 \le \beta$). All terms with $|\beta_3| < m$ are bounded by Schur's test and Young's inequality by $\frac{1}{8} |\partial_v^\beta g|_{\sigma, m}^2 + C_m \sum_{|\beta'| < m} |\partial_v^{\beta'} g|_{\sigma, |\beta'|}^2$. For the unique top-order term $\beta_3 = \beta$, splitting the $v_*$-integral at $|v_*| \ge R_m''$ (where $M(v_*)^{1/2} \le e^{-(R_m'')^2/8} e^{-|v_*|^2/8}$, giving $C_m e^{-(R_m'')^2/8} |\partial_v^\beta g|_{\sigma, m}^2 \le \frac{1}{16}|\partial_v^\beta g|_{\sigma, m}^2$ by Schur's test) versus $|v_*| \le R_m''$ (bounded by $\frac{1}{16}|\partial_v^\beta g|_{\sigma, m}^2 + C_m \int_{B_{R_m''}} |\partial_v^\beta g|^2 \le \frac{1}{16}|\partial_v^\beta g|_{\sigma, m}^2 + C'_m |\partial_v^{\beta^\flat} g|_{\sigma, m - 1}^2$) gives at most $\frac{1}{8} |\partial_v^\beta g|_{\sigma, m}^2 + C'_m |\partial_v^{\beta^\flat} g|_{\sigma, m - 1}^2$.
\end{itemize}
Summing these bounds leaves $(2 - 1) |\partial_v^\beta g|_{\sigma, m}^2 = |\partial_v^\beta g|_{\sigma, m}^2$ on the right-hand side, proving~\eqref{eq:L2-deriv-coercive}.

\medskip
\noindent\emph{Proof of (5).}
The bounded symmetric bilinear form $b$ on $\mathcal{H}_\sigma \times \mathcal{H}_\sigma$ from~(3) is coercive on $\mathcal{H}_\sigma^\perp$ by~\eqref{eq:L2-base-coercive}. For $\Phi \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$, $|\langle \Phi, g \rangle_{L^2_v}| \le |\vbr{v}^{1/2} \Phi|_2 |\vbr{v}^{-1/2} g|_2 \lesssim |\Phi|_{\mathcal{S}} |g|_\sigma$, so the Lax--Milgram theorem yields a unique $u \in \mathcal{H}_\sigma^\perp$ such that $b(u, \varphi) = \langle \Phi, \varphi \rangle_{L^2_v}$ for all $\varphi \in \mathcal{H}_\sigma^\perp$. Because $b(u, P\varphi) = 0$ and $\Phi \in (\ker L_2)^\perp$, the weak equation $b(u, \varphi) = \langle \Phi, \varphi \rangle_{L^2_v}$ holds for \emph{all} $\varphi \in \mathcal{H}_\sigma$.

For interior smoothness, rewrite the weak PDE as $-2 \sum_{i, j} \partial_{v_i}(\sigma^{ij} \partial_{v_j} u) + q u = \Phi + 24\pi M u - \mathcal{K}_{\mathrm{int}} u$. On any ball $B_R$, splitting $M^{1/2} u = \chi_{2R} M^{1/2} u + (1 - \chi_{2R}) M^{1/2} u$ shows that $a_{ij} * ((1 - \chi_{2R}) M^{1/2} u) \in C^\infty(B_R)$ (since $|v - v_*| \ge R$ on $B_R$) while $a_{ij} \in L^1_{\mathrm{loc}}(\R^3)$ maps $H^m_c(\R^3) \to H^m_{\mathrm{loc}}(\R^3)$ by Young's convolution inequality. Since $\sigma^{ij} \in C^\infty(\R^3)$ is uniformly elliptic on $B_{2R}$ by~\eqref{eq:sigma-aniso} and $u \in H^1_{\mathrm{loc}}(\R^3)$, standard interior elliptic $H^m_{\mathrm{loc}}$ bootstrapping yields $u \in H^m_{\mathrm{loc}}(\R^3)$ for every $m \ge 1$, hence $u \in C^\infty(\R^3_v)$.

We next prove by induction on $m = |\beta| \ge 0$ that $|\partial_v^\beta u|_{\sigma, -k} < \infty$ for \emph{all} $k \ge 0$ simultaneously.
\begin{itemize}
\item \emph{Base case $m = 0$:} Fix any $k \ge 0$. For $\eps \in (0, 1)$, set $W_\eps(v) := \vbr{v}^k (1 + \eps |v|^2)^{-k/2} \in C^\infty_b(\R^3)$, so $0 < W_\eps \uparrow \vbr{v}^k$ as $\eps \downarrow 0$, $\varphi := W_\eps^2 u \in \mathcal{H}_\sigma$, and $\partial_{v_i}(W_\eps^2) = \frac{2k(1 - \eps)}{\vbr{v}^2 (1 + \eps |v|^2)} W_\eps^2 v_i$. Testing $b(u, W_\eps^2 u) = \langle \Phi, W_\eps^2 u \rangle$ and applying Cauchy--Schwarz in $\sigma(v)$ to the weight-gradient cross term gives
\[
2 \big|(\partial_{v_i} W_\eps^2) \sigma^{ij} (\partial_{v_j} u) u\big| \le W_\eps^2 \sigma^{ij} \partial_{v_i} u \partial_{v_j} u + \frac{4 k^2}{\vbr{v}^4} W_\eps^2 (\sigma^{ij} v_i v_j) |u|^2.
\]
Splitting at $|v| \ge R_k := (16 k^2)^{1/4} + 1$ (where $\frac{4 k^2}{\vbr{v}^4} \le \frac{1}{4}$) versus $|v| \le R_k$ (bounded by $C_k |u|_\sigma^2$), bounding the Gaussian terms $-24\pi M u + \mathcal{K}_{\mathrm{int}} u$ by $C_k |u|_\sigma^2$ via Schur's test (using $W_\eps^2 M(v)^{1/2} \le C_k e^{-|v|^2/8}$), and bounding $|\langle \Phi, W_\eps^2 u \rangle|$ on $|v| \le 1$ by $C_k |\Phi|_2 |u|_\sigma$ and on $|v| \ge 1$ by $\frac{1}{8} \int W_\eps^2 (\sigma^{ij} v_i v_j) |u|^2 + C |\vbr{v}^{k+1/2} \Phi|_2^2$ yields
\[
\int_{\R^3} W_\eps^2 \left(\sigma^{ij} \partial_{v_i} u \partial_{v_j} u + \frac{1}{8} \sigma^{ij} v_i v_j |u|^2\right) \dd v \le C_k \big(|u|_\sigma^2 + |\vbr{v}^{k+1/2} \Phi|_2^2\big)
\]
uniformly in $\eps \in (0, 1)$. Sending $\eps \downarrow 0$ by monotone convergence proves $|u|_{\sigma, -k} < \infty$ for all $k \ge 0$.
\item \emph{Inductive step $m \ge 1$:} Assume $|\partial_v^{\beta'} u|_{\sigma, -k'} < \infty$ for all $|\beta'| < m$ and all $k' \ge 0$. Then for every $|\beta| = m$ (writing $\beta = \beta^{\flat} + e_r$) and every $k' \ge 0$, we already have $|\vbr{v}^{k'} \partial_v^\beta u|_2 \le |\vbr{v}^{k'} \nabla_v \partial_v^{\beta^{\flat}} u|_2 \lesssim |\partial_v^{\beta^{\flat}} u|_{\sigma, -(k' + 3/2)} < \infty$ by~\eqref{eq:sigma-equiv}. Now fix $|\beta| = m$ and $k \ge 0$, let $\widetilde W_R(v) := \chi(v/R) \vbr{v}^k \in C^\infty_c(B_{2R})$ with radial $\chi \in C^\infty_c(B_2)$ ($\chi \equiv 1$ on $B_1$), differentiate $L_2 u = \Phi$ classically by $\partial_v^\beta$, multiply by $\widetilde W_R^2 \partial_v^\beta u$, and integrate by parts on $B_{2R}$. Because $\nabla_v(\widetilde W_R^2)$ is purely radial with $|\nabla_v(\widetilde W_R^2)| \le C_k \widetilde W_R \vbr{v}^{k - 1}$ and $\hat v \cdot \sigma(v) \hat v \le C_A \vbr{v}^{-3}$, Cauchy--Schwarz in $\sigma(v)$ gives
\begin{align*}
&2 \left|\int (\partial_{v_i} \widetilde W_R^2) \sigma^{ij} (\partial_{v_j} \partial_v^\beta u) (\partial_v^\beta u) \dd v\right| \\
&\quad \le \frac{1}{2} \int \widetilde W_R^2 \sigma^{ij} \partial_{v_i}\partial_v^\beta u\,\partial_{v_j}\partial_v^\beta u \dd v + C_k \int_{\R^3} \vbr{v}^{2k - 5} |\partial_v^\beta u|^2 \dd v.
\end{align*}
In the diffusion commutators ($0 < \beta_1 \le \beta$), $|\partial_v^{\beta_1} \sigma^{ij}| \le C_m \vbr{v}^{-2}$ and~\eqref{eq:sigma-aniso} yield
\begin{align*}
&2 \sum_{0 < \beta_1 \le \beta} \binom{\beta}{\beta_1} \left|\int \widetilde W_R^2 (\partial_v^{\beta_1} \sigma^{ij}) (\partial_{v_j}\partial_v^{\beta - \beta_1} u)(\partial_{v_i}\partial_v^\beta u) \dd v\right| \\
&\quad \le \frac{1}{2} \int \widetilde W_R^2 \sigma^{ij} \partial_{v_i}\partial_v^\beta u\,\partial_{v_j}\partial_v^\beta u \dd v + C_{k, m} \sum_{|\beta'| < m} |\partial_v^{\beta'} u|_{\sigma, -(k + 1)}^2,
\end{align*}
using $\vbr{v}^{2k - 2} = (\vbr{v}^{k + 1} \vbr{v}^{-3/2})(\vbr{v}^k \vbr{v}^{-3/2})$. Every remaining term (the $\partial_i \widetilde W_R^2$ diffusion commutator, the confinement commutator, $-24\pi \partial_v^\beta(M u)$, $\partial_v^\beta(\mathcal{K}_{\mathrm{int}} u)$, and $\partial_v^\beta \Phi$) contains no $\nabla_v \partial_v^\beta u$ and is uniformly bounded in $R \ge 1$ by the already-finite norms $|\vbr{v}^{k'} \partial_v^{\beta''} u|_2$ ($|\beta''| \le m$) and $|\vbr{v}^{k'} \partial_v^\beta \Phi|_2$. Hence
\[
\int_{\R^3} \chi(v/R)^2 \vbr{v}^{2k} \left(\sigma^{ij} \partial_{v_i}\partial_v^\beta u\,\partial_{v_j}\partial_v^\beta u + \frac{1}{2} \sigma^{ij} v_i v_j |\partial_v^\beta u|^2\right) \dd v \le C_{k, \beta}
\]
uniformly in $R \ge 1$. Sending $R \to \infty$ by Fatou's lemma gives $|\partial_v^\beta u|_{\sigma, -k} < \infty$ for all $k \ge 0$.
\end{itemize}
By Sobolev embedding $H^2(\R^3_v) \hookrightarrow L^\infty(\R^3_v)$, $\vbr{v}^k \partial_v^\beta u \in L^\infty(\R^3_v)$ for every $k \ge 0$ and multi-index $\beta$, so $u \in \mathcal{S}(\R^3_v)$. Applying this to $\Phi = A_{ij}\sqrt{M}$ and $B_i\sqrt{M}$ yields unique $\hat A_{ij}\sqrt{M}, \hat B_i\sqrt{M} \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$. Strict positivity of~\eqref{eq:muL-kappaL} follows from $\int A_{ij} \hat A_{ij} M = \langle L_2(\hat A_{ij}\sqrt{M}), \hat A_{ij}\sqrt{M} \rangle \ge 2 c_{\mathrm{L}} |\hat A_{ij}\sqrt{M}|_\sigma^2 > 0$ (and likewise for $\hat B_i\sqrt{M}$), while the tensor identities follow from $O(3)$-equivariance of $L_2$ and the trace contractions $\sum_{i, j, k, l = 1}^3 (\delta_{ik}\delta_{jl} + \delta_{il}\delta_{jk} - \frac{2}{3}\delta_{ij}\delta_{kl})\delta_{ik}\delta_{jl} = 9 + 3 - 2 = 10$ and $\sum_{i = 1}^3 \frac{5}{2} \delta_{ii} = \frac{15}{2}$.
\end{proof}

Finally, in view of~\eqref{eq:Gamma2-DYY-transpose}, the trilinear estimate of Strain and Zhu~\cite[Proposition~2.2, Eq.~(2.9)]{StrainZhu2013} (building on Gressman and Strain~\cite[Proposition~3.5]{GressmanStrain2011}, and taking index $-\ell$ in the growing-weight convention~\cite[Eq.~(1.14)]{StrainZhu2013} so that their weight matches $w^\ell = \vbr{v}^{-\ell}$) takes the exact form, for any $b > 0$ and $\ell \ge 0$,
\begin{align}
\big|\langle \partial_x^\alpha \Gamma_2(g_1, g_2),\, g_3 \rangle_{L^2_v}\big|
&\le C \sum_{\alpha_1 \le \alpha} |\vbr{v}^{-b} \partial_x^{\alpha_1} g_2|_2 \, |\partial_x^{\alpha - \alpha_1} g_1|_\sigma \, |g_3|_\sigma, \label{eq:Gamma2-DYY-413} \\
\big|\langle \partial_x^\alpha \partial_v^\beta \Gamma_2(g_1, g_2),\, w^{2\ell} g_3 \rangle_{L^2_v}\big|
&\le C \sum_{\alpha_1 \le \alpha} \sum_{\beta' \le \beta_1 \le \beta} |\vbr{v}^{-b} \partial_x^{\alpha_1} \partial_v^{\beta'} g_2|_2 \, |\partial_x^{\alpha - \alpha_1} \partial_v^{\beta - \beta_1} g_1|_{\sigma, \ell} \, |g_3|_{\sigma, \ell}. \label{eq:Gamma2-DYY-414}
\end{align}
Note that while~\cite[Eq.~(2.9)]{StrainZhu2013} displays $g_3 = \partial_x^\alpha \partial_v^\beta h$, its proof~\cite[pp.~6--11]{StrainZhu2013} (relying on the $\sigma$-norm equivalence~\eqref{eq:sigma-equiv} established in Lemma~\ref{lem:L2-coercivity-burnett}(2)) integrates by parts onto the final test function without using its derivative structure. Moreover, to supply the single omitted line in the estimate of~\cite[Eq.~(2.10), p.~7]{StrainZhu2013} (where the convolved term $a_{ij} * \partial_v^{\beta_1}(v_i \sqrt{M}\,\partial_{v_j} G)$ with $G := \partial_x^{\alpha_1} g_2$ is bounded by $|\vbr{v}^{-b}\partial_v^{\beta'} G|_2$ rather than a $\sigma$-norm), write $v_i \sqrt{M}\,\partial_{v_j} G = \partial_{v_j}(v_i \sqrt{M}\,G) - \partial_{v_j}(v_i \sqrt{M})\,G$ and integrate $\partial_{v_j}$ onto $a_{ij}$: the second term uses $a_{ij} \in L^2_{\mathrm{loc}}(\R^3)$ directly as in~\cite[Eq.~(2.16)]{StrainZhu2013}, while splitting $K := \partial_{z_j} a_{ij} = K\mathbf{1}_{|z| \le 1} + K\mathbf{1}_{|z| > 1}$ controls the exterior part by $O(\vbr{v}^{-2})\sum_{\beta' \le \beta_1} |\vbr{v}^{-b} \partial_v^{\beta'} G|_2$ via Cauchy--Schwarz and controls the near part (where $|v - v_*| \le 1$ gives $M(v_*)^{1/4} \lesssim M(v)^{1/8}$ directly---note that~\cite[p.~8]{StrainZhu2013} uses the weaker exponent $M(v)^{1/16}$ on the larger region $|v| \le 2|v_*|$---and $K_1 := K\mathbf{1}_{|z| \le 1} \in L^{6/5}(\R^3)$) via Young's inequality $\|K_1 * (M^{1/8}\partial_v^{\beta'} G)\|_{L^3_v} \lesssim |\vbr{v}^{-b}\partial_v^{\beta'} G|_2$, Sobolev embedding $\|w^\ell M^{1/16} \partial_x^{\alpha - \alpha_1}\partial_v^{\beta - \beta_1} g_1\|_{L^6_v} \lesssim |\partial_x^{\alpha - \alpha_1}\partial_v^{\beta - \beta_1} g_1|_{\sigma, \ell}$, and H\"older's inequality ($\frac{1}{3} + \frac{1}{6} + \frac{1}{2} = 1$). Hence~\eqref{eq:Gamma2-DYY-413}--\eqref{eq:Gamma2-DYY-414} hold for every $g_3 \in C^\infty_c(\R^3_v)$, and by density of $C^\infty_c(\R^3_v)$ in $\mathcal{H}_\sigma$ and $\mathcal{H}_{\sigma, \ell}$ (Lemma~\ref{lem:L2-coercivity-burnett}(3)), \eqref{eq:Gamma2-DYY-413} extends to every $g_3 \in \mathcal{H}_\sigma$ and~\eqref{eq:Gamma2-DYY-414} extends to every $g_3 \in \mathcal{H}_{\sigma, \ell}$.

\subsection{Finite-time Hilbert-expansion closure, nonnegativity, and regularity}\label{subsec:nsf-hilbert}

We now construct the single-species diffusive Coulomb Landau solution directly around any finite-lifespan smooth solution of~\eqref{eq:nsf-intro} and verify all hypotheses of Proposition~\ref{prop:cutoff-rescaling}.

\begin{proposition}[Finite-time Hilbert closure, nonnegativity, and $O(\Kn)$ convergence]\label{prop:nsf-hilbert-closure}
Fix any finite $T > 0$, and let $(u, \theta) \in C([0, T]; H^{12}(\R^3; \R^3 \times \R))$ be a smooth solution of~\eqref{eq:nsf-intro} with transport coefficients~\eqref{eq:muL-kappaL}, $\rho := -\theta$, pressure $p := \sum_{i, j = 1}^3 R_i R_j(u_i u_j)$, and well-prepared initial data $(\rho_0, u_0, \theta_0) := (-\theta(0), u(0), \theta(0)) \in H^{12}(\R^3)$ obeying $\divx u_0 = 0$ and $\rho_0 + \theta_0 = 0$. For $\Kn \in (0, \Kn_0]$ with $\Kn_0 \in (0, 1]$ chosen so that $\Kn_0 \|(\rho_0, u_0, \theta_0)\|_{L^\infty(\R^3)} \le \frac{1}{8}$, define
\begin{equation}\label{eq:nsf-init-maxwellian}
F^{\Kn}_{\mathrm{in}}(x, v) := M\big[1 + \Kn \rho_0(x),\; \Kn u_0(x),\; 1 + \Kn \theta_0(x)\big](v), \qquad f_{\Kn, 0}(x, v) := \frac{F^{\Kn}_{\mathrm{in}}(x, v) - M(v)}{\Kn \sqrt{M(v)}},
\end{equation}
and set $f_0(t, x, v) := \big(\rho(t, x) + u(t, x) \cdot v + \theta(t, x) \frac{|v|^2 - 3}{2}\big) \sqrt{M(v)}$. Then there exist $\Kn_*(T) \in (0, 1]$ and $C(T) < \infty$ (depending only on $T$ and $\sup_{t \in [0, T]} \|(u, \theta)(t)\|_{H^{12}(\R^3)}$) such that, setting $\Kn_1(T) := \min(\Kn_0, \Kn_*(T))$, for every $\Kn \in (0, \Kn_1(T)]$, the diffusive Coulomb Landau equation~\eqref{eq:nsf-landau} with initial datum $F^{\Kn}(0) = F^{\Kn}_{\mathrm{in}}$ admits a nonnegative classical solution $F^{\Kn} = M + \Kn \sqrt{M} f^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ (with continuous velocity derivatives up to third order) satisfying~(1) and~(2) below, which is unique among all classical solutions $F^{\Kn} = M + \Kn \sqrt{M} f^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ obeying~\eqref{eq:nsf-full-H8}:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Uniform weighted $H^8_{x,v}$ regularity and $O(\Kn)$ convergence:}
\begin{equation}\label{eq:nsf-full-H8}
\sup_{t \in [0, T]} \sum_{|\alpha| + |\beta| \le 8} \|\partial_x^\alpha \partial_v^\beta f^{\Kn}(t)\|_{2, |\beta|} \le C(T),
\end{equation}
and
\begin{equation}\label{eq:nsf-L2-rate}
\sup_{t \in [0, T]} \|f^{\Kn}(t) - f_0(t)\|_{L^2_{x,v}} \le C(T) \Kn.
\end{equation}
\item \emph{Verification of Proposition~\ref{prop:cutoff-rescaling}:} For every $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$, $F^{\Kn}$ satisfies hypotheses~\emph{(i)}--\emph{(iii)} of Proposition~\ref{prop:cutoff-rescaling} on $[0, T]$ (with $M_F$ independent of $\Kn \in (0, \Kn_1(T)]$).
\end{enumerate}
\end{proposition}

\begin{proof}
Throughout the proof, constants written $C(T)$ may depend on $T$ and on the fluid norm $\mathcal{M}_T := \sup_{t \in [0, T]} \|(u, \theta)(t)\|_{H^{12}(\R^3)}$, but never on $\Kn \in (0, \Kn_0]$.

\medskip
\noindent\emph{Step 1: One-term Hilbert profile $f^{\mathrm{app}} = f_0 + \Kn f_1$ and initial remainder.}
Because $H^{12}(\R^3)$ is a Banach algebra and Riesz transforms $R_j$ are bounded on every $H^k(\R^3)$, we have $p = \sum_{i, j} R_i R_j(u_i u_j) \in C([0, T]; H^{12}(\R^3))$, and~\eqref{eq:nsf-intro} gives $\partial_t(u, \theta, \rho) \in C([0, T]; H^{10}(\R^3))$ and $\partial_t p = \sum_{i, j} R_i R_j \partial_t(u_i u_j) \in C([0, T]; H^{10}(\R^3))$. Set $\phi_0(t, x, v) := \rho + u \cdot v + \theta \frac{|v|^2 - 3}{2}$ and define $f^{\mathrm{app}} := f_0 + \Kn f_1$, where $f_0 := \phi_0 \sqrt{M} \in \ker L_2$ and $f_1 := f_{1, \perp} + P f_1$ with
\begin{align}
f_{1, \perp} &:= \{I - P\}\!\left(\frac{1}{2} \phi_0^2 \sqrt{M}\right) - \sum_{i, j = 1}^3 (\partial_{x_i} u_j) \hat A_{ij} \sqrt{M} - (\nabla_x \theta) \cdot \hat B \sqrt{M} \in (\ker L_2)^\perp, \label{eq:f1-perp-def} \\
P f_1 &:= \Big( \big(p + \tfrac{1}{3}|u|^2\big) + \big(\kappa_{\mathrm{L}} \nabla_x \theta - u \theta\big) \cdot v \Big) \sqrt{M} \in \ker L_2, \label{eq:Pf1-def}
\end{align}
using the Schwartz Burnett profiles $\hat A_{ij}\sqrt{M}, \hat B_i\sqrt{M} \in \mathcal{S}(\R^3_v) \cap (\ker L_2)^\perp$ from Lemma~\ref{lem:L2-coercivity-burnett}(5). In particular,
\begin{align*}
f_0 &\in C([0, T]; H^{12}_x \mathcal{S}_v), & f_1 &\in C([0, T]; H^{11}_x \mathcal{S}_v), \\
\partial_t f_0 + v \cdot \nabla_x f_1 &\in C([0, T]; H^{10}_x \mathcal{S}_v), & \partial_t f_1 &\in C([0, T]; H^9_x \mathcal{S}_v),
\end{align*}
where $H^k_x \mathcal{S}_v$ denotes functions whose spatial derivatives up to order $k$ have finite weighted $L^2_x L^2_v$ norms against arbitrary $\vbr{v}^r \partial_v^\beta$.

Differentiating $\QL(M e^{\eps \phi_0}, M e^{\eps \phi_0}) \equiv 0$ twice at $\eps = 0$ gives $L_2\big(\{I - P\}(\frac{1}{2}\phi_0^2 \sqrt{M})\big) = \Gamma_2(f_0, f_0)$, while $\divx u = 0$ and $\rho + \theta = 0$ give $-v \cdot \nabla_x f_0 = -\sum_{i, j} (\partial_{x_i} u_j) A_{ij} \sqrt{M} - (\nabla_x \theta) \cdot B \sqrt{M}$; hence $L_2 f_1 + v \cdot \nabla_x f_0 = \Gamma_2(f_0, f_0)$ identically. Since $L_2 f_0 = 0$, the exact residual of $f^{\mathrm{app}}$ in~\eqref{eq:nsf-f-pde} is
\begin{equation}\label{eq:fapp-res}
\partial_t f^{\mathrm{app}} + \frac{1}{\Kn} v \cdot \nabla_x f^{\mathrm{app}} + \frac{1}{\Kn^2} L_2 f^{\mathrm{app}} - \frac{1}{\Kn} \Gamma_2(f^{\mathrm{app}}, f^{\mathrm{app}}) = S + \Kn\big(\partial_t f_1 - \Gamma_2(f_1, f_1)\big),
\end{equation}
where $S := \partial_t f_0 + v \cdot \nabla_x f_1 - \Gamma_2(f_0, f_1) - \Gamma_2(f_1, f_0)$. Pairing $\partial_t f_0 + v \cdot \nabla_x f_1$ against the five basis elements of $\ker L_2$ shows that $P(\partial_t f_0 + v \cdot \nabla_x f_1) = 0$ identically:
\begin{itemize}
\item Mass ($\sqrt{M}$): $\partial_t \rho + \divx(\kappa_{\mathrm{L}} \nabla_x \theta - u \theta) = -\partial_t \theta + \kappa_{\mathrm{L}} \Delta_x \theta - u \cdot \nabla_x \theta = 0$.
\item Momentum ($v_i \sqrt{M}$): using $\langle A_{ij}\sqrt{M}, \frac{1}{2}\phi_0^2 \sqrt{M}\rangle_{L^2_v} = u_i u_j - \frac{1}{3}|u|^2 \delta_{ij}$ and Lemma~\ref{lem:L2-coercivity-burnett}(5) (with $\divx u = 0$),
\[
\partial_t u_i + \partial_{x_i}\big(p + \tfrac{1}{3}|u|^2\big) + \sum_{j=1}^3 \partial_{x_j} \langle v_i v_j \sqrt{M}, f_{1, \perp} \rangle_{L^2_v} = \partial_t u_i + \partial_{x_i} p + (u \cdot \nabla_x u)_i - \mu_{\mathrm{L}} \Delta_x u_i = 0.
\]
\item Energy ($\frac{|v|^2 - 3}{2} \sqrt{M}$): using $\langle \frac{|v|^2 - 3}{2} v_i \sqrt{M}, v_j \sqrt{M}\rangle_{L^2_v} = \delta_{ij}$, $\langle B_i \sqrt{M}, \frac{1}{2}\phi_0^2 \sqrt{M}\rangle_{L^2_v} = \frac{5}{2} u_i \theta$, and Lemma~\ref{lem:L2-coercivity-burnett}(5),
\[
\frac{3}{2} \partial_t \theta + \divx(\kappa_{\mathrm{L}} \nabla_x \theta - u \theta) + \divx\!\left(\frac{5}{2} u \theta - \frac{5}{2} \kappa_{\mathrm{L}} \nabla_x \theta\right) = \frac{3}{2}\big(\partial_t \theta + u \cdot \nabla_x \theta - \kappa_{\mathrm{L}} \Delta_x \theta\big) = 0.
\]
\end{itemize}
Because $P(\Gamma_2(f_0, f_1) + \Gamma_2(f_1, f_0)) = 0$ and $P \Gamma_2(f_1, f_1) = 0$, we obtain $P S = 0$ and $P \Gamma_2(f_1, f_1) = 0$ identically on $[0, T] \times \R^3$.

At $t = 0$, since $\Kn \|(\rho_0, u_0, \theta_0)\|_\infty \le \frac{1}{8}$, Taylor's theorem with integral remainder applied to $s \mapsto M[1 + s\rho_0, s u_0, 1 + s\theta_0]$ around $s = 0$ (where $-\frac{|v - s u_0|^2}{2(1 + s\theta_0)} + \frac{|v|^2}{4} \le -\frac{1}{8}|v|^2 + C$ for $s \in [0, \Kn]$) gives $f_{\Kn, 0} = f_0(0) + \Kn r_0^{\Kn}$ with $|r_0^{\Kn}(x, v)| \le C |(\rho_0, u_0, \theta_0)(x)|^2 \vbr{v}^6 e^{-|v|^2/8}$ and $\sum_{|\alpha| + |\beta| \le 8} \|\partial_x^\alpha \partial_v^\beta r_0^{\Kn}\|_{2, |\beta|} \le C(T)$ uniformly in $\Kn \in (0, \Kn_0]$ (by the algebra and composition rules in $H^{12}(\R^3)$). Thus the initial Hilbert remainder
\begin{equation}\label{eq:g0-def}
g_{\Kn, 0} := \frac{f_{\Kn, 0} - f^{\mathrm{app}}(0)}{\Kn} = r_0^{\Kn} - f_1(0)
\end{equation}
satisfies $\sum_{|\alpha| + |\beta| \le 8} \|\partial_x^\alpha \partial_v^\beta g_{\Kn, 0}\|_{2, |\beta|} \le C_{\mathrm{in}}(T)$ uniformly for $\Kn \in (0, \Kn_0]$.

\medskip
\noindent\emph{Step 2: Closed weighted $H^8_{x,v}$ energy inequality for $g^{\Kn} = \Kn^{-1}(f^{\Kn} - f^{\mathrm{app}})$.}
Writing a solution $f$ of~\eqref{eq:nsf-f-pde} on $[0, t_1] \subset [0, T]$ as $f = f^{\mathrm{app}} + \Kn g$, subtracting~\eqref{eq:fapp-res} from~\eqref{eq:nsf-f-pde}, and dividing by $\Kn$ yields the exact remainder equation
\begin{equation}\label{eq:g-pde}
\partial_t g + \frac{1}{\Kn} v \cdot \nabla_x g + \frac{1}{\Kn^2} L_2 g = \frac{1}{\Kn}\big(\Gamma_2(f^{\mathrm{app}}, g) + \Gamma_2(g, f^{\mathrm{app}})\big) + \Gamma_2(g, g) - \frac{1}{\Kn} S - \partial_t f_1 + \Gamma_2(f_1, f_1).
\end{equation}
Set $h := \{I - P\} g$, and define the total weighted $H^8_{x,v}$ energy and dissipation functionals of $g$:
\begin{align}
\mathcal{E}_8^{\mathrm{tot}}(g) &:= \sum_{|\alpha| \le 8} \|\partial_x^\alpha g\|^2 + \sum_{m = 1}^8 \Lambda_m \sum_{\substack{|\alpha| + |\beta| \le 8 \\ |\beta| = m}} \|\partial_x^\alpha \partial_v^\beta h\|_{2, m}^2, \label{eq:E8-tot-def} \\
\mathcal{D}_8^{\mathrm{tot}}(g) &:= \frac{1}{\Kn^2} \sum_{|\alpha| \le 8} \|\partial_x^\alpha h\|_\sigma^2 + \frac{1}{\Kn^2} \sum_{m = 1}^8 \Lambda_m \sum_{\substack{|\alpha| + |\beta| \le 8 \\ |\beta| = m}} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2, \label{eq:D8-tot-def}
\end{align}
with universal positive weights $\Lambda_1, \dots, \Lambda_8$ to be chosen inductively below (setting $\Lambda_0 := 1$).

First, for each purely spatial multi-index $|\alpha| \le 8$, apply $\partial_x^\alpha$ to~\eqref{eq:g-pde} and pair with $\partial_x^\alpha g$ in $L^2_{x,v}$ (justified rigorously on $[0, t_1]$ by the Fourier-band transport-conjugation identity in Step~3 below). By Lemma~\ref{lem:L2-coercivity-burnett}(3), $\frac{1}{\Kn^2}\langle L_2 \partial_x^\alpha g, \partial_x^\alpha g \rangle \ge \frac{2 c_{\mathrm{L}}}{\Kn^2} \|\partial_x^\alpha h\|_\sigma^2$, while $\langle v \cdot \nabla_x \partial_x^\alpha g, \partial_x^\alpha g \rangle = 0$. Crucially, every $\Kn^{-1}$ term on the right-hand side of~\eqref{eq:g-pde}---as well as $\Gamma_2(g, g)$ and $\Gamma_2(f_1, f_1)$---lies in $(\ker L_2)^\perp$ and therefore pairs solely with $\partial_x^\alpha h$:
\begin{itemize}
\item \emph{Cross terms $\frac{1}{\Kn}\big(\Gamma_2(f^{\mathrm{app}}, g) + \Gamma_2(g, f^{\mathrm{app}})\big)$:} Applying~\eqref{eq:Gamma2-DYY-413} ($b = 4$) and placing $\partial_x^{\alpha'} f^{\mathrm{app}}$ ($|\alpha'| \le 8$) in $L^\infty_x \hookleftarrow H^2_x$ (bounded by $C(T)$ since $f^{\mathrm{app}} \in C([0, T]; H^{11}_x \mathcal{S}_v)$), the $\Gamma_2(f^{\mathrm{app}}, g)$ term and the $P g$ part of $\Gamma_2(g, f^{\mathrm{app}})$ (using $|\partial_x^{\alpha''} P g|_\sigma \le C |\partial_x^{\alpha''} g|_2$) are each bounded by $\frac{C(T)}{\Kn} \sqrt{\mathcal{E}_8^{\mathrm{tot}}(g)} \|\partial_x^\alpha h\|_\sigma \le \frac{c_{\mathrm{L}}}{16 \Kn^2} \|\partial_x^\alpha h\|_\sigma^2 + C'(T) \mathcal{E}_8^{\mathrm{tot}}(g)$. The $h$-part of $\Gamma_2(g, f^{\mathrm{app}})$ carries two $\|\cdot\|_\sigma$-factors of $h$, yielding $\frac{C(T)}{\Kn} \sum_{\alpha_1 \le \alpha} \|\partial_x^{\alpha - \alpha_1} h\|_\sigma \|\partial_x^\alpha h\|_\sigma \le C(T) \Kn \, \mathcal{D}_8^{\mathrm{tot}}(g)$.
\item \emph{Nonlinear term $\Gamma_2(g, g)$:} Because $\Gamma_2(g, g)$ carries \emph{no} $\Kn^{-1}$ factor, applying~\eqref{eq:Gamma2-DYY-413} ($b = 4$), splitting $g = P g + h$ in the first slot, and placing whichever of $\alpha_1, \alpha - \alpha_1$ has order $\le 4$ in $L^\infty_x \hookleftarrow H^2_x$ (order $\le 6 \le 8$) bounds the $P g$ part by $C \mathcal{E}_8^{\mathrm{tot}}(g) \|\partial_x^\alpha h\|_\sigma \le \frac{c_{\mathrm{L}}}{16 \Kn^2} \|\partial_x^\alpha h\|_\sigma^2 + C' \Kn^2 (\mathcal{E}_8^{\mathrm{tot}}(g))^2$ and the $h$ part by $C \Kn^2 \sqrt{\mathcal{E}_8^{\mathrm{tot}}(g)} \, \mathcal{D}_8^{\mathrm{tot}}(g)$.
\item \emph{Sources $-\frac{1}{\Kn} S - \partial_t f_1 + \Gamma_2(f_1, f_1)$:} Using $\partial_t f_0 + v \cdot \nabla_x f_1 \in C([0, T]; H^{10}_x \mathcal{S}_v)$,~\eqref{eq:Gamma2-DYY-413} for $\Gamma_2(f_0, f_1) + \Gamma_2(f_1, f_0)$ and $\Gamma_2(f_1, f_1)$, and $\partial_t f_1 \in C([0, T]; H^9_x \mathcal{S}_v)$ bounds these terms by $\frac{c_{\mathrm{L}}}{8 \Kn^2} \|\partial_x^\alpha h\|_\sigma^2 + C(T)(1 + \mathcal{E}_8^{\mathrm{tot}}(g))$.
\end{itemize}
Summing over $|\alpha| \le 8$ absorbs at most $\frac{5 c_{\mathrm{L}}}{16\Kn^2} \sum_{|\alpha| \le 8} \|\partial_x^\alpha h\|_\sigma^2$, leaving at least $\frac{c_{\mathrm{L}}}{\Kn^2} \sum_{|\alpha| \le 8} \|\partial_x^\alpha h\|_\sigma^2$ on the left-hand side.

Second, apply $\{I - P\}$ to~\eqref{eq:g-pde} (using $P L_2 = L_2 P = 0$ and the vanishing projections above) to obtain the exact microscopic equation
\begin{equation}\label{eq:h-g-pde}
\begin{aligned}
\partial_t h + \frac{1}{\Kn} v \cdot \nabla_x h + \frac{1}{\Kn^2} L_2 h
&= -\frac{1}{\Kn} \{I - P\}(v \cdot \nabla_x P g) + \frac{1}{\Kn} P(v \cdot \nabla_x h) \\
&\quad + \frac{1}{\Kn}\big(\Gamma_2(f^{\mathrm{app}}, g) + \Gamma_2(g, f^{\mathrm{app}})\big) + \Gamma_2(g, g) \\
&\quad - \frac{1}{\Kn} S - \{I - P\}(\partial_t f_1) + \Gamma_2(f_1, f_1).
\end{aligned}
\end{equation}
For each $(\alpha, \beta)$ with $|\alpha| + |\beta| \le 8$ and $m := |\beta| \ge 1$ (so $|\alpha| \le 7$), apply $\partial_x^\alpha \partial_v^\beta$ to~\eqref{eq:h-g-pde} and pair with $w^{2m} \partial_x^\alpha \partial_v^\beta h$ in $L^2_{x,v}$. For $\eta := \frac{1}{32}$:
\begin{enumerate}[label=(\alph*)]
\item \emph{Linear coercivity:} By Lemma~\ref{lem:L2-coercivity-burnett}(4),
\[
\frac{1}{\Kn^2} \langle \partial_x^\alpha \partial_v^\beta L_2 h,\, w^{2m} \partial_x^\alpha \partial_v^\beta h \rangle_{L^2_{x,v}} \ge \frac{1}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 - \frac{C_m}{\Kn^2} \sum_{|\beta'| < m} \|\partial_x^\alpha \partial_v^{\beta'} h\|_{\sigma, |\beta'|}^2.
\]
\item \emph{Transport commutator:} Using $w^{2m} = (w^{m - 1} \vbr{v}^{-1/2})(w^m \vbr{v}^{-1/2})$ and~\eqref{eq:sigma-equiv},
\[
\frac{1}{\Kn} \sum_{i : \beta_i \ge 1} \beta_i \big|\langle \partial_x^{\alpha + e_i} \partial_v^{\beta - e_i} h,\, w^{2m} \partial_x^\alpha \partial_v^\beta h \rangle\big| \le \frac{\eta}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 + C_\eta \sum_{i : \beta_i \ge 1} \|\partial_x^{\alpha + e_i} \partial_v^{\beta - e_i} h\|_{\sigma, m - 1}^2,
\]
where each term on the right has total order $|\alpha| + m \le 8$ and strictly lower velocity order $m - 1$ (with $C_\eta \|\partial_x^{\alpha + e_i} \partial_v^{\beta - e_i} h\|_{\sigma, m - 1}^2 \le \frac{C_\eta}{\Kn^2} \|\partial_x^{\alpha + e_i} \partial_v^{\beta - e_i} h\|_{\sigma, m - 1}^2$ for $\Kn \le 1$).
\item \emph{Macroscopic source and projection feedback:} Because $|\alpha| + 1 \le 8$, $|\partial_v^\beta \{I - P\}(v \cdot \nabla_x \partial_x^\alpha P g)| \le C_\beta \vbr{v}^{m + 3} \sqrt{M} |\nabla_x \partial_x^\alpha P g|_2$, and $|\partial_v^\beta P(v \cdot \nabla_x \partial_x^\alpha h)| \le C_\beta \vbr{v}^{m + 2} \sqrt{M} |\nabla_x \partial_x^\alpha h|_\sigma$, Young's inequality bounds both projection terms by
\[
\frac{2\eta}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 + C_\eta \|\nabla_x \partial_x^\alpha P g\|^2 + C_\eta \|\nabla_x \partial_x^\alpha h\|_\sigma^2 \le \frac{2\eta}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 + C_\eta \mathcal{E}_8^{\mathrm{tot}}(g) + \frac{C_\eta}{\Kn^2} \|\nabla_x \partial_x^\alpha h\|_\sigma^2.
\]
\item \emph{Cross, nonlinear, and source collision terms:} Applying~\eqref{eq:Gamma2-DYY-414} with $b = 10$ and $w^m \le w^{|\beta - \beta_1|}$ (noting $|\alpha| \le 7$, $\vbr{v}^{-10} \le w^{|\beta'|}$ for $|\beta'| \le 8$, and $\|\partial_x^{\alpha'} \partial_v^{\beta'} P g\|_{\sigma, |\beta'|} \le C \|\partial_x^{\alpha'} g\|$):
\begin{itemize}
\item In $\frac{1}{\Kn}\big(\Gamma_2(f^{\mathrm{app}}, g) + \Gamma_2(g, f^{\mathrm{app}})\big)$, always place the $f^{\mathrm{app}}$ factor in $L^\infty_x \hookleftarrow H^2_x$ (spatial order $\le 9 \le 11$, bounded by $C(T)$); the $\Gamma_2(f^{\mathrm{app}}, g)$ term and the $P g$ part of $\Gamma_2(g, f^{\mathrm{app}})$ give $\le \frac{2\eta}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 + C(T, \Lambda) \mathcal{E}_8^{\mathrm{tot}}(g)$, while the $h$ part of $\Gamma_2(g, f^{\mathrm{app}})$ carries two $\|\cdot\|_{\sigma, \cdot}$-factors of $h$ and gives $\le C(T, \Lambda) \Kn \, \mathcal{D}_8^{\mathrm{tot}}(g)$.
\item In $\Gamma_2(g, g)$ (which has no $\Kn^{-1}$), either $|\alpha_1| + |\beta'| \le 4$ or $|\alpha - \alpha_1| + |\beta - \beta_1| \le 4$; placing the lower-order factor in $L^\infty_x \hookleftarrow H^2_x$ (total order $\le 6 \le 8$) bounds the $P g$ part by $\frac{\eta}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 + C(\Lambda) \Kn^2 (\mathcal{E}_8^{\mathrm{tot}}(g))^2$ and the $h$ part by $C(\Lambda) \Kn^2 \sqrt{\mathcal{E}_8^{\mathrm{tot}}(g)} \, \mathcal{D}_8^{\mathrm{tot}}(g)$.
\item The sources $-\frac{1}{\Kn} S - \{I - P\}(\partial_t f_1) + \Gamma_2(f_1, f_1)$ contribute at most $\frac{2\eta}{\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2 + C(T)(1 + \mathcal{E}_8^{\mathrm{tot}}(g))$.
\end{itemize}
\end{enumerate}
Since $8\eta = \frac{1}{4}$, level $m \ge 1$ retains $\ge \frac{3}{4\Kn^2} \|\partial_x^\alpha \partial_v^\beta h\|_{\sigma, m}^2$, while every negative dissipation term in~(a)--(c) has strictly lower velocity order $j < m$. Setting $c_1 := \min(c_{\mathrm{L}}, \frac{1}{2})$ and choosing universal weights $\Lambda_1, \dots, \Lambda_8 > 0$ inductively small enough that for every $m \ge 1$ the total contribution of all level-$m$ terms in~(a)--(c) to each lower level $0 \le j < m$ is at most $\frac{c_1}{16} \Lambda_j$, multiplying by $2$ and adding the purely spatial estimate to $\sum_{m = 1}^8 \Lambda_m$ times the level-$m$ estimates yields the closed differential inequality
\begin{equation}\label{eq:g-diff-ineq}
\begin{aligned}
\frac{\dd}{\dd t} \mathcal{E}_8^{\mathrm{tot}}(g) + c_2 \mathcal{D}_8^{\mathrm{tot}}(g)
&\le C_{\mathrm{app}}(T)\big(1 + \mathcal{E}_8^{\mathrm{tot}}(g)\big) + C_3(T) \Kn \, \mathcal{D}_8^{\mathrm{tot}}(g) \\
&\quad + C_4 \Kn^2 \big(\mathcal{E}_8^{\mathrm{tot}}(g)\big)^2 + C_4 \Kn^2 \sqrt{\mathcal{E}_8^{\mathrm{tot}}(g)} \, \mathcal{D}_8^{\mathrm{tot}}(g),
\end{aligned}
\end{equation}
with $c_2 := c_1 / 2 > 0$, universal $C_4 > 0$, and $C_{\mathrm{app}}(T), C_3(T) < \infty$ independent of $\Kn \in (0, \Kn_0]$.

\medskip
\noindent\emph{Step 3: Fixed-$\Kn$ Picard--Lions local existence, energy-class $L^2$ uniqueness, and continuation across $[0, T]$.}
We first record single-species $L^2$ uniqueness in the energy class (used to glue local Picard--Lions pieces during continuation; uniqueness across all classical solutions obeying~\eqref{eq:nsf-full-H8} is proved via velocity cutoffs in Step~4): if $f_1, f_2 \in C([t_0, t_1]; L^2_{x,v}) \cap L^2([t_0, t_1]; L^2_x \mathcal{H}_\sigma)$ solve~\eqref{eq:nsf-f-pde} with $f_1(t_0) = f_2(t_0)$, $\int_{t_0}^{t_1} \|f_1\|_{H^2_x L^2_\sigma}^2 \dd t < \infty$, and $\Kn \sup_{[t_0, t_1]} \|f_2\|_{H^2_x L^2_v} \le c_{\mathrm{u}}$ (with $c_{\mathrm{u}} > 0$ sufficiently small), then $d := f_1 - f_2$ satisfies $\Gamma_2(f_1, f_1) - \Gamma_2(f_2, f_2) = \Gamma_2(f_1, d) + \Gamma_2(d, f_2) \in (\ker L_2)^\perp$, so pairing with $d$ in $L^2_{x,v}$ (justified by the Fourier-band trace argument below) and applying~\eqref{eq:Gamma2-DYY-413} ($b = 4$) gives
\[
\frac{1}{2} \frac{\dd}{\dd t} \|d\|^2 + \left(\frac{c_{\mathrm{L}}}{\Kn^2} - \frac{C \|f_2\|_{H^2_x L^2_v}}{\Kn}\right) \|\{I - P\} d\|_\sigma^2 \le C\big(\|f_1\|_{H^2_x L^2_\sigma}^2 + \|f_2\|_{H^2_x L^2_v}^2\big) \|d\|^2,
\]
whence $d \equiv 0$ on $[t_0, t_1]$ by Gr\"onwall's inequality once $c_{\mathrm{u}} \le c_{\mathrm{L}} / C$.

Next, define the full weighted $H^8_{x,v}$ energy and dissipation functionals of $f$:
\[
\mathcal{E}_8(f) := \sum_{m = 0}^8 \widetilde\Lambda_m \sum_{\substack{|\alpha| + |\beta| \le 8 \\ |\beta| = m}} \|\partial_x^\alpha \partial_v^\beta f\|_{2, m}^2, \qquad
\mathcal{D}_8(f) := \frac{1}{\Kn^2} \sum_{m = 0}^8 \widetilde\Lambda_m \sum_{\substack{|\alpha| + |\beta| \le 8 \\ |\beta| = m}} \|\partial_x^\alpha \partial_v^\beta f\|_{\sigma, m}^2,
\]
with $\widetilde\Lambda_0 := 1$ and positive weights $\widetilde\Lambda_1, \dots, \widetilde\Lambda_8 > 0$ chosen inductively (independently of $\nu, R, \zeta, \Kn$) small enough that all strictly lower-velocity-order errors from Lemma~\ref{lem:L2-coercivity-burnett}(4) and from the velocity-cutoff transport commutators of $\varphi_R(v) v$ (defined below, with $C_\varphi := 1 + 2\|\nabla \varphi\|_\infty$ independent of $R \ge 1$) absorb into $\frac{c_{\mathrm{L}}}{2} \mathcal{D}_8(f)$. Since $\langle L_2 \partial_x^\alpha f, \partial_x^\alpha f \rangle \ge 2 c_{\mathrm{L}} \|\{I - P\} \partial_x^\alpha f\|_\sigma^2 \ge c_{\mathrm{L}} \|\partial_x^\alpha f\|_\sigma^2 - C_P \|\partial_x^\alpha f\|^2$ by Lemma~\ref{lem:L2-coercivity-burnett}(3), we have
\[
\frac{1}{\Kn^2} \sum_{m = 0}^8 \widetilde\Lambda_m \sum_{\substack{|\alpha| + |\beta| \le 8 \\ |\beta| = m}} \langle \partial_x^\alpha \partial_v^\beta L_2 f,\, w^{2m} \partial_x^\alpha \partial_v^\beta f \rangle + (\text{transport comm.}) \ge \frac{c_{\mathrm{L}}}{2} \mathcal{D}_8(f) - \frac{C_P}{\Kn^2} \mathcal{E}_8(f).
\]
Fix any $t_0 \in [0, T)$ and any datum $g_{\mathrm{in}}$ with $\mathcal{E}_8(g_{\mathrm{in}}) \le \frac{1}{2} M_0^2$, where $M_0 > 0$ satisfies $\Kn M_0 \le c_{\mathrm{P}}$ for a universal small constant $c_{\mathrm{P}} > 0$ chosen below. Set $\Delta t := \frac{\ln 2}{2 C_P} \Kn^2$ and consider on $[t_0, t_0 + \Delta t]$ the linear Picard iteration $f^{(0)} \equiv 0$ and, for $n \ge 0$,
\begin{equation}\label{eq:picard-linear}
\partial_t f^{(n+1)} + \frac{1}{\Kn} v \cdot \nabla_x f^{(n+1)} + \frac{1}{\Kn^2} L_2 f^{(n+1)} = \frac{1}{\Kn} \Gamma_2\big(f^{(n+1)},\, f^{(n)}\big), \qquad f^{(n+1)}(t_0) = g_{\mathrm{in}},
\end{equation}
placing the known iterate $f^{(n)}$ in the convolved (second) slot of $\Gamma_2$ and $f^{(n+1)}$ in the differentiated (first) slot.

For each $n \ge 0$ with $\sup_{[t_0, t_0 + \Delta t]} \mathcal{E}_8(f^{(n)}) \le M_0^2$, we solve~\eqref{eq:picard-linear} by adding vanishing viscosity $-\nu(\Delta_x + \Delta_v) g$ ($\nu \in (0, 1]$), truncating the transport velocity to $\varphi_R(v) v \cdot \nabla_x g$ (with $\varphi_R(v) = \varphi(v/R)$, where $\varphi \in C^\infty_c(B_2)$ obeys $0 \le \varphi \le 1$ and $\varphi \equiv 1$ on $B_1$), and mollifying $f^{(n)}$ and $g_{\mathrm{in}}$ with a smooth radial mollifier $\rho_\zeta$ on $B_\zeta \subset \R^6$ ($\zeta \ll 1$, so $g_{\mathrm{in}, \zeta} := \rho_\zeta * g_{\mathrm{in}} \in H^\infty(\R^6)$ and $\mathcal{E}_8$ is preserved up to $1 + o_\zeta(1)$ since $w(v)/w(v - y) \to 1$ uniformly on $|y| \le \zeta$). By~\eqref{eq:L2-K-decomp}, moving convolution derivatives onto $M^{1/2} g$ and splitting at $|v - v_*| = 1$ (Schur's test) shows that $\mathcal{K}$ is bounded on $H^k(\R^6)$ for every finite $k$. Since $\sigma^{ij}(v)$ and the contraction $\sum_{i, j = 1}^3 \sigma^{ij}(v) v_i v_j$ are smooth and $O(\vbr{v}^{-1})$ by~\eqref{eq:sigma-q-deriv}, $\varphi_R(v) v \in C^\infty_c(\R^3)$, and the convolved coefficients of $\Gamma_2(\cdot, f^{(n)}_\zeta)$ belong to $C^\infty_b(\R^6)$ (with $\|g\|_\sigma \le C \|g\|_{H^1(\R^6)}$ by~\eqref{eq:sigma-equiv}), the regularized bilinear form
\[
a_{\nu, R, \zeta}(t; g, \psi) := \nu \langle \nabla_{x,v} g, \nabla_{x,v} \psi \rangle + \frac{1}{\Kn} \langle \varphi_R(v) v \cdot \nabla_x g, \psi \rangle + \frac{1}{\Kn^2} \langle L_2 g, \psi \rangle - \frac{1}{\Kn} \langle \Gamma_2(g, f^{(n)}_\zeta(t)), \psi \rangle
\]
is continuous and G\aa rding-coercive on $H^1(\R^6) \hookrightarrow L^2(\R^6) \hookrightarrow H^{-1}(\R^6)$ whenever $\Kn M_0 \le c_{\mathrm{P}}$, so J.-L.~Lions' parabolic variational theorem together with standard linear uniformly parabolic difference-quotient regularity on $\R^6$ gives a unique solution $g_{\nu, R, \zeta} \in L^\infty([t_0, t_0+\Delta t]; H^8(\R^6)) \cap L^2([t_0, t_0+\Delta t]; H^9(\R^6))$. Computing $\frac{\dd}{\dd t} \mathcal{E}_8(g_{\nu, R, \zeta})$:
\begin{itemize}
\item For $|\beta_1| = 1$, $|\partial_{v_i}(\varphi_R(v) v_j)| \le 1 + 2\|\nabla \varphi\|_\infty = C_\varphi$, while for $|\beta_1| \ge 2$, $|\partial_v^{\beta_1}(\varphi_R(v) v)| \le C_{\beta_1} R^{1 - |\beta_1|} \mathbf{1}_{R \le |v| \le 2R} \le C'_{\beta_1} w^{|\beta_1| - 1}$, so $w^{2m} w^{|\beta_1| - 1} \le (w^{m - |\beta_1|} \vbr{v}^{-1/2})(w^m \vbr{v}^{-1/2})$ and all velocity-cutoff transport commutators ($1 \le |\beta_1| \le m$) absorb into lower-level dissipation uniformly in $R \ge 1$ by our choice of $\widetilde\Lambda_m$.
\item For the viscosity term, $\langle -\nu \Delta_v u,\, w^{2m} u \rangle = \nu \|w^m \nabla_v u\|^2 - \frac{\nu}{2} \iint (\Delta_v w^{2m}) |u|^2 \dd x \dd v \ge -C_m \nu \|u\|_{2, m}^2$.
\item For $\frac{1}{\Kn}\Gamma_2(g_{\nu, R, \zeta}, f^{(n)}_\zeta)$, applying~\eqref{eq:Gamma2-DYY-414} ($b = 10$) and splitting into $|\alpha_1| + |\beta'| \le 4$ (placing $f^{(n)}_\zeta$ in $L^\infty_x \hookleftarrow H^2_x$, total order $\le 6 \le 8$) versus $|\alpha - \alpha_1| + |\beta - \beta_1| \le 3$ (placing $f^{(n)}_\zeta$ in $L^2_x$ and $g_{\nu, R, \zeta}$ in $L^\infty_x L^2_{\sigma, |\beta - \beta_1|} \hookleftarrow H^2_x L^2_{\sigma, |\beta - \beta_1|}$, total order $\le 5 \le 8$) bounds it in both subcases by $(1 + o_\zeta(1)) C(\widetilde\Lambda) \Kn M_0 \, \mathcal{D}_8(g_{\nu, R, \zeta}) \le \frac{c_{\mathrm{L}}}{4} \mathcal{D}_8(g_{\nu, R, \zeta})$ for all small $\zeta$ whenever $\Kn M_0 \le \frac{c_{\mathrm{L}}}{8 C(\widetilde\Lambda)}$.
\end{itemize}
Thus $\frac{\dd}{\dd t}\mathcal{E}_8(g_{\nu, R, \zeta}) + \frac{c_{\mathrm{L}}}{4}\mathcal{D}_8(g_{\nu, R, \zeta}) \le (\frac{2 C_P}{\Kn^2} + C\nu)\mathcal{E}_8(g_{\nu, R, \zeta})$, which integrates via the exponential integrating factor to
\[
\mathcal{E}_8(g_{\nu, R, \zeta}(t)) + \frac{c_{\mathrm{L}}}{4} \int_{t_0}^t \mathcal{D}_8(g_{\nu, R, \zeta}(s)) \dd s \le e^{(\frac{2 C_P}{\Kn^2} + C\nu)(t - t_0)} \mathcal{E}_8(g_{\mathrm{in}, \zeta}) \qquad \forall t \in [t_0, t_0 + \Delta t].
\]
Testing~\eqref{eq:picard-linear} against fixed $\psi \in C^\infty_c([t_0, t_0 + \Delta t) \times \R^6)$ and passing $\zeta \downarrow 0$, $R \to \infty$, $\nu \downarrow 0$ (using $f^{(n)}_\zeta \to f^{(n)}$ strongly in $L^2_t H^2_x L^2_v$ in~\eqref{eq:Gamma2-DYY-413} against the uniform $L^2_t L^2_\sigma$ bound on $g_{\nu, R, \zeta}$, $\varphi_R(v) v \equiv v$ on $\supp(\psi)$ for large $R$, and integration by parts of $-\nu \Delta_{x,v}$ onto $\psi$) produces a solution $f^{(n+1)}$ of~\eqref{eq:picard-linear} with $f^{(n+1)}(t_0) = g_{\mathrm{in}}$. Multiplying the integrated energy bound above by any nonnegative $\vartheta \in C_c((t_0, t_0 + \Delta t))$ with $\int \vartheta = 1$, integrating in $t$, passing to the weak limit via weak lower semicontinuity of convex quadratic norms on $L^2_t L^2_{x,v}$ and $L^2_t L^2_x L^2_{\sigma, m}$, and varying $\vartheta$ yields, for a.e.\ $t \in [t_0, t_0 + \Delta t]$,
\[
\mathcal{E}_8(f^{(n+1)}(t)) + \frac{c_{\mathrm{L}}}{4} \int_{t_0}^t \mathcal{D}_8(f^{(n+1)}(s)) \dd s \le e^{2 C_P \Delta t / \Kn^2} \mathcal{E}_8(g_{\mathrm{in}}) \le 2 \mathcal{E}_8(g_{\mathrm{in}}) \le M_0^2.
\]

To obtain continuous $L^2$ traces and exact energy identities at \emph{every} $t$ without positive velocity moments (covering $f^{(n+1)}$, the Picard differences $d^{(n)}$, the limit $f$, energy-class $L^2$ uniqueness, and Step~2 for $\partial_x^\alpha g$ and $w^m \partial_x^\alpha \partial_v^\beta h$), set $V := L^2_x(L^2_v \cap \mathcal{H}_\sigma)$ with its sum norm. For $U := w^m \partial_x^\alpha \partial_v^\beta f^{(n+1)}$ (and analogously for $U = \partial_x^\alpha g$ or $w^m \partial_x^\alpha \partial_v^\beta h$ with $|\alpha| + |\beta| \le 8$, $m = |\beta|$), the differentiated PDE yields $U \in L^2_t V$ and $(\partial_t + \Kn^{-1} v \cdot \nabla_x) U = H \in L^2_t V^*$: indeed, for any $\psi \in V$, setting $g_3 := w^{-m}\psi$ gives $w^{2m} g_3 = w^m \psi$ and $|g_3|_{\sigma, m} \lesssim |\psi|_\sigma$ (since $w^m \nabla_v(w^{-m} \psi) = \nabla_v \psi + m \vbr{v}^{-2} v \psi$, whose radial extra term carries weight $\vbr{v}^{-5/2} \le \vbr{v}^{-1/2}$), so the arbitrary-test trilinear estimate~\eqref{eq:Gamma2-DYY-414} controls all differentiated collision terms (writing $L_2 u = -\Gamma_2(u, \sqrt{M}) - \Gamma_2(\sqrt{M}, u)$ for the linear term), transport commutators lie in $L^2_t V^*$ via $w^{2m} = (w^{m - 1}\vbr{v}^{-1/2})(w^m \vbr{v}^{-1/2})$, and the finite-rank projection terms $\{I - P\}(v \cdot \nabla_x P g)$ and $P(v \cdot \nabla_x h)$ together with the prescribed linear profiles $\partial_t f_0 + v \cdot \nabla_x f_1$ and $\{I - P\}(\partial_t f_1)$ belong to $L^2_t L^2_{x,v} \hookrightarrow L^2_t V^*$ by the smooth rapid velocity decay of the $\ker L_2$ basis and $f_0, f_1$ and the energy and dissipation bounds on $g$ and $h$. Projecting onto spatial Fourier frequencies $|\xi| \le N$ ($U_N := \Pi_N U$) and conjugating by the free-transport group $\widetilde U_N(t, \xi, v) := e^{i (t - t_0) \xi \cdot v / \Kn} \widehat U_N(t, \xi, v)$, one velocity derivative of the phase costs at most $C N \Delta t / \Kn$, so conjugation is bounded on $V$ and $V^*$ at fixed $N$. The conjugated equation $\partial_t \widetilde U_N = \widetilde H_N \in L^2_t V^*$ satisfies the standard Hilbert-triple $V \hookrightarrow L^2_{x,v} \hookrightarrow V^*$ energy identity and continuous $L^2$ trace, with the phase canceling identically in the pairing:
\[
\frac{1}{2}\|U_N(t)\|^2 - \frac{1}{2}\|U_N(t_0)\|^2 = \int_{t_0}^t \operatorname{Re}\langle H_N(s),\, U_N(s) \rangle_{V^*, V} \dd s.
\]
Applying the same identity to $U_N - U_{N'}$ shows that as $N, N' \to \infty$, the initial $L^2$ tail and the $L^2_t V^* \times L^2_t V$ tail both vanish, giving $U \in C([t_0, t_0+\Delta t]; L^2_{x,v})$ and the exact energy identity at every $t \in [t_0, t_0 + \Delta t]$.

Hence $\mathcal{E}_8(f^{(n+1)}(t)) \le M_0^2$ at every $t \in [t_0, t_0+\Delta t]$ and $\int_{t_0}^{t_0+\Delta t} \|f^{(n)}(s)\|_{H^2_x L^2_\sigma}^2 \dd s \le \frac{4}{c_{\mathrm{L}}} \Kn^2 M_0^2$ for every $n \ge 0$. For $d^{(n)} := f^{(n+1)} - f^{(n)}$ ($n \ge 1$), subtracting~\eqref{eq:picard-linear} and pairing with $d^{(n)}$ in $L^2_{x,v}$ (using~\eqref{eq:Gamma2-DYY-413} with $b = 4$ and Lemma~\ref{lem:L2-coercivity-burnett}(3)) yields
\[
\frac{1}{2} \frac{\dd}{\dd t} \|d^{(n)}\|^2 + \frac{c_{\mathrm{L}}}{2\Kn^2} \|d^{(n)}\|_\sigma^2 \le \frac{C_P}{\Kn^2} \|d^{(n)}\|^2 + C \|f^{(n)}(t)\|_{H^2_x L^2_\sigma}^2 \|d^{(n-1)}(t)\|^2.
\]
Integrating over $[t_0, t_0 + \Delta t]$ with $e^{2 C_P \Delta t / \Kn^2} = 2$ and setting $c_{\mathrm{P}} := \min\big(c_{\mathrm{u}},\, \frac{c_{\mathrm{L}}}{8 C(\widetilde\Lambda)},\, \frac{1}{2\sqrt{C'}}\big)$ gives
\begin{equation}\label{eq:picard-contraction}
\sup_{t \in [t_0, t_0+\Delta t]} \|d^{(n)}(t)\|^2 \le C'(\Kn M_0)^2 \sup_{t \in [t_0, t_0+\Delta t]} \|d^{(n-1)}(t)\|^2 \le \frac{1}{4} \sup_{t \in [t_0, t_0+\Delta t]} \|d^{(n-1)}(t)\|^2.
\end{equation}
Thus $f^{(n)}$ converges strongly in $C([t_0, t_0+\Delta t]; L^2_{x,v})$ and weak-$\star$ in $L^\infty([t_0, t_0+\Delta t]; H^8_{x,v,w}) \cap L^2([t_0, t_0+\Delta t]; H^8_{x,v,\sigma})$ to a solution $f$ of~\eqref{eq:nsf-f-pde} with $w^m \partial_x^\alpha \partial_v^\beta f \in C([t_0, t_0+\Delta t]; L^2_{x,v})$ (by the same Fourier-band trace argument) and $\mathcal{E}_8(f(t)) \le M_0^2$ everywhere on $[t_0, t_0 + \Delta t]$.

Now close the continuation across $[0, T]$. Let $\mathcal{E}_{\mathrm{in}} := \sup_{\Kn \in (0, \Kn_0]} \mathcal{E}_8^{\mathrm{tot}}(g_{\Kn, 0}) < \infty$ (from Step~1) and $C_{\mathrm{fa}}(T) := \sup_{t \in [0, T],\, \Kn \in (0, \Kn_0]} \mathcal{E}_8(f^{\mathrm{app}}(t)) < \infty$. Since $g = P g + h$ and every velocity derivative of $P g$ is bounded in $L^2_{x,v}$ by $C \|P g\|_{H^8_x}$, there is a universal constant $C_{\mathrm{proj}} \ge 1$ such that $\mathcal{E}_8(g) \le C_{\mathrm{proj}} \mathcal{E}_8^{\mathrm{tot}}(g)$, whence
\[
\mathcal{E}_8(f) \le 2 \mathcal{E}_8(f^{\mathrm{app}}) + 2 \Kn^2 \mathcal{E}_8(g) \le 2 C_{\mathrm{fa}}(T) + 2 C_{\mathrm{proj}} \Kn^2 \mathcal{E}_8^{\mathrm{tot}}(g).
\]
Set
\[
M_*(T) := 4\big(\mathcal{E}_{\mathrm{in}} + C_{\mathrm{app}}(T) T + 1\big) e^{2 C_{\mathrm{app}}(T) T}, \qquad M_0(T) := \sqrt{4 C_{\mathrm{fa}}(T) + 4},
\]
and choose $\Kn_*(T) \in (0, 1]$ (depending only on $T$ and $\mathcal{M}_T$) small enough that all four conditions hold:
\begin{align*}
\Kn_*(T) M_0(T) \le c_{\mathrm{P}}, \qquad & 2 C_{\mathrm{proj}} \Kn_*(T)^2 M_*(T) \le 2, \\
C_3(T) \Kn_*(T) + C_4 \Kn_*(T)^2 \sqrt{M_*(T)} \le \frac{c_2}{2}, \qquad & C_4 \Kn_*(T)^2 M_*(T) \le C_{\mathrm{app}}(T),
\end{align*}
setting $\Kn_1(T) := \min(\Kn_0, \Kn_*(T))$. Fix $\Kn \in (0, \Kn_1(T)]$. At $t = 0$, $\mathcal{E}_8^{\mathrm{tot}}(g(0)) \le \mathcal{E}_{\mathrm{in}} \le \frac{1}{4} M_*(T)$ and hence $\mathcal{E}_8(f(0)) \le 2 C_{\mathrm{fa}}(T) + 2 = \frac{1}{2} M_0(T)^2$. By the fixed-$\Kn$ Picard--Lions theorem at $t_0 = 0$, a solution $f$ exists on $[0, \min(T, \Delta t)]$ with continuous $t \mapsto \mathcal{E}_8^{\mathrm{tot}}(g(t))$ (since both $w^m \partial_x^\alpha \partial_v^\beta f$ and $w^m \partial_x^\alpha \partial_v^\beta f^{\mathrm{app}}$ belong to $C([0, \min(T, \Delta t)]; L^2_{x,v})$ and $P$ is bounded on $L^2_v$). Let $t_{\max} \in (0, T]$ be the supremum of all $t_1 \in (0, T]$ such that~\eqref{eq:nsf-f-pde} admits a solution $f$ on $[0, t_1]$ with $w^m \partial_x^\alpha \partial_v^\beta f \in C([0, t_1]; L^2_{x,v}) \cap L^2([0, t_1]; L^2_x \mathcal{H}_\sigma)$ ($|\alpha| + |\beta| \le 8, m = |\beta|$), $\sup_{[0, t_1]} \mathcal{E}_8(f) \le M_0(T)^2$, and $\sup_{[0, t_1]} \mathcal{E}_8^{\mathrm{tot}}(g) \le M_*(T)$; by energy-class $L^2$ uniqueness (since $\Kn M_0(T) \le c_{\mathrm{P}} \le c_{\mathrm{u}}$), all such solutions coincide on their common domains. On any such $[0, t_1]$, the integrated form of~\eqref{eq:g-diff-ineq} together with our choice of $\Kn_*(T)$ yields, for every $t \in [0, t_1]$,
\[
\mathcal{E}_8^{\mathrm{tot}}(g(t)) + \frac{c_2}{2} \int_0^t \mathcal{D}_8^{\mathrm{tot}}(g(s)) \dd s \le \mathcal{E}_{\mathrm{in}} + C_{\mathrm{app}}(T) t + 2 C_{\mathrm{app}}(T) \int_0^t \mathcal{E}_8^{\mathrm{tot}}(g(s)) \dd s,
\]
so applying Gr\"onwall's inequality to the bracket $Z(t) := \mathcal{E}_8^{\mathrm{tot}}(g(t)) + \frac{c_2}{2} \int_0^t \mathcal{D}_8^{\mathrm{tot}}(g(s)) \dd s$ (which satisfies $\mathcal{E}_8^{\mathrm{tot}}(g(s)) \le Z(s)$) gives
\begin{equation}\label{eq:g-bootstrap-closed}
\sup_{t \in [0, t_1]} \left( \mathcal{E}_8^{\mathrm{tot}}(g(t)) + \frac{c_2}{2} \int_0^t \mathcal{D}_8^{\mathrm{tot}}(g(s)) \dd s \right) \le \big(\mathcal{E}_{\mathrm{in}} + C_{\mathrm{app}}(T) T\big) e^{2 C_{\mathrm{app}}(T) T} \le \frac{1}{4} M_*(T),
\end{equation}
and therefore $\sup_{t \in [0, t_1]} \mathcal{E}_8(f(t)) \le 2 C_{\mathrm{fa}}(T) + 2 = \frac{1}{2} M_0(T)^2$. Picking $t_0 \in (\max(0, t_{\max} - \frac{1}{2}\Delta t), t_{\max})$ and reapplying the Picard--Lions theorem at $t_0$ extends $f$ (uniquely by energy-class $L^2$ uniqueness) to $[0, t_2]$ with $t_2 := \min(T, t_0 + \Delta t)$ and continuous $t \mapsto \mathcal{E}_8^{\mathrm{tot}}(g(t))$ on $[0, t_2]$. Setting $\tau_* := \sup\{\tau \in [0, t_2] : \sup_{[0, \tau]} \mathcal{E}_8^{\mathrm{tot}}(g) \le M_*(T)\}$, we have $\tau_* > t_0$ by continuity, and~\eqref{eq:g-bootstrap-closed} on $[0, \tau_*]$ gives $\mathcal{E}_8^{\mathrm{tot}}(g(\tau_*)) \le \frac{1}{4} M_*(T) < M_*(T)$, forcing $\tau_* = t_2$. If $t_{\max} < T$, then $t_2 > t_{\max}$, contradicting maximality; at $t_{\max} = T$, this extends $f$ to the entire closed interval $[0, T]$ with~\eqref{eq:g-bootstrap-closed} holding on $[0, T]$. This immediately yields~\eqref{eq:nsf-full-H8} (with a constant $C(T)$ depending only on $T$ and $\mathcal{M}_T$, unchanged under any further shrinking of $\Kn_*(T)$) and~\eqref{eq:nsf-L2-rate}:
\[
\sup_{t \in [0, T]} \|f^{\Kn}(t) - f_0(t)\|_{L^2_{x,v}} \le \Kn \sup_{t \in [0, T]} \|f_1(t)\| + \Kn \sqrt{\frac{1}{4} M_*(T)} \le C(T) \Kn.
\]

\medskip
\noindent\emph{Step 4: Classical representative, global nonnegativity $F^{\Kn} \ge 0$, and classical uniqueness on $[0, T]$.}
Because $f^{\Kn} \in C([0, T]; L^2_{x,v}) \cap L^\infty([0, T]; H^8_{x,v,w})$ by~\eqref{eq:nsf-full-H8} (which uses no positivity of $F^{\Kn}$), interpolation on every bounded phase-space ball yields continuous spatial and velocity derivatives of $F^{\Kn} = M + \Kn \sqrt{M} f^{\Kn}$ up to third order, and the PDE~\eqref{eq:nsf-landau} together with~\eqref{eq:QL-weighted-bilinear} yields a classical representative $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ with continuous $D^2_v F^{\Kn}$ and $D^3_v F^{\Kn}$.

Write~\eqref{eq:nsf-landau} in divergence form $\partial_t F^{\Kn} + \Kn^{-1} v \cdot \nabla_x F^{\Kn} = 2\Kn^{-2} \sum_{i=1}^3 \partial_{v_i}\big(\sum_{j=1}^3 A_{ij}[F^{\Kn}] \partial_{v_j} F^{\Kn} - B_i[F^{\Kn}] F^{\Kn}\big)$, where $A_{ij}[G] := a_{ij} * G$ and $B_i[G] := -2 \int \frac{v_i - v_{*i}}{|v - v_*|^3} G(v_*) \dd v_*$. Since $F^{\Kn}(t, x, \cdot) \in C^2_b(\R^3_v) \cap W^{2, 1}(\R^3_v)$ uniformly on $[0, T] \times \R^3_x$ (as $M$ and $\sqrt{M}\,\partial_v^\beta f^{\Kn}$ for $|\beta| \le 2$ have Gaussian velocity decay and~\eqref{eq:nsf-full-H8} controls $H^2_x H^2_v$), Newtonian potential regularity gives $A_{ij}[F^{\Kn}], B_i[F^{\Kn}] \in C^1_v$ with $\nabla_v \cdot B[F^{\Kn}] = -8\pi F^{\Kn}$ pointwise everywhere and $\|A[F^{\Kn}]\|_{L^\infty} + \|B[F^{\Kn}]\|_{L^\infty} \le C(T)$ on $[0, T] \times \R^6$. By~\eqref{eq:sigma-aniso}, $A[M](v) = \sigma(v)$ satisfies $\xi \cdot A[M](v) \xi \ge c_A (\vbr{v}^{-3} |\xi_\parallel|^2 + \vbr{v}^{-1} |\xi_\perp|^2)$. For the perturbation $A[\Kn \sqrt{M} f^{\Kn}]$, local square-integrability of $|v - v_*|^{-1}$ on $|v| \le 1$, and splitting $|v - v_*| \le |v|/2$ (where $\sqrt{M(v_*)} \le e^{-|v|^2/16}$) versus $|v - v_*| > |v|/2$ (using $\hat v \cdot \Pperp_{v - v_*} \hat v \le 4 |v_*|^2 / |v|^2$) on $|v| > 1$, yield
\[
\big|\xi \cdot A[\Kn \sqrt{M} f^{\Kn}](v) \xi\big| \le C \Kn \|f^{\Kn}\|_{L^\infty_x L^2_v} \big(\vbr{v}^{-3} |\xi_\parallel|^2 + \vbr{v}^{-1} |\xi_\perp|^2\big) \le \frac{1}{2} \xi \cdot A[M](v) \xi
\]
after shrinking $\Kn_*(T)$ if necessary so that $C \Kn_*(T) C(T) \le \frac{1}{2} c_A$. Thus $A[F^{\Kn}] \ge \frac{1}{2} A[M] > 0$ everywhere on $[0, T] \times \R^3 \times \R^3$.

Set $F_- := \max(-F^{\Kn}, 0) \ge 0$; since $M > 0$, on $\{F^{\Kn} < 0\}$ we have $0 < M < \Kn \sqrt{M} |f^{\Kn}|$, $0 < F_- < \Kn \sqrt{M} |f^{\Kn}|$, and $|\nabla_v F^{\Kn}| \le |v| M + \Kn \sqrt{M}(|\nabla_v f^{\Kn}| + \frac{|v|}{2}|f^{\Kn}|) \le \Kn \sqrt{M}(\frac{3}{2}|v||f^{\Kn}| + |\nabla_v f^{\Kn}|)$. For each $\eps > 0$, choose a smooth convex function $j_\eps \in C^2(\R)$ with $j_\eps \equiv 0$ on $[0, \infty)$ (so $j_\eps(0) = j'_\eps(0) = 0$), $0 \le j''_\eps \le 1$ on $\R$, and $j''_\eps \equiv 1$ on $(-\infty, -\eps]$; then $0 \le j_\eps(s) \le \frac{1}{2} s_-^2$, $-s_- \le j'_\eps(s) \le 0$, $j_\eps(s) \to \frac{1}{2} s_-^2$, and $j'_\eps(s) \to -s_-$ as $\eps \downarrow 0$ (where $s_- := \max(-s, 0)$). Define $k_\eps(s) := \int_0^s u\, j''_\eps(u) \dd u = s\, j'_\eps(s) - j_\eps(s)$, so $k_\eps \in C^1(\R)$ obeys $k'_\eps(s) = s\, j''_\eps(s)$, $k_\eps \equiv 0$ on $[0, \infty)$, and $0 \le k_\eps(s) = \int_s^0 (-u)\, j''_\eps(u) \dd u \le \frac{1}{2} s_-^2$ on $(-\infty, 0)$, whence $s\, k_\eps(s) \le 0$ everywhere on $\R$. Let $\psi_R(x, v) := \chi(x/R)\chi(v/R)$ ($R \ge 1$) with $\chi \in C^\infty_c(B_2)$ satisfying $0 \le \chi \le 1$ and $\chi \equiv 1$ on $B_1$ (so $|\nabla_x \psi_R| + |\nabla_v \psi_R| \le C R^{-1}$). Multiplying the classical equation~\eqref{eq:nsf-landau} by $\psi_R\, j'_\eps(F^{\Kn})$ and integrating by parts classically on $\supp(\psi_R) \subset B_{2R} \times B_{2R}$ (using $B_i[F^{\Kn}] F^{\Kn} j''_\eps(F^{\Kn}) \partial_{v_i} F^{\Kn} = B_i[F^{\Kn}] \partial_{v_i}(k_\eps(F^{\Kn}))$, $F^{\Kn} j'_\eps(F^{\Kn}) - k_\eps(F^{\Kn}) = j_\eps(F^{\Kn})$, and $\nabla_v \cdot B[F^{\Kn}] = -8\pi F^{\Kn}$) yields
\begin{equation}\label{eq:Fminus-energy}
\begin{aligned}
&\frac{\dd}{\dd t} \iint_{\R^3 \times \R^3} \psi_R\, j_\eps(F^{\Kn}) \dd x \dd v \\
&\quad = -\frac{2}{\Kn^2} \iint_{\R^3 \times \R^3} \psi_R\, j''_\eps(F^{\Kn}) \sum_{i, j = 1}^3 A_{ij}[F^{\Kn}] (\partial_{v_i} F^{\Kn})(\partial_{v_j} F^{\Kn}) \dd x \dd v \\
&\qquad + \frac{16\pi}{\Kn^2} \iint_{\R^3 \times \R^3} \psi_R\, F^{\Kn} k_\eps(F^{\Kn}) \dd x \dd v + \mathcal{R}_{R, \eps}(t),
\end{aligned}
\end{equation}
where
\begin{align*}
\mathcal{R}_{R, \eps}(t)
&:= \frac{1}{\Kn} \iint_{\R^3 \times \R^3} (v \cdot \nabla_x \psi_R)\, j_\eps(F^{\Kn}) \dd x \dd v \\
&\quad - \frac{2}{\Kn^2} \sum_{i, j = 1}^3 \iint_{\R^3 \times \R^3} (\partial_{v_i} \psi_R)\, j'_\eps(F^{\Kn}) A_{ij}[F^{\Kn}] \partial_{v_j} F^{\Kn} \dd x \dd v \\
&\quad + \frac{2}{\Kn^2} \sum_{i = 1}^3 \iint_{\R^3 \times \R^3} (\partial_{v_i} \psi_R)\, B_i[F^{\Kn}]\, j_\eps(F^{\Kn}) \dd x \dd v.
\end{align*}
Both bulk terms on the right-hand side of~\eqref{eq:Fminus-energy} are nonpositive (since $A[F^{\Kn}] > 0$, $j''_\eps \ge 0$, and $F^{\Kn} k_\eps(F^{\Kn}) \le 0$ pointwise). Using $0 \le j_\eps(F^{\Kn}) \le \frac{1}{2} F_-^2$, $|j'_\eps(F^{\Kn})| \le F_- \mathbf{1}_{F^{\Kn} < 0}$, the pointwise bounds on $F_-$ and $|\nabla_v F^{\Kn}|\mathbf{1}_{F^{\Kn} < 0}$, and~\eqref{eq:nsf-full-H8}, we obtain $|\mathcal{R}_{R, \eps}(t)| \le C(\Kn, T) / R$ uniformly for $t \in [0, T]$ and $\eps > 0$. Integrating~\eqref{eq:Fminus-energy} over $[0, t]$ (with $j_\eps(F^{\Kn}(0)) \equiv 0$ since $F^{\Kn}_{\mathrm{in}} > 0$) yields $\iint \psi_R\, j_\eps(F^{\Kn}(t)) \dd x \dd v \le C(\Kn, T) T / R$. Letting $R \to \infty$ and then $\eps \downarrow 0$ by dominated convergence (since $0 \le \psi_R\, j_\eps(F^{\Kn}) \le \frac{1}{2} F_-^2 \in L^1_{x,v}$) gives $\frac{1}{2} \iint F_-(t, x, v)^2 \dd x \dd v = 0$ for every $t \in [0, T]$, whence $F^{\Kn} \ge 0$ everywhere on $[0, T] \times \R^3 \times \R^3$.

Finally, we prove uniqueness across \emph{all} classical solutions obeying~\eqref{eq:nsf-full-H8} without assuming global $\sigma$-dissipation of a competitor. Let $F_1 = M + \Kn \sqrt{M} f_1$ be the constructed classical solution on $[0, T]$ (satisfying~\eqref{eq:nsf-full-H8} and $\int_0^T \|f_1(s)\|_{H^2_x L^2_\sigma}^2 \dd s < \infty$ by Step~3), and let $F_2 = M + \Kn \sqrt{M} f_2 \in C^1([0, T] \times \R^3 \times \R^3)$ be any competing classical solution of~\eqref{eq:nsf-landau} with $F_2(0) = F^{\Kn}_{\mathrm{in}}$ obeying~\eqref{eq:nsf-full-H8} (with the fixed constant $C(T)$). Shrink $\Kn_*(T)$ once more if necessary so that $C_{\mathrm{SZ}} C(T) \Kn_*(T) \le \frac{c_{\mathrm{L}}}{4}$, where $C_{\mathrm{SZ}}$ is the universal constant in~\eqref{eq:Gamma2-DYY-413} composed with $H^2_x \hookrightarrow L^\infty_x$. Set $d := f_1 - f_2 \in C^1([0, T] \times \R^6)$, solving
\[
\partial_t d + \frac{1}{\Kn} v \cdot \nabla_x d + \frac{1}{\Kn^2} L_2 d = \frac{1}{\Kn} \Gamma_2(d, f_2) + \frac{1}{\Kn} \Gamma_2(f_1, d), \qquad d(0) = 0.
\]
For $R, \widetilde M \ge 1$, set $\chi_R(v) := \chi(v/R)$, $\psi_{\widetilde M}(x) := \chi(x/\widetilde M)$, and $U_R := \chi_R d$. By~\eqref{eq:nsf-full-H8}, both $f_1$ and $f_2$ lie in $L^\infty([0, T]; H^8(\R^3_x \times B_{2R})) \hookrightarrow L^\infty([0, T]; C^4_b(\R^3_x \times B_{2R}))$ and satisfy uniform Gaussian bounds $|\sqrt{M} f_i| \le C(T) e^{-|v|^2/8}$ on $[0, T] \times \R^6$, so for $c \in \{\sqrt{M}, f_1, f_2, d\}$ the coefficients $\widetilde A[c] := a * (\sqrt{M} c)$ and $\operatorname{div}_v \widetilde A[c] = B[\sqrt{M} c]$ belong to $L^\infty([0, T] \times \R^6)$ and $L_2 d, \Gamma_2(d, f_2), \Gamma_2(f_1, d) \in L^\infty([0, T]; L^2(\R^3_x \times B_{2R}))$. Multiplying the classical PDE for $d$ by $\psi_{\widetilde M}(x)^2 \chi_R(v)^2 d$, integrating over $[0, t] \times \R^6$, integrating transport by parts in $x$ (yielding error $O_{R, \Kn, T}(\widetilde M^{-1})$), and letting $\widetilde M \to \infty$ by dominated convergence at fixed $R$ gives, for every $t \in [0, T]$,
\[
\frac{1}{2} \|U_R(t)\|^2 + \frac{1}{\Kn^2} \int_0^t \langle L_2 d,\, \chi_R^2 d \rangle \dd s = \frac{1}{\Kn} \int_0^t \Big(\langle \Gamma_2(d, f_2),\, \chi_R^2 d \rangle + \langle \Gamma_2(f_1, d),\, \chi_R^2 d \rangle\Big) \dd s.
\]
For $c \in \{\sqrt{M}, f_2\}$, expanding $\Gamma_2(d, c) = 2 M^{-1/2} \partial_{v_i}(\widetilde A_{ij}[c] \partial_{v_j}(M^{1/2} d) - B_i[\sqrt{M} c] M^{1/2} d)$ via $\partial_{v_i} \widetilde A_{ij}[c] = B_j[\sqrt{M} c]$ and symmetry $\widetilde A_{ij} = \widetilde A_{ji}$ gives $\Gamma_2(d, c) = 2 \widetilde A[c] : D^2_v d - 2 (\widetilde A[c] v) \cdot \nabla_v d + (\text{zeroth-order in } d)$. Because zeroth-order terms commute with $\chi_R$, classical integration by parts on $B_{2R}$ (with the $D^2_v \chi_R$ terms canceling identically) yields
\begin{equation}\label{eq:vel-cutoff-comm}
\begin{aligned}
&\langle \Gamma_2(d, c),\, \chi_R^2 d \rangle - \langle \Gamma_2(U_R, c),\, U_R \rangle \\
&\quad = 2 \iint_{\R^3 \times \R^3} \Big[\nabla_v \chi_R \cdot \widetilde A[c] \nabla_v \chi_R + \chi_R\big(\operatorname{div}_v \widetilde A[c] + \widetilde A[c] v\big) \cdot \nabla_v \chi_R\Big] d^2 \dd x \dd v.
\end{aligned}
\end{equation}
Since $|\nabla_v \chi_R| + |v| |\nabla_v \chi_R| \le 3 C_\chi$ uniformly in $R \ge 1$ and $\|\widetilde A[c]\|_\infty + \|\operatorname{div}_v \widetilde A[c]\|_\infty \le C(T)$, the right-hand side of~\eqref{eq:vel-cutoff-comm} is bounded uniformly in $R \ge 1$ by $C'(T) \|d\|^2$. Applying~\eqref{eq:vel-cutoff-comm} with $c = \sqrt{M}$ inside $L_2 d = -\Gamma_2(d, \sqrt{M}) - \Gamma_2(\sqrt{M}, d)$ together with $L^2$-boundedness of $\mathcal{K} = -\Gamma_2(\sqrt{M}, \cdot)$ and Lemma~\ref{lem:L2-coercivity-burnett}(3) gives $\frac{1}{\Kn^2}\langle L_2 d, \chi_R^2 d \rangle \ge \frac{c_{\mathrm{L}}}{\Kn^2} \|U_R\|_\sigma^2 - \frac{C}{\Kn^2} \|d\|^2$. Applying~\eqref{eq:vel-cutoff-comm} with $c = f_2$ and~\eqref{eq:Gamma2-DYY-413} ($b = 4$) with $C_{\mathrm{SZ}} C(T) \Kn \le \frac{c_{\mathrm{L}}}{4}$ gives $\frac{1}{\Kn}\langle \Gamma_2(d, f_2), \chi_R^2 d \rangle \le \frac{c_{\mathrm{L}}}{4\Kn^2}\|U_R\|_\sigma^2 + \frac{C'(T)}{\Kn}\|d\|^2$. Finally, since $|\chi_R^2 d|_\sigma = |\chi_R U_R|_\sigma \le C |U_R|_\sigma$ uniformly in $R \ge 1$ by~\eqref{eq:sigma-equiv}, applying~\eqref{eq:Gamma2-DYY-413} ($b = 4$) and Young's inequality yields $\frac{1}{\Kn}|\langle \Gamma_2(f_1, d), \chi_R^2 d \rangle| \le \frac{c_{\mathrm{L}}}{4\Kn^2}\|U_R\|_\sigma^2 + C'' \|f_1\|_{H^2_x L^2_\sigma}^2 \|d\|^2$. Absorbing $\frac{c_{\mathrm{L}}}{2\Kn^2} \|U_R\|_\sigma^2$ yields, for every $t \in [0, T]$ and every $R \ge 1$,
\[
\|\chi_R d(t)\|^2 \le C(\Kn, T) \int_0^t \big(1 + \|f_1(s)\|_{H^2_x L^2_\sigma}^2\big) \|d(s)\|^2 \dd s.
\]
Sending $R \to \infty$ by dominated convergence (since $\chi_R^2 d^2 \le d^2 \in L^1_{x,v}$) and applying Gr\"onwall's inequality (using $1 + \|f_1\|_{H^2_x L^2_\sigma}^2 \in L^1([0, T])$ and boundedness of $t \mapsto \|d(t)\|^2$) gives $\|d(t)\|^2 = 0$ for all $t \in [0, T]$, whence $F_2 \equiv F_1$.

\medskip
\noindent\emph{Step 5: Verification of Proposition~\ref{prop:cutoff-rescaling}.}
Fix $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$. Using the classical representative $F^{\Kn} \in C^1([0, T] \times \R^3 \times \R^3)$ and~\eqref{eq:nsf-full-H8}, for any exponent $\gamma' \in (0, \frac{1}{4})$, applying $H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow L^\infty(\R^3_x \times \R^3_v)$ to $w^5 \partial_v^{\nu_1} f^{\Kn}$ ($|\nu_1| \le 3$, total derivative order $\le 7 \le 8$) exactly as in~\eqref{eq:sobolev-3v-dyy} yields
\[
\sup_{t \in [0, T]} \sum_{|\nu| \le 3} \big\|\partial_v^\nu \big(F^{\Kn}(t) - M\big)\big\|_{\infty, \gamma'} = \Kn \sup_{t \in [0, T]} \sum_{|\nu| \le 3} \|\partial_v^\nu(\sqrt{M} f^{\Kn})(t)\|_{\infty, \gamma'} \le C(\gamma', T) \Kn,
\]
and likewise $\sup_{t \in [0, T]} \|\nabla_x F^{\Kn}(t)\|_{L^\infty_{x,v}} \le C \Kn \sup_{t \in [0, T]} \|w^2 \nabla_x f^{\Kn}(t)\|_{H^2_x H^2_v} \le C(T) \Kn$ (total order $\le 5 \le 8$), with $\|\nabla_x F^{\Kn}(0)\|_{\infty, 2\beta + \delta_0} < \infty$ and $M_{\Kn, R} = \int_{B_{2R}} \chi_R (1 + \Kn \rho_0) \dd x > 0$ for all $R \ge 1$ (since $\Kn \|\rho_0\|_\infty \le \frac{1}{8}$). Moreover, at each fixed $t \in [0, T]$ and $|\nu| \le 2$, $w^5 \partial_v^\nu f^{\Kn}(t) \in H^2(\R^3_x; H^2(\R^3_v)) \hookrightarrow C_0(\R^3_x; L^\infty(\R^3_v))$, while on any bounded ball $B_{V + 1}$ the PDE~\eqref{eq:nsf-landau} and~\eqref{eq:QL-weighted-bilinear} give $|\partial_t F^{\Kn}| \le L_0(\Kn, T, V)$. Repeating the stronger-exponent tail split ($\tilde\gamma := \frac{1}{2}(2\beta + \delta_0 + \frac{1}{4})$), centered velocity finite differences~\eqref{eq:unif-t-cont-v}, and finite time cover of Proposition~\ref{prop:euler-regularity} Step~2 verbatim proves~\eqref{eq:hyp-asymp-mu}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:nsf-newton}}\label{subsec:proof-nsf-newton}

\begin{proof}[Proof of Theorem~\ref{thm:nsf-newton}]
Fix $T > 0$, a smooth solution $(u, \theta) \in C([0, T]; H^{12}(\R^3))$ of~\eqref{eq:nsf-intro} with well-prepared initial data $(\rho_0, u_0, \theta_0)$, and $\beta, \delta_0 > 0$ with $2\beta + \delta_0 < \frac{1}{4}$. Let $\Kn_1(T) \in (0, \Kn_0]$ and $F^{\Kn} = M + \Kn \sqrt{M} f^{\Kn}$ ($\Kn \in (0, \Kn_1(T)]$) be given by Proposition~\ref{prop:nsf-hilbert-closure}.

We construct a strictly monotone diagonal sequence $(\Kn_m, R_m, \lambda_m, \delta_m)_{m \ge 1}$ with $\Kn_m \downarrow 0$, $R_m \uparrow \infty$, $\lambda_m \downarrow 0$ ($\alpha_m := d_{\lambda_m}^{-1} \uparrow \infty$), and $\delta_m \downarrow 0$ inductively. For each integer $m \ge 1$ (imposing $\Kn_m < \Kn_{m-1}$, $R_m > R_{m-1}$, $\lambda_m < \lambda_{m-1}$, and $\delta_m < \delta_{m-1}$ whenever $m \ge 2$):
\begin{enumerate}
\item Choose $\Kn_m \in (0, \min(\Kn_1(T), 1/m))$ (with $\Kn_m < \Kn_{m-1}$ for $m \ge 2$).
\item With $\Kn = \Kn_m$ fixed, let $C(\Kn_m, T)$, $R_0(\Kn_m, T)$, and $\lambda_0(\Kn_m, T)$ be given by Proposition~\ref{prop:cutoff-rescaling}(2) with $(\sigma, \kappa_*) = (1, 2)$ (hence $c_* = \pi c_\phi$). Using~\eqref{eq:ResR-vanish}, choose $R_m \ge \max(m, R_0(\Kn_m, T))$ (with $R_m > R_{m-1}$ for $m \ge 2$) large enough that
\begin{equation}\label{eq:nsf-diag-R}
\frac{C(\Kn_m, T)}{\Kn_m} \sup_{t \in [0, T]} \big\|\Res_{R_m}^{(1)}(t)\big\|_{\infty, \gamma(t)} \le \frac{1}{m}.
\end{equation}
\item Choose $\lambda_m \in (0, \lambda_0(\Kn_m, T)]$ (with $\lambda_m < \lambda_{m-1}$ for $m \ge 2$) small enough that $\alpha_m := d_{\lambda_m}^{-1} \ge m$ and
\begin{equation}\label{eq:nsf-diag-alpha}
\frac{C(\Kn_m, T)}{\Kn_m}\, \eps_R(\lambda_m) \le \frac{1}{m}.
\end{equation}
Let $g_m := g_{\alpha_m, R_m} \in C^1([0, T] \times \R^3 \times \R^3)$ be the nonnegative Boltzmann solution of~\eqref{eq:galphaR-pde} with total mass $M_m := M_{\Kn_m, R_m} = \iint \chi_{R_m} F^{\Kn_m}_{\mathrm{in}} \dd x \dd v > 0$. By~\eqref{eq:galphaR-error}, \eqref{eq:nsf-diag-R}, and~\eqref{eq:nsf-diag-alpha},
\begin{equation}\label{eq:nsf-diag-boltz}
\frac{1}{\Kn_m} \sup_{t \in [0, T]} \big\| g_m(t) - \chi_{R_m} F^{\Kn_m}(t) \big\|_{\infty, 2\beta + \delta_0/4} \le \frac{2}{m}.
\end{equation}
\item With $(\Kn_m, R_m, \alpha_m)$ fixed, apply Proposition~\ref{prop:cutoff-rescaling}(3) with $(\sigma, \kappa_*) = (1, 2)$, so that the grand-canonical activity~\eqref{eq:activity-bridge} is precisely $\mu_m = \frac{M_m \alpha_m}{\pi c_\phi \Kn_m \delta_m^2}$ as in~\eqref{eq:nsf-activity}. By~\eqref{eq:Fk-L1-conv}, choose $\delta_m \in (0, 1/m)$ (with $\delta_m < \delta_{m-1}$ for $m \ge 2$) small enough that the density-normalized marginals $F_k^{(m)}(t) := M_m^k F_k^{\delta_m, \lambda_m}(t/\Kn_m)$ satisfy
\begin{align}
\frac{1}{\Kn_m^2} \sup_{t \in [0, T]} \Big( \big\| F_2^{(m)}(t) - g_m(t)^{\otimes 2} \big\|_{L^1((\R^3 \times \R^3)^2)} \qquad & \nonumber \\
+ 2 M_m \big\| F_1^{(m)}(t) - g_m(t) \big\|_{L^1(\R^3 \times \R^3)} \Big) &\le \frac{1}{m}, \label{eq:nsf-diag-particle} \\
\frac{\pi c_\phi \delta_m^2}{\Kn_m \alpha_m} M_m &\le \frac{1}{m}. \label{eq:nsf-diag-shot}
\end{align}
\end{enumerate}

Now fix any test function $\varphi \in C^\infty_c(\R^3 \times \R^3; \R)$ and pick $R_\varphi \ge 1$ such that $\supp(\varphi) \subset B_{R_\varphi} \times \R^3$. For all $m \ge R_\varphi$, we have $\chi_{R_m}(x) = 1$ on $\supp_x(\varphi)$, so
\begin{align*}
&\iint_{\R^3 \times \R^3} \varphi(x, v) \sqrt{M(v)} f^{\Kn_m}(t, x, v) \dd x \dd v \\
&\quad = \frac{1}{\Kn_m} \iint_{\R^3 \times \R^3} \varphi(x, v) \Big( \chi_{R_m}(x) F^{\Kn_m}(t, x, v) - M(v) \Big) \dd x \dd v.
\end{align*}
Recalling the rescaled fluctuation field $\zeta^{(m)}(t, \varphi)$ from~\eqref{eq:nsf-fluct-field}, set
\[
S_m(t) := \frac{\pi c_\phi \Kn_m \delta_m^2}{\alpha_m} \sum_{i=1}^N \varphi\big(z_i(t / \Kn_m)\big), \qquad \bar g_m(t) := \iint_{\R^3 \times \R^3} \varphi(z) g_m(t, z) \dd z,
\]
and split
\begin{align*}
&\zeta^{(m)}(t, \varphi) - \iint \varphi \sqrt{M} f^{\Kn_m}(t) \dd z \\
&\quad = \frac{1}{\Kn_m}\big(S_m(t) - \bar g_m(t)\big) + \frac{1}{\Kn_m} \iint \varphi(z) \big(g_m(t, z) - \chi_{R_m} F^{\Kn_m}(t, z)\big) \dd z.
\end{align*}
For the random first term, expanding $\E[(S_m(t) - \bar g_m(t))^2]$ via~\eqref{eq:Fk-macro-def} for $k = 1, 2$ and using $|\bar g_m(t)| \le \|\varphi\|_\infty \iint g_m(t) = \|\varphi\|_\infty M_m$ together with $\iint F_1^{(m)}(t) \le M_m$ (by~\cite[Proposition~2.4]{OpenAI2026} and conservation of $N$) yields
\begin{align*}
&\frac{1}{\Kn_m^2} \E\!\left[ \big(S_m(t) - \bar g_m(t)\big)^2 \right] \\
&\quad = \frac{1}{\Kn_m^2} \iint \varphi(z_1) \varphi(z_2) \big(F_2^{(m)}(t, z_1, z_2) - g_m(t, z_1) g_m(t, z_2)\big) \dd z_1 \dd z_2 \\
&\qquad - \frac{2 \bar g_m(t)}{\Kn_m^2} \iint \varphi(z) \big(F_1^{(m)}(t, z) - g_m(t, z)\big) \dd z + \frac{\pi c_\phi \delta_m^2}{\Kn_m \alpha_m} \iint \varphi(z)^2 F_1^{(m)}(t, z) \dd z \\
&\quad \le \|\varphi\|_\infty^2 \left( \frac{1}{\Kn_m^2} \|F_2^{(m)}(t) - g_m(t)^{\otimes 2}\|_{L^1} + \frac{2 M_m}{\Kn_m^2} \|F_1^{(m)}(t) - g_m(t)\|_{L^1} + \frac{\pi c_\phi \delta_m^2}{\Kn_m \alpha_m} M_m \right) \\
&\quad \le \frac{2 \|\varphi\|_\infty^2}{m},
\end{align*}
by~\eqref{eq:nsf-diag-particle}--\eqref{eq:nsf-diag-shot}. For the deterministic second term, \eqref{eq:nsf-diag-boltz} yields
\[
\left| \frac{1}{\Kn_m} \iint \varphi(z) \big(g_m(t, z) - \chi_{R_m} F^{\Kn_m}(t, z)\big) \dd z \right| \le \|\varphi\|_{L^1(\R^3 \times \R^3)} \cdot \frac{2}{m}.
\]
Finally, by Cauchy--Schwarz and Proposition~\ref{prop:nsf-hilbert-closure}(1),
\begin{align*}
\sup_{t \in [0, T]} \left| \iint \varphi(z) \sqrt{M(v)} \big(f^{\Kn_m}(t, z) - f_0(t, z)\big) \dd z \right|
&\le \|\varphi \sqrt{M}\|_{L^2_{x,v}} \sup_{t \in [0, T]} \|f^{\Kn_m}(t) - f_0(t)\|_{L^2_{x,v}} \\
&\le C(T) \|\varphi \sqrt{M}\|_{L^2_{x,v}} \Kn_m.
\end{align*}
Combining these three bounds with $(a + b + c)^2 \le 3(a^2 + b^2 + c^2)$ yields, for all $m \ge R_\varphi$,
\begin{align*}
&\sup_{t \in [0, T]} \E\!\left[ \left| \zeta^{(m)}(t, \varphi) - \iint_{\R^3 \times \R^3} \varphi(x, v) \left( \rho(t, x) + u(t, x) \cdot v + \theta(t, x) \frac{|v|^2 - 3}{2} \right) M(v) \dd x \dd v \right|^2 \right] \\
&\quad \le \frac{C(\varphi)}{m} + C(\varphi, T) \Kn_m^2 \xrightarrow{\;m \to \infty\;} 0,
\end{align*}
which proves~\eqref{eq:thm-nsf-conv}.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}

\end{document}